\documentclass[11pt,a4paper]{article}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{geometry}
\usepackage{booktabs}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=blue!45!black,
  citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\mathop{}\!\mathrm{d}}

\newcommand{\wt}{\widetilde}
\newcommand{\ol}{\overline}

\newcommand{\cF}{\mathcal F}
\newcommand{\cR}{\mathcal R}

\newcommand{\cX}{\mathcal X}

\newcommand{\av}[1]{\mathop{\mathbb E}_{#1}}
\allowdisplaybreaks[2]
\title{\vspace{-2.2em}Primes in arithmetic progressions\\with a short list of large representatives}
\author{Xiangjun Dai\thanks{School of Mathematical Sciences and LPMC,
Nankai University, Tianjin 300071, China.\\
E-mail: \href{mailto:2120230022@mail.nankai.edu.cn}{\texttt{2120230022@mail.nankai.edu.cn}}.}
\and Huixi Li\thanks{School of Mathematical Sciences and LPMC,
Nankai University, Tianjin 300071, China.\\
E-mail: \href{mailto:lihuixi@nankai.edu.cn}{\texttt{lihuixi@nankai.edu.cn}}.}}
\date{}
\hypersetup{pdftitle={Primes in arithmetic progressions with a short list of large representatives},
 pdfauthor={Xiangjun Dai and Huixi Li},
 pdfsubject={Analytic number theory},
 pdfkeywords={Primes in arithmetic progressions, level of distribution, Kloosterman fractions, dispersion method, Kuznetsov formula}}
\begin{document}

\linespread{1.0}\selectfont
\setlength{\skip\footins}{17pt plus 2pt minus 1pt}
\maketitle
\vspace{-1.8em}

\begin{abstract}
We prove a Bombieri--Vinogradov theorem for residue classes chosen
independently for each modulus from a common short list of rational
numbers. With $\delta=10^{-26}$, we treat all moduli up to
$x^{1/2+\delta}$ and lists of at most $x^{\delta}$ fractions with
nonzero numerators of absolute value at most $x^{1+\delta}$ and
positive denominators at most $x^{\delta}$. We also prove a power
saving for sums of Kloosterman fractions with bounded weights on
any fixed number of integral linear forms. For $0<\eps\le1$ and
variables of size $Y$, we allow numerators $1\le |k|\le Y^{3-\eps}$
and coefficients of the forms of absolute value at most $Y^{\eps/6}$.
\end{abstract}

\begingroup\small\noindent\textbf{2020 Mathematics Subject Classification.}
Primary 11N13. Secondary 11L05, 11N36, 11F30.\par
\par\endgroup

\section{Introduction}

In 1965 Bombieri~\cite{Bombieri} and Vinogradov~\cite{Vinogradov,Vinogradovcorr}
obtained level $1/2$ with a logarithmic loss, allowing every reduced
class. Beyond $1/2$, Pouly~\cite[Theorem~1.1]{Poulyheight} treats
all moduli when the class has small rational height or is a lift of
such a class. How large can the numerator be if the classes are chosen
from a short list common to all moduli? We allow numerators larger
than $x$, with an independent choice even at each prime modulus
above $\sqrt x$ in our range.

For a reduced class $u\bmod q$ put
$E(y;q,u)=\pi(y;q,u)-\pi(y)/\varphi(q)$.
Let $\cA$ be a list of nonzero reduced fractions $a/b$ with $b>0$,
possibly depending on $x$. For $B\ge0$ let $\cR_B(q,\cA)$ consist
of the reduced classes $u\bmod q$ satisfying
\begin{equation*}
 bu\equiv a\pmod{q/d},\qquad (ab,q/d)=1
\end{equation*}
for some $a/b\in\cA$ and $d\mid q$ with $d\le(\log x)^B$.
An empty maximum is zero. Put $\delta=10^{-26}$.

\begin{theorem}\label{thm:main}
Let $A>0$, $B\ge0$, $x\ge3$ and $|\cA|\le x^{\delta}$.
Suppose that every $a/b\in\cA$ satisfies
\begin{equation*}
             1\le |a|\le x^{1+\delta},\qquad
             1\le b\le x^{\delta}.
\end{equation*}
Then uniformly in $\cA$ we have
\begin{equation}\label{eq:main}
 \sum_{q\le x^{1/2+\delta}}
       \max_{u\in\cR_B(q,\cA)}\max_{2\le y\le x}
        |E(y;q,u)|\ll_{A,B} x(\log x)^{-A}.
\end{equation}
\end{theorem}
\linespread{1.08}\selectfont

The proof in Section~\ref{sec:summation} allows us to replace
$\delta$ by $2\delta$ simultaneously in the four upper bounds
on $q$, $|\cA|$, $|a|$ and $b$. We may further multiply all four
enlarged bounds by $(\log x)^C$ for any fixed $C\ge0$, with an
implied constant depending also on $C$.

The height of a reduced fraction $s/t$ with $t>0$ is $\max(|s|,t)$.
Following Pouly~\cite[(1.1)]{Poulyheight}, denote by $\cR_q^+(U)$ the units
$u\bmod q$ satisfying
\begin{equation*}
 tu\equiv s\pmod{q/e},\qquad (st,q/e)=1,\qquad
 e\mid q,\quad 1\le |s|,t,e\le U.
\end{equation*}
For $\cR_q^+(x^\kappa)$, Pouly~\cite[Theorem~1.1]{Poulyheight}
obtained level $1/2+\eta$ for $0<\eta<1/96000$ with some
$\kappa=\kappa(\eta)>0$. In a subsequent preprint
Pouly~\cite[Theorem~1.3]{Poulyequal} extends this to
$0<\eta<1/19200$. His proof in \S14 takes $\kappa<1/10$.
Fix $\delta<\eta<1/19200$. For $0<h<\min(\kappa,\delta/2)$
both his Theorem~1.3 and our Theorem~\ref{thm:main} apply in our
range of moduli to all fractions of height at most $x^h$ and their
lifts with $d\le(\log x)^B$. The $O(x^{2h})$ fractions fit on
one list for sufficiently large $x$.

Conversely, put $U=x^{1/9}$ and suppose $|a|>U$ throughout
the list. A common class in $\cR_B(q,\cA)$ and $\cR_q^+(U)$
forces $q\mid de(at-bs)$. Since $(a,b)=1$ and $|a|>|s|$,
this multiple is nonzero. Counting its divisors for all choices
gives at most $|\cA|U^3x^{o(1)}$ exceptional moduli.

Take $\lfloor x^{\delta}\rfloor$ distinct primes in
$(x^{1+\delta}/2,x^{1+\delta}]$ as the list. For
$\sqrt x<q\le x^{1/2+\delta}$ they are units, and at most
$x^{2\delta+o(1)}$ moduli divide a difference of two entries.
For prime $q$ in this range and $1\le V<\sqrt x$, an intersection with
$\cR_q^+(V)$ forces $d=e=1$, hence $q\mid at-s$.
Each such integer has $O(1)$ prime factors above $\sqrt x$,
giving $O(|\cA|V^2)$ exceptions. This is $O(x^{1/2-\delta})$
even for $V=x^{1/4-\delta}$.

In particular, let $\sqrt x<Q$ and $2Q\le x^{1/2+\delta}$.
For any fixed $C>1$ and $D>1$, all but $O_{C,D}(Q(\log x)^{-D})$
primes $q\in(Q,2Q]$ give distinct classes outside
$\cR_q^+(x^{1/4-\delta})$
and satisfy, simultaneously for all $a$ on this list,
\begin{equation*}
 \pi(x;q,a)=\frac{\pi(x)}{q-1}
       \big(1+O((\log x)^{1-C})\big).
\end{equation*}
Indeed, apply \eqref{eq:main} with $B=0$ and $A=C+D$ to count
the moduli for which some discrepancy exceeds $x/(Q(\log x)^C)$.
The collisions and intersections above account for at most
$O(x^{1/2-\delta})=o(Q(\log x)^{-D})$ further moduli.

\subsection{Comparison with earlier results}

Table~\ref{tab:history} distinguishes estimates with an absolute
value for each modulus from estimates for weighted sums.
Here $0<\eta<1/19200$. The classical level $1/2$ has a logarithmic
loss. For prescribed factors and factorable weights we give limiting
exponents.

\begin{table}[!htbp]
\centering
\caption{Levels of distribution for selected families of residue classes.}
\label{tab:history}
\medskip
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Result & Moduli or weights & Choice of class & Level \\
\midrule
\multicolumn{4}{@{}l}{\itshape Absolute values taken separately for each modulus}\\
\addlinespace[2pt]
Bombieri--Vinogradov & All moduli & Arbitrary & $1/2$ \\
R.~Li~\cite{Lifixed} & All moduli & Fixed integer & $1/2+2^{-2^{319}}$ \\
Pouly~\cite{Poulyequal} & All moduli & Small height and lifts & $1/2+\eta$ \\
\textbf{Theorem~\ref{thm:main}} & \textbf{All moduli} &
\textbf{Short list, large numerators} & $\boldsymbol{1/2+10^{-26}}$ \\
\addlinespace[3pt]
Maynard~\cite{Maynard} & Two prescribed factors & Fixed integer & $11/21$ \\
R.~Li~\cite{Limulti} & Two prescribed factors & Fixed integer & $10/19$ \\
Pouly~\cite{Poulyshort} & Two prescribed factors & Arbitrary & $1/2+1/514$ \\
Pouly~\cite{Poulychoice} & One prescribed factor & Set on cofactor, all lifts & $1/2+1/19926$ \\
Pouly~\cite{PoulyFortyNine} & Factor sizes, $>49\%$ & Arbitrary & $1/2+10^{-8}$ \\
\midrule
\multicolumn{4}{@{}l}{\itshape Absolute value taken after summing over the moduli}\\
\addlinespace[2pt]
Pascadi~\cite{Pascadiexponents} & Triply well-factorable & Fixed integer & $5/8$ \\
Dai and Li~\cite{Liweights} & Well-factorable & Large representatives & $39/67$ \\
Dai and Li~\cite{Liweights} & Triply well-factorable & Large representatives & $5/8$ \\
\bottomrule
\end{tabular*}
\end{table}

In 2026 Pouly~\cite[v2, Theorem~1.1]{Pouly}
and R.~Li~\cite[Theorem~1.1 and Lemma~4.3]{Lifixed} passed $1/2$
over all moduli for a fixed nonzero integer. Li corrected a multiplicity
in the amplification. Pouly~\cite{Poulyshifts} and~\cite[v3]{Pouly}
used three shifts in the bilinear estimate of Pei~\cite[Theorem~1.2]{Pei}.
For subsequent improvements see Pouly~\cite{Poulylinear},
Zhou~\cite{Zhou} on the mixed cube and Pouly~\cite{Poulycubic}.

In both estimates for small height, Pouly~\cite{Poulyheight,Poulyequal}
saves arbitrary powers of $\log x$ relative to $H$ for intervals
of length at most $H$, $x^{1-\kappa}\le H\le x$.
Our error is relative to $x$.
Even at a larger scale $X$, the condition
$X^{1-\kappa}\le x(\log x)^{O(1)}$ forces $X^\kappa<x^{1/9}$
since $\kappa<1/10$. Thus on all but the exceptional prime moduli
counted above, every class in our example exceeds his height bound.

For smooth moduli see Zhang~\cite{Zhang}, Polymath~\cite{Poly}
and Myung~\cite[Theorem~1.6]{Myung}. For prescribed factors see
Maynard~\cite{Maynard,MaynardIII}, R.~Li~\cite{Limulti} and
Pouly~\cite{Poulyshort}. Pouly~\cite[Theorem~1.1 and \S11]{PoulyFortyNine}
allows arbitrary classes on a family whose lower limiting proportion
in $(cY,Y]$ exceeds $49\%$ for each fixed $0\le c<1$, where
$Y=x^{1/2+10^{-8}}$. This family contains no primes.

For moduli with one prescribed factor, Pouly~\cite[Theorem~1.1]{Poulychoice}
allows all the choices in Theorem~\ref{thm:main} even under our enlarged bounds.
Take $2\delta<\Delta<1/19926$ and a fixed closed interval $I$ as
in his (1.1). For $m=qr\le x^{1/2+\Delta}$ with $\log_x r\in I$
he allows all reduced lifts of a set $B_q$ of units modulo $q$
with $|B_q/B_q|\le x^\nu$, where we choose $4\delta<\nu<\inf I-4\Delta$.
Here $B_q/B_q$ is the set of quotients of two elements.
For each $h\mid q$, $h\le(\log x)^B$, include in $B_q$ all reduced
lifts of the fractions on our list that are units modulo $q/h$.
Indeed $d\mid qr$ and $h=(d,q)$ imply $q/h\mid qr/d$ even if
$(q,r)>1$, and
\begin{equation*}
 |B_q/B_q|\le |B_q|^2
 \le |\cA|^2\left(\sum_{h\le(\log x)^B}h\right)^2
 \ll x^{4\delta}(\log x)^{2C+4B}.
\end{equation*}
Counting each modulus once, changing the coprime mean costs at most
$\sum_{m\le x}\omega(m)/\varphi(m)\ll(\log x)^2$, where $\omega(m)$
counts distinct prime factors. The required factor $r$ excludes
prime moduli above $\sqrt x$.

Fouvry and Iwaniec~\cite{fi80} treated integers free of small
prime factors. For primes with well-factorable weights see Fouvry
and Iwaniec~\cite{fi83} and Bombieri, Friedlander and
Iwaniec~\cite{BFI1986,BFIcorr}, and for three factors see
Maynard~\cite{MaynardII}, Lichtman~\cite{lichtman} and
Pascadi~\cite{Pascadiexponents}. In our companion paper
\cite[Theorem~1.1]{Liweights} the absolute value and the supremum
over $y$ are outside the weighted sum. Taking equal factor levels
in~\cite[(1)]{Liweights} gives $\lambda(p)=0$ for primes $p>D^{1/j}$
when the weight of level $D$ has $j=2$ or $3$ factors.

For balanced convolutions Pouly~\cite[Theorem~1.3]{Poulymoving}
allows a common list over all moduli under an interval
Siegel--Walfisz condition and a joint bound on the list size and a
Fourier norm. For products of three sequences, Pouly~\cite[(6.1) and
Theorem~6.1]{Poulyequal} treats a range of central lengths. He
removes the characters of small conductor and sums the absolute
errors over a common list of integers. He allows a separate interval
for each modulus and each entry. For a product of size $MN\asymp x$
he assumes $1\le |a'|\le C_0MN$ for every entry $a'$, with $C_0$ fixed.
For a prime $a\asymp x^{1+\delta}$ in our example, each such
$a'$ represents the class of $a$ at only $O(1)$ primes $q>\sqrt x$,
since $q\mid a-a'\ne0$.

The restriction to small height in his prime theorem comes from
the estimates away from the central range, as explained
in~\cite[p.~4 and \S14]{Poulyequal}. We allow $|a|\le x^{1+3\delta}$
in the central estimate of Proposition~\ref{prop:central} and
retain large numerators in the other ranges, including the shortest
prime sums in Section~\ref{sec:unbalanced}.

Pouly also treats products with one free
interval~\cite{Poulyfree} and products of two primes~\cite[Theorem~1.1]{Poulyproducts}.
In the latter estimate let $M<N$ be the two lengths.
For each $q\asymp Q$ and reduced class $u$ take $a\equiv um_0\bmod q$
with $m_0\sim M$ coprime to $q$. Then $a\ol m\equiv u\bmod q$
holds precisely for $m\equiv m_0\bmod q$, giving $\asymp1+M/Q$
integers $m\sim M$. Extracting these terms from the bound at
scale $MN$ loses a factor of order $\min(M,Q)$ relative to $N$.

\subsection{Kloosterman fractions}

In the central range the determinant in the phase is a multiple
of the representative. We therefore need cancellation for large numerators
even in the presence of weights on several linear forms.
Write $e(t)=\exp(2\pi it)$ and let $\ol n$ denote the inverse
of $n$ modulo $q$.

\begin{theorem}\label{thm:fractions}
Let $r\ge1$ be an integer, $0<\eps\le1$ and $Y\ge2$.
Let $l_1,\ldots,l_r$ be nonzero integral linear forms in two
variables with coefficients of modulus at most $Y^{\eps/6}$,
and let $f_j\colon\Z\to\C$ satisfy $|f_j|\le1$.
For any convex set $\mathcal B\subset (Y,2Y]^2$ and any integer
$1\le |k|\le Y^{3-\eps}$ we have
\begin{equation*}
 \sum_{\substack{(q,n)\in\mathcal B\cap\Z^2\\(q,n)=1}}
 e\left(\frac{k\ol n}q\right)\prod_{j=1}^r f_j(l_j(q,n))
      \ll_{r,\eps} Y^{2-\eps/(3\cdot4^r)} .
\end{equation*}
\end{theorem}

For weights on the two coordinates see Duke, Friedlander and
Iwaniec~\cite{DFI}, Bettin and Chandee~\cite{BC} and
Pascadi~\cite[Theorem~1.1]{Pascadifractions}. The last gives
$Y^{2-1/12+o(1)}$ on the full square when $|k|\ll Y^{4/3}$.
For the same coordinate weights and $1\le |k|\le Y^3$,
a bound of $Y^{2-1/80+o(1)}$ on any convex subset follows from
Pouly~\cite[Theorem~2.1]{Poulyfree}.
Take $Q=N=Y$, $D_0=Y^{1/40}$ and apply Cauchy's inequality
over $q$. Each section at fixed $q$ is an interval.
At most $D_0\tau(|k|)$ moduli have $q/(q,k)<D_0$, so these
contribute at most $Y^{1+1/40+o(1)}$.

For general forms Pouly~\cite[Theorem~1.1]{Poulylinear} saves
$Y^{\rho_r}$ for $\rho_r=1/(7\cdot4^r)$, $|k|\le Y^{2-5\rho_r/2}$
and coefficients of modulus at most $Y^{1/12}$.
With this same coefficient bound, $\eps=1/2$ in
Theorem~\ref{thm:fractions} gives a saving of $Y^{1/(6\cdot4^r)}$
throughout $1\le |k|\le Y^{5/2}$.

\subsection{Large representatives and the choice from the list}

For a fixed nonzero integer $a$, Pascadi~\cite[Theorem~1.3(i)]{Pascadiexponents}
raised the level for triply well-factorable weights to
$5/8-\eps$. Upper bounds for Goldbach representations call for
$|a|$ of order $x$. In the last remark on page~4 Pascadi suggested
that one might retain $5/8-\eps$ up to $|a|\ll x^{1+\eps}$ when
$a$ itself is well-factorable. Our companion paper~\cite[Theorem~1.1]{Liweights}
treats large $a$ without a factorization condition on $a$.
Here we take absolute values before summing over all moduli.
Even a prime modulus may choose its own representative.
We therefore split the variables in the convolution detecting
primes where the weighted argument would split the modulus.

The difficulty with $a$ persists in both problems. As
Pascadi~\cite[p.~4]{Pascadiexponents} explains, the estimates
then depend on the Ramanujan--Petersson bounds at primes
dividing $a$. In the Type~II estimate of
Lichtman~\cite[Proposition~3.1]{lichtman}, one of the two upper
bounds for the exponent of distribution decreases as $|a|$ grows.
See also his Theorem~1.7 and Lemma~9.6.
After the Kuznetsov formula a Fourier index can contain $a$
as a factor. Leaving it there lengthens the sum in the spectral
large sieve. For the separation of this factor see
Assing, Blomer and J.~Li~\cite[\S3.2]{abl} and
Pascadi~\cite[Remark~1.10 of the published version]{pascadi2024}.
As in our companion paper~\cite[Section~6.1]{Liweights},
we use Hecke inversion. In Section~\ref{sec:offcenter} we follow
Jain~\cite[\S2.2]{Jain} in combining a second moment at a
prescribed index with two fourth moments. For the differences
$s'h-sh'$ we need a fourth moment sensitive to the number of
nonzero coefficients. At the endpoint of case I in
Proposition~\ref{prop:offcenter}, the usual fourth moment
leaves a factor $x^{17/800}$ relative to the second square.
Keeping the $\ell^1$ norm in \eqref{eq:ocsparse} changes this
factor to $x^{-1/1600}$ before the small losses.

The large sieve in our companion paper~\cite[Theorem~4.1]{Liweights}
treats a product of two sums with a fixed divisor of the level.
The longer prime intervals in Section~\ref{sec:unbalanced}
require a sixth moment of a smooth Hecke sum. We prove a mean
square for the product of three such sums of independent lengths
in Lemma~\ref{lem:smoothsix}. Varying the lengths while keeping
their product fixed allows us to use the same Mellin variables
in six terms. After the change of level of Blomer, Humphries,
Khan and Milinovich~\cite[Section~4]{BHKM}, only the trivial
inducing character contributes residues. For $t\ne0$ the possible
poles in each variable are $1\pm it$. At a triple residue two rows
of the determinant in \eqref{eq:smallalternation} coincide,
so the alternating sum vanishes.
For small $t$ we enclose both poles in one contour.

A logarithmic saving for each fraction would be lost on summing
over the list. We therefore treat characters of small conductor
for the whole list. When the remaining sum admits a power saving,
we group moduli by the chosen fraction and absorb $b$
into one variable as in Pouly~\cite[\S\S7--9]{Poulyheight}.
Here the new integer representative $a$ can exceed the length of
the original sum.
At the central lengths, amplification leads to two integral
columns $v,w$ with $\det(v,w)=D$ and four weights on linear
forms in $v$. In the argument of
Pouly~\cite[Proposition~2.1, Lemma~3.1 and \S4]{Poulylinear} one can
replace $w$ by its projection on $v$ in certain real inequalities,
and neglect a real correction in the change of basis. Here $|D|$ can
exceed $|v|^2$. We use the exact coordinate
$w_j=(w_i/v_i)v_j\pm D/v_i$ for the inequalities.
In the exponential sum we keep the real phase until we translate
the variables. Its variation is then small even for large $|D|$.

For Theorem~\ref{thm:fractions} we group lattices by shortest
length $\asymp\sqrt P/R$ as in the proof of
Pouly~\cite[Proposition~2.1]{Poulylinear}. The two new coordinates
range over intervals whose lengths vary by reciprocal factors
$R$ and $1/R$. Keeping these lengths separate gives $O(P/R^2)$
pairs of bases with the same kernel modulo $P$ in place of $O(PR^6)$.

Pouly~\cite[\S\S10--12]{Poulyequal} also retains the real
displacement in his (11.2). For four forms he leaves two weights
on separate axes and obtains $O(P^{-1/128})$ for a pair of
distinct intermediate lattices. In our treatment of pairs with
different kernels we leave one variable from each family free
for any fixed $r$. The Fourier
matrix gives $O_r(P^{-2/4^r})$, the same exponent when $r=4$.
The bound on the variation of the real phase allows us to take
$P\asymp Y^{\eps/3}$ throughout $1\le |k|\le Y^{3-\eps}$.

The reduction at zero frequency to four forms on one column also
appears in Zhou~\cite[Sections~2--5]{Zhou}. It allows us to use
a Gowers $U^3$ estimate for a convolution. We give proofs of
the estimate for three slopes and the convolution estimate of
Pouly~\cite[Theorem~1.3 and Proposition~9.1]{Poulylinear}
in Sections~\ref{sec:three} and~\ref{sec:model}.
By using one column at two scales we can treat the original
frequency intervals and
their differences with a single counting argument.
For a related convolution model with Mellin cutoff $100R$,
Pouly~\cite[Theorem~1.2]{Poulycubic} gives a $U^3$ bound
$M^{o(1)}R^{-1/8}$ for $R\le M^{1/315}$ when both factors have
length at least $M^{1/5}$. Pouly~\cite[Theorem~4.1]{Poulyequal}
extends this range to $R\le M^{1/40}$. At $R=M^{1/600}$ the bound is
$M^{-1/4800+o(1)}$. Lemma~\ref{lem:cent-model} proves the
weaker bound we need for our cutoff $R^2$.

For equal ratios in the first square of Section~\ref{sec:unbalanced}
the bound relative to $MZ^2$ is $(\log x)^{O(1)}/Z$, where $Z$
is the length of the prime sum. At the shortest lengths this
gives no fixed power saving in $x$ to pay for $x^{\delta}$
entries. We keep both chosen fractions in the square and count coincidences
by divisibility. To allow the lifts we separate the full prime
powers over $d$ before decomposing the prime sum. On a free
coordinate the resulting extra phase is constant as the modulus
varies in each of a small number of progressions.

We complete the proof of Theorem~\ref{thm:main} in
Section~\ref{sec:summation} using the convolution estimates of
Sections~\ref{sec:central}, \ref{sec:offcenter}, \ref{sec:free}
and~\ref{sec:unbalanced}. We prove Theorem~\ref{thm:fractions} in
Section~\ref{sec:columns}. Section~\ref{sec:spectral} supplies the
spectral estimates for the last three convolutions, and
Section~\ref{sec:sixth} gives the mean square needed in
Section~\ref{sec:unbalanced}.

\section{Proof of Theorem~\texorpdfstring{\ref{thm:main}}{1.1}}\label{sec:reduction}
We reduce Theorem~\ref{thm:main} to Propositions~\ref{prop:central},
\ref{prop:offcenter}, \ref{prop:free} and~\ref{prop:small}.

We write $n\sim N$ for $N<n\le 2N$,
$e_q(t)=e(t/q)$ and $[u,v]$ for a least common multiple.
We put $P^-(1)=+\infty$ and $P^+(1)=1$.
We call $(a_n)$ divisor-bounded if $|a_n|\le C_0\tau(n)^{C_0}$
for a fixed $C_0$. Implied constants may depend on this bound
and on the fixed constants in length comparisons.
In power savings $F\prec G$ means $F\ll_\eps x^\eps G$ for every
$\eps>0$, with the analogous convention at other scales. For
logarithmic savings we keep track of the powers of $\log x$.

\subsection{Lifting the residue}\label{sec:lifts}
Write $X$ for the upper endpoint in Theorem~\ref{thm:main}.
We work with the four enlarged bounds stated after the theorem,
including the factor $(\log X)^C$.
For a lift from $l/d$ to $l$, set
$s_0=\prod_{p\mid d}p^{v_p(l)}$ and $l=s_0q$. Then $(s_0,q)=1$
and $q\mid l/d$. We allow any reduced class $c\bmod s_0$ and
use the chosen fraction modulo $q$.

Put $f_2(l)=\prod_{p^j\Vert l,\,j\ge2}p^j$. For $F\ge1$, at most
$O(LF^{-1/3})$ integers $l\sim L$ have $f_2(l)>F$. Indeed each
is divisible by $h^2$ for some $h>F^{1/3}$, since
$\lfloor j/2\rfloor\ge j/3$ for $j\ge2$.
Summing $O(L/h^2)$ over such $h$ gives the claim.
Take $F=(\log X)^{3A+9}$. Summing $|E|\ll X\log X/l$ over
these integers in dyadic intervals costs $O(X(\log X)^{-A-1})$.
Otherwise $s_0\le d f_2(l)\le(\log X)^{B_0}$ with $B_0=B+3A+9$.
For the retained moduli we may fix $s_0,c$ before estimating the
sum over $q$, at a cost of at most $(\log X)^{2B_0}$.

By the Siegel--Walfisz theorem~\cite[Chapters~5 and~17]{ik},
\begin{equation*}
 \max_{2\le y\le X}\left|\pi(y;s_0,c)-\frac{\pi(y)}{\varphi(s_0)}\right|
 \ll_{D,B_0} X(\log X)^{-D}
\end{equation*}
for every fixed $D>0$. For $y\ge\sqrt X$ we have $s_0\ll(\log y)^{B_0}$,
and below $\sqrt X$ the trivial bound suffices.
Since $\sum_{q\le X}1/\varphi(q)\ll\log X$, replacing
$\pi(y)/\varphi(s_0q)$ by $\pi(y;s_0,c)/\varphi(q)$ in the sum over
$q$ still allows an arbitrary logarithmic saving.
This use of Siegel--Walfisz gives no effective bound for the
implied constant in Theorem~\ref{thm:main}.

\subsection{Changing the scale for a rational representative}
Write $x$ for a dyadic scale. We state the estimates for $x\ge\sqrt X$.
We shall
transfer the bounds on the list and the moduli from $X$ to $x$
only for $x\gg X(\log X)^{-C_1}$ with fixed $C_1$, in the final
summation. We have
$s_0\le(\log x)^{B_0+1}$ for large $X$ and use $B_0+1$ as the
exponent in Sections~\ref{sec:free} and~\ref{sec:unbalanced}. Put
\begin{equation}\label{eq:budget}
 \eta=3\delta,\quad \mu_0=\delta,\quad
 r_0=10^{-20},\quad z=x^{0.153},\quad
 z_0=x^{1/(\log\log x)^3}.
\end{equation}
We work on any subset of a block
\begin{equation*}
 q\sim Q,\quad x^{1/2-\delta}\le Q\le x^{1/2+\eta},
 \quad |\cA|\le x^\eta,\quad
             1\le |a|\le x^{1+\eta},\quad 1\le b\le x^\eta
             \quad(a/b\in\cA).
\end{equation*}
Throughout the reduction restrict to $(q,s_0)=1$.
Choose $a/b$ for each modulus separately, subject to $(ab,q)=1$.
To separate the characters of small conductor we use the projection
of Drappeau~\cite[(3.1)]{DrappeauFriable}, also written as a
remainder in~\cite[(5.1)]{Drappeau}. For its use with rational
representatives see Pouly~\cite[(1.3) and Theorem~1.3]{Poulyheight}.
For a sequence $f$ supported on integers comparable with $x$ set
\begin{align*}
 D_q(f;W)&=\sum_w f(w)\left(\ind_{bw\equiv a\bmod q}
 -\frac{1}{\varphi(q)}
 \sum_{\substack{\chi\bmod q\\\operatorname{cond}(\chi)\le W}}
                    \chi(bw)\ol{\chi(a)}\right),\\
 D_q(f)&=D_q(f;1).
\end{align*}
We extend characters by zero off the units. Our aim for each
original product of intervals is
\begin{equation}\label{eq:negligible}
        \sum_{q\sim Q}|D_q(f)|\ll_A x(\log x)^{-A}\qquad(A>0)
\end{equation}
uniformly in the selection. We split the condition that the
product belongs to $c\bmod s_0$ into reduced classes on the
individual coordinates. With at most six coordinates this costs
at most $s_0^6$. These classes are fixed before summing over $q$.
In any group of coordinates with arbitrary coefficients the
indicators can be included in the coefficients.

The first three propositions save a fixed power of $x$, so
we may group the moduli by the chosen fraction. The fourth
includes primes of size $x^{o(1)}$. At these lengths we must
estimate the sum for the whole list at once.

For each group in the first three estimates we follow
Pouly~\cite[\S\S7--9]{Poulyheight} in absorbing $b$ into one
variable. Put $x'=bx$ and $t=\log_x b$.
We chose the lower limit for $Q$ so that absorbing $b$ leaves us
in the range of the first three propositions. Indeed $0\le t\le3\delta$,
so $|a|\le (x')^{1+3\delta}$ and
\begin{equation*}
 -\frac{5\delta}{2}\le
 \log_{x'}Q-\frac12=\frac{\log_x Q-1/2-t/2}{1+t}\le 3\delta.
\end{equation*}
Replacing one variable $n$ by $bn$ places its coefficients on
multiples of $b$ and preserves a divisor bound. It also gives
exactly the character factor in $D_q(f;W)$. The following table
records the changes of scale and the cutoff in the projection.
The last row refers to the conclusion of Proposition~\ref{prop:small}
for the whole list. Lengths may vary by bounded factors.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Proposition & Product & Change & Cutoff $W$\\
\midrule
\ref{prop:central} & $uvn$ & $N\mapsto bN$ & $(UV)^{1/6000}$\\
\ref{prop:offcenter} & $ksm$ & $M\mapsto bM$ & $(bx)^{10^{-20}}$\\
\ref{prop:free} & $pmdv$ & $(d,I,L)\mapsto(bd,bI,bL)$ & $1$\\
\ref{prop:small} & $pm$ & None & $1$\\
\bottomrule
\end{tabular*}
\end{center}

\begin{enumerate}
\item Let $M=UV$, $MN\asymp x$, $\min(U,V)\ge M^{1/5}$ and
$|\log_x M-1/2|\le r_0$. Then
$|\log_{x'} M-1/2|\le(r_0+t/2)/(1+t)<2r_0$.
Proposition~\ref{prop:central} applies with $M$ unchanged.
We remove the nonprincipal characters in Section~\ref{sec:low}.

\item Suppose $KL=x^{1/2+r}$, $M\asymp x^{1/2-r}$, $L=x^\ell$,
$r_0\le r\le1/10$, $2r\le\ell$, and
\begin{equation}\label{eq:ranges}
\begin{aligned}
 {\rm I}\quad &r\le 0.065,& 0.153\le\ell\le 1/4+r/2,\\
  {\rm II}\quad && 0.153\le\ell\le 0.218 .
\end{aligned}
\end{equation}
The variable on $K$ has least prime factor $>x^{0.14}$ and that
on $L$ is prime. Replacing $M$ by $bM$ gives
\begin{equation*}
 r'=\frac{r-t/2}{1+t}\ge r_0/2,\qquad \ell'=\frac{\ell}{1+t}
 \ge 0.152,\qquad 2r'\le\ell'.
\end{equation*}
The upper bounds persist, since in I the condition is $L^2\le KL$.
Also $x^{0.14}>(x')^{0.1}$, as required in
Proposition~\ref{prop:offcenter}.

\item Suppose $K=x^k$, $L=x^\ell$, $KLM\asymp x$,
$0.153\le k\le 0.20$, $k+\ell\ge 0.565$, $M\gg x^{0.306}$.
For $p\sim K$ prime, $m\sim M$, $dv\in I\subset[L,2L]$ and
$d\le x^{\mu_0}$ we have
\begin{equation*}
 bd\le(x')^{10^{-21}},\quad
 \frac{k+t+\ell}{1+t}\ge 0.565,\quad
  0.152\le\frac{k}{1+t}\le 0.20,\quad M\gg(x')^{0.30}.
 \end{equation*}
 Thus Proposition~\ref{prop:free} applies with divisor-bounded
weights on $p,m$ and the usual coprime average. The prescribed
class of $dv\bmod s_0$ requires $(d,s_0)=1$ and leaves a single
class for $v$. This class stays fixed when $d$ is replaced by
$bd$ modulo $q$. We do not require $(bd,s_0)=1$.
\end{enumerate}

Each of the three estimates saves at least $(x')^{10^{-20}/16}$
over $x'$. Returning to $x$, summing over the list and even
allowing $x^{\mu_0}$ choices of $d$ in the third case cost at
most $x^{2\eta+\mu_0}$, where
\begin{equation*}
 \eta+\mu_0=4\cdot10^{-26}<10^{-21},\qquad
 2\eta+\mu_0=7\cdot10^{-26}<10^{-20}/16.
\end{equation*}
The first inequality allows the divisor $bd$.

For Proposition~\ref{prop:small} take $p$ prime in a fixed
subinterval of $(Z,2Z]$, $z_0/2\le Z\le z$, in one reduced
class modulo $s_0$. With any divisor-bounded sequence on
$m\asymp x/Z$ independent of $q$, we obtain \eqref{eq:negligible}
on the original scale for the whole list.

\subsection{Characters of small conductor}\label{sec:low}
In the applications of Propositions~\ref{prop:central}
and~\ref{prop:offcenter} we remove the nonprincipal characters
on the original intervals, before absorbing $b$. In both cases
one coordinate is a prime of size $P\gg z$. In the central range
we group at least two coordinates into a product $\ll x^{1/2+r_0}$.
The smallest of them is $\ll x^{1/4+r_0/2}<z^2$ and has no prime
factor at most $z$. In the other case we take the prime of size $L$
in \eqref{eq:ranges}.

We record the prime sum estimate also for the shorter intervals
in Section~\ref{sec:unbalanced}. Put $L=\log x$. For fixed $D,F>0$,
let $z_0/2\le P\le x$, $J\subset(P,2P]$ be an interval, and
$\chi$ a nonprincipal character modulo $v\le L^F$ with $(v,s_0)=1$.
For every reduced class $c\bmod s_0$ we have
\begin{equation}\label{eq:smallprime}
 \sum_{\substack{p\in J\\p\equiv c\bmod s_0}}\chi(p)
 \ll_{D,F,B_0} P L^{-D}.
\end{equation}
Indeed $\log P\gg L^{0.9}$, so $s_0v$ is at most a fixed power
of $\log P$. Apply Siegel--Walfisz at both endpoints in each
reduced class modulo $s_0v$ above $c$. The main terms cancel
by orthogonality, and a larger saving absorbs the $\varphi(v)$
classes.

For larger conductors we use the following form of the large sieve.
\begin{lemma}\label{lem:conductors}
Let $(\alpha_n)$ be divisor-bounded and $1\le N,T\le x^{O(1)}$.
For $1\le V\le T$ we have
\begin{equation*}
 \sum_{t\le T}\frac1{\varphi(t)}
 \sum_{\substack{\chi\bmod t\\ V<\operatorname{cond}(\chi)\le 2V}}
 \left|\sum_{n\sim N}\alpha_n\chi(n)\right|^2
 \ll (\log x)^{O(1)}N(N/V+V).
\end{equation*}
\end{lemma}
\begin{proof}
Write $t=vj$ with $v$ the conductor. For fixed $j$ the primitive
characters modulo $v$ act on $\alpha_n\ind_{(n,j)=1}$.
By the multiplicative large sieve~\cite[Chapter~7]{ik} and
$\sum_{n\sim N}|\alpha_n|^2\ll N(\log x)^{O(1)}$, the contribution
is $\ll (N+V^2)N(\log x)^{O(1)}/(Vj)$. Sum over $j\le T/V$.
\end{proof}

We allow any cutoff $1\le W_q\le x^{0.001}$. This covers the first
two rows of the table in Section~\ref{sec:reduction}.
Since $|\chi(b)\ol{\chi(a)}|=1$, we can take absolute values
termwise and extend the sum to all nonprincipal characters of
conductor at most $x^{0.001}$.
For $1<v\le L^F$ fix all coordinates except the prime. Even with
dyadic restrictions on products this leaves one interval in a
fixed class modulo $s_0$. Apply \eqref{eq:smallprime} to the
primitive character of conductor $v$. Omitting primes dividing $q$
costs $O(L)$ per character. There are at most $L^F\tau(q)$ such
characters and $\sum_{q\sim Q}\tau(q)/\varphi(q)\ll L^{O(1)}$.
After summing the other coordinates we obtain
$\ll_{D,F,B_0} x L^{F+O(1)}(L^{-D}+L/P)$, which saves any
power of $L$ for fixed $F$.

For $V<v\le2V$ with $L^F\le V\le x^{0.001}$ use the two groups
of lengths $M,N$ on the original scale. Their coefficients are
independent of $q$. Cauchy's inequality and two applications of
Lemma~\ref{lem:conductors} bound the contribution by
\begin{equation*}
 L^{O(1)}\sqrt{MN(M/V+V)(N/V+V)}
 \ll L^{O(1)}(x/V+\sqrt x V+M\sqrt N+N\sqrt M).
\end{equation*}
Here $MN\asymp x$ and $\min(M,N)\gg x^{0.0001}$. Summing over
$O(L)$ blocks gives $\ll xL^{O(1)}(L^{-F}+x^{-0.00005})$,
with the exponent in $O(1)$ independent of $F$. Choose $F$
and then $D$ sufficiently large.
In particular the difference between $D_q(f;W_q)$ and $D_q(f)$
satisfies \eqref{eq:negligible} for the whole list. The same argument
applies to $pm$ in Section~\ref{sec:unbalanced} for $Z\ge x^{0.0002}$,
with the prime and $m$ as the two groups.

\subsection{Divisor bounds and the convolution logarithm}
Write $L=\log x$. We need a divisor bound both for arithmetic
progressions and for two linear polynomials in
Section~\ref{sec:unbalanced}. For fixed $H,\rho>0$ and $1\le w\le x^{O(1)}$,
\begin{equation*}
  \tau(w)^H\ll \sum_{\substack{r\mid w\\r\le x^\rho}}\tau(r)^{H'}
\end{equation*}
with $H'$ sufficiently large. Group the prime factors $\le x^\rho$
with multiplicity into successive blocks of product at most $x^\rho$,
closing a block when the next factor would exceed the limit.
The product of adjacent blocks exceeds $x^\rho$, so both the number
of blocks and the number of larger prime factors are bounded.
Use submultiplicativity and the
largest divisor count of a block, allowing $r=1$. Consequently for
$(u,v)=1$ and an interval of length $J\ge x^\rho$ on which
$|u+vj|\le x^{O(1)}$,
\begin{equation}\label{eq:shortdiv}
 \sum_{\substack{j\ \text{in the interval}\\u+vj\ne0}}
            \tau(|u+vj|)^H\ll J L^{O(1)} .
\end{equation}
Indeed $r\mid u+vj$ requires $(r,v)=1$, leaving $O(J/r)$ choices,
and $\sum_{r\le x^\rho}\tau(r)^{H'}/r\ll L^{O(1)}$.
Taking $u$ to be the least positive representative of a unit
$a\bmod k$, $v=k$ and $\rho=1/4$ gives, for fixed $C>0$,
\begin{equation}\label{eq:divisor}
 \sum_{\substack{n\le3x\\n\equiv a\bmod k}}\tau(n)^C
 \ll_C \frac{x}{k}L^{O_C(1)}
          \qquad ((a,k)=1,\ k\le x^{2/3}).
\end{equation}

We use the convolution logarithm as in
Pouly~\cite[\S6, (6.3)]{Poulymean}. For the subsequent decomposition
see his Sections~8--9, R.~Li~\cite[Sections~10--12]{Lifixed}
and Pouly~\cite[v3, \S\S8--9]{Pouly}. With $z$ as in
\eqref{eq:budget}, put $H(n)=\ind_{n>1,\ P^-(n)>z}$ and let $*$ denote Dirichlet
convolution. For $x<w\le2x$ we have
\begin{equation}\label{eq:logarithm}
       \sum_{j=1}^6\frac{(-1)^{j-1}}j H^{*j}(w)
       =\sum_{\substack{p^h=w\\p>z}}\frac1h .
\end{equation}
Here the series of $\ind_{n=1}+H(n)$ has an Euler product
over $p>z$. Its formal logarithm gives the identity since $z^7>2x$.
For $2\le h\le6$ the congruence $v^h\equiv u\bmod q$ for a unit
$u$ has at most $2h^{\omega(q)}$ solutions by the structure of
the unit groups modulo prime powers.
Thus prime powers with exponent $h$ cost
$\prec 1+x^{1/h}/q$ per modulus, including the coprime mean,
and $\prec x^{1/2+\eta}$ in all.

Partition $(z,2x]$ for each coordinate in \eqref{eq:logarithm} into intervals
of ratio at most $1+L^{-B_2}$, using $L^{O_{B_2}(1)}$ boxes.
For each $q$ retain only boxes whose products lie in $(x,y_q]$,
where $x\le y_q\le2x$. The omitted products in this interval
are within $O(xL^{-B_2})$ of an endpoint and have bounded
multiplicity since $z^7>3x$. Their progression count and coprime
mean together cost $\ll 1+xL^{-B_2}/\varphi(q)$, hence
$\ll Q+xL^{1-B_2}$ in total. Bound the remaining error by the
sum of the absolute discrepancies over all boxes meeting $(x,2x]$,
maximizing the class separately in each box. Choose $B_2$ first
and then the saving in \eqref{eq:negligible}.

\subsection{Lowering the sifting limit}
In a specified coordinate replace $H(n)$ on its interval by
$\ind_{P^-(n)\ge z_0}$. The difference counts $n=pv$ with
$z_0\le p\le z$ and $p\le P^-(v)$. Divide a dyadic prime range
$(Z,2Z]$ into intervals of ratio at most $1+(\log x)^{-B'}$.
For fixed $v$ the size and roughness conditions on $p$ give
an interval. Split the units $v\bmod s_0$ first, so the required
class of $p$ is fixed on each part. Use all contained
subintervals for a lower bound, all intersecting ones for an upper
bound. For any chosen subinterval the remaining restriction is on
$v$ alone. Together with the other coordinates this gives a
divisor-bounded sequence independent of $q$, on a scale comparable
to $x/Z$. Apply Proposition~\ref{prop:small}, splitting into a bounded number of
dyadic intervals if needed. For each remaining tuple there are at
most $O(Z(\log x)^{-B'}+1)$ ambiguous integers, and the number of
tuples is $\ll (x/Z)(\log x)^{O(1)}$. Write $C_-,C,C_+$ for
the lower, original and upper counts of the difference and
$M_-,M,M_+$ for their coprime averages. Then
\begin{equation*}
 |C-M|\le \max_{\pm}|C_\pm-M_\pm|+M_+-M_- .
\end{equation*}
On summing over $q$ the last difference costs at most
$xL^{O(1)}(L^{-B'}+1/Z)$ with the exponent independent of $B'$.
Choose $B'$ large and then the saving in Proposition~\ref{prop:small}
to cover the subdivision. Repeat this one coordinate at a time,
retaining nonnegative weights until all replacements have been made.

In each replaced coordinate expand
\begin{equation*}
     \ind_{P^-(n)\ge z_0}
       =\sum_{\substack{d\mid n\\P^+(d)<z_0}}\mu(d)
\end{equation*}
and retain only $d\le x^{\mu_0}$. On the error support the product
$w$ has a divisor $h$ in $[x^{\mu_0/2},x^{\mu_0/2}z_0]$ with
$P^+(h)<z_0$, obtained by multiplying small primes until the
lower endpoint is reached. For each reduced class the number of
such $w\asymp x$ is at most
\begin{equation*}
 \ll \frac{x}{q}
 \sum_{\substack{h\ge x^{\mu_0/2}\\P^+(h)<z_0}}\frac1h
 \ll \frac{x}{q}(\log x)^{O(1)}
          \exp\big(-\tfrac12\mu_0(\log\log x)^3\big).
\end{equation*}
For the first inequality restrict initially to the short range of
$h$, where $x/(hq)\gg1$, and use $(h,q)=1$.
For the second use Rankin's inequality with exponent $1/\log z_0$.
Cauchy's inequality and \eqref{eq:divisor} absorb any fixed divisor
power in the error. The same argument without the congruence
bounds the coprime average. This is uniform in the selected residue.

\subsection{Completion of up to three intervals}
Fix the short divisors $d_i$ after replacing all the coordinates.
If $(q,\prod d_i)>1$ both counts vanish. Otherwise the free
variables have product in an arbitrary unit class modulo $q$.
Each lies in a fixed class $c_i\bmod s_0$. On the units modulo
$q$ replace each free variable $u_i$ by
\begin{equation*}
 \ol{s_0}u_i\equiv j_i+\ol{s_0}c_i\pmod q,\qquad
 u_i=s_0j_i+c_i .
\end{equation*}
This just changes the product class to another unit $b\bmod q$.
Each new coordinate runs over consecutive residues with
multiplicity, since $j_i$ runs over an interval. We use an
integer translate of this interval and keep the original free
scale as an upper bound for its length.
For one interval the discrepancy is at most one by periodicity.
For two it is $\prec\sqrt q$ by Fourier completion and Weil's
bound. If either frequency vanishes, the complete sum equals
its coprime average. The other
normalized interval transforms are $O(1/|h_i|)$ for centred
representatives, and the complete sum is
$\ll\tau(q)\sqrt{q(h_1,h_2,q)}$. Summation over common divisors
gives the bound, also for intervals longer than $q$.

For three intervals we follow Pouly~\cite[Appendix~A]{Poulycubic}.
We derive the bilinear estimate in his (A.2) below and carry out
the completion for a largest scale up to $x^{0.44}$ in place of $x^{0.41}$.
By Section~\ref{sec:lifts} there are $O(Qx^{-0.001/3})$ moduli
with $f=f_2(q)>x^{0.001}$. Remove them before expanding the short
divisors, at cost $\prec x/q$ each by \eqref{eq:divisor}.
For the rest write $q=fr$ with $r$ squarefree and $(f,r)=1$.
Order the free scales $T_1\le T_2\le T_3$, so that
$T_3\ll x^{0.44}$ and $T_1T_2\ll x^{2/3}$.
For the free intervals $I_i$ put
\begin{equation*}
 G_i(h)=\sum_{u\in I_i}e_q(-hu),\qquad
 F_q(\mathbf h;b)=
   \sum_{\substack{b_1,b_2,b_3\bmod q\\ b_1b_2b_3\equiv b\bmod q}}
         e_q(\mathbf h\cdot\mathbf b).
\end{equation*}
The discrepancy is
\begin{equation*}
 \frac1{q^3}\sum_{\mathbf h\bmod q}\prod_iG_i(h_i)
     \left(F_q(\mathbf h;b)-\frac{\prod_i c_q(h_i)}{\varphi(q)}\right),
\end{equation*}
where $c_q$ is the Ramanujan sum. If any frequency vanishes the
parenthesis vanishes. The Ramanujan term on the remaining frequencies
is $\prec 1/q$, since $\sum_{1\le h\le q/2}(h,q)/h\prec1$.
On $|h_i|\asymp H_i$ put $B_i=\min(T_i,q/H_i)$ and
$\zeta_i=H_i B_i/q$. Then $|G_i|\ll B_i$ and $\zeta_i\le1$.

Fix $d'_i=(h_i,r)$, $D=[d'_1,d'_2,d'_3]$, $g=(d'_1,d'_2,d'_3)$
and $m=r/D$. At $p\mid D$ with one, two or three zero frequencies
the factors at $p$ are $1,-(p-1),(p-1)^2$, respectively. At the
remaining squarefree part the factor is
$m\,{\rm Kl}_3(b\ol{(fD)^3}h_1h_2h_3;m)$, with the hyper-Kloosterman
sum normalized by division by $m$. By the bound of
Deligne~\cite{deligne} in the form of Maynard~\cite[Lemma~20.1]{Maynard}
and the trivial estimate at $f$ we obtain
$|F_q|\prec qfg$. If $D>x^{0.01}$, counting multiples of $d'_i$
and using $g/\prod_i d'_i\le1/D$ gives a contribution
$\prec qx^{-0.009}$.

Otherwise $m\gg x^{0.488}$. Fix $h_3\bmod f$, absorb the factor
at $f$ into the joint weight on $h_1,h_2$ after extracting the
trivial bound, and group by $|h_1h_2|$ and $|h_3|$, separating
the signs. For $J=H_1H_2$, $Z=H_3$, a unit $t\bmod m$ and
divisor-bounded coefficients,
\begin{equation}\label{eq:klthree}
 \sum_{\substack{u\asymp J,\ v\asymp Z\\(uv,m)=1}}
  \alpha_u\beta_v\,{\rm Kl}_3(tuv;m)
 \prec JZ\big(Z^{-1/2}+m^{1/4}J^{-1/2}+m^{-1/4}\big).
\end{equation}
Here apply Cauchy's inequality in $u$ with a smooth majorant.
The diagonal in $v,v'$ costs $\prec JZ$ in the expanded second
moment. We use Maynard~\cite[Lemma~20.2]{Maynard}, which draws
on Polymath~\cite[Corollary~6.26]{Poly}. With $s=m$, $r_1=r_2=1$, $a_1=tv$ and $a_2=tv'$, both shifts
are units modulo the squarefree integer $m$. Each off-diagonal
correlation is
$\prec(1+J/m)\sqrt{m(v-v',m)}$. The sum of
$(v-v',m)^{1/2}$ over $v\ne v'$ is $\prec Z^2$ by divisor
decomposition, which proves \eqref{eq:klthree}.
Since $\zeta_i/\sqrt{H_i}\le\sqrt{T_i/q}$, all the remaining
patterns together cost
\begin{equation*}
 \prec q f^2g\left(\sqrt{T_3/q}+
               \frac{\sqrt{T_1T_2}}{q^{3/4}}+m^{-1/4}\right)
 \prec qx^{-0.017}.
\end{equation*}
Indeed $f^2g\le x^{0.012}$, the number of patterns is $x^{o(1)}$ and
\begin{equation*}
 0.012+\max\left\{\frac{0.44-0.5+\eta}2,\,
           \frac13-\frac38+\frac{3\eta}4,\,-\frac{0.488}4\right\}<-0.017 .
\end{equation*}
Summing both ranges over $q$ and at most $x^{3\mu_0}$ choices
of divisors is permissible since $2\eta+3\mu_0<0.009$.

\subsection{Covering the possible lengths}
For each box meeting $(x,2x]$ in product, fix a real point in it
with product $w\in(x,2x]$, independently of $q$ and $y$.
Denote its coordinate logarithms to base $w$ by $t_1\ge\cdots\ge t_j$.
Then $\sum t_i=1$ and $t_i\ge 0.153-O(1/\log x)$.
We may replace every coordinate below $0.153$ by $0.153$ and
subtract the total change from the largest coordinate. The latter
has room since $j\le6$. These changes affect lengths by bounded
factors, so we take $t_i\ge 0.153$ exactly,
reordering the adjusted exponents if necessary.

When a split into two nonempty groups has both exponents within
$r_0$ of $1/2$ and $j\ge3$, take a group of at least two
coordinates and separate one from the rest. Both parts have length
at least $x^{0.153}$ up to constants, hence exceed the fifth root
of the group length. The first estimate applies, with room for dyadic
subdivisions. If $t_1>1/2+r_0$, lower the sifting limit to $z_0$
only in the first coordinate and count directly after fixing its divisor
and the other coordinates. The total error is
$\ll Q x^{1-t_1+\mu_0}(\log x)^{O(1)}$, acceptable as
$\eta+\mu_0<r_0$.

For one or two coordinates, and for three with $t_1\le 0.44$, use
the preceding completion argument. The remaining cases are as follows.
\begin{itemize}
\item For three coordinates with $t_1>0.44$, the only outstanding
case has $1/2+r_0<t_2+t_3<0.56$. Take $\ell=t_3$ in I.
\item For four, split into $t_1+t_4$ and $t_2+t_3$.
Outside the central range, if the larger sum is at most $0.565$,
apply I with the smaller coordinate of the larger group. Otherwise
\begin{equation*}
 t_2+t_3\le 2(1-t_4)/3\le 2(1-0.153)/3<0.565
\end{equation*}
forces $t_1+t_4>0.565$. Thus $t_4<0.2175$ and $t_2+t_3\ge 0.306$.
If $t_4>0.20$, then $r=t_1+t_4-1/2\le1/2-2t_4<0.10$ and $2r<t_4$.
Use II with $\ell=t_4$ and the original rough coordinate on $t_1$.
If $t_4\le 0.20$, lower the sifting limit only in the first coordinate
and apply the third estimate with $k=t_4$ and $\ell=t_1$.
\item For five, $t_1+t_2\le 1-3(0.153)=0.541$. If this pair
exceeds $1/2+r_0$, take $\ell=t_2$ in I. If the other group
exceeds $1/2+r_0$, put $r=t_3+t_4+t_5-1/2$ and $\ell=t_5$.
Then $r\le 0.1$, $\ell\le 0.20$, and
$2r\le t_5$ follows from $t_3+t_4\le t_1+t_2$. This is II.
\item For six, the first three sum to at least $1/2$ and at most
$0.541$. Outside the central range take $\ell=t_3$ in I.
\end{itemize}
In case I of \eqref{eq:ranges} the inequality $2r\le\ell$ follows from $2(0.065)<0.153$.
Every designated prime coordinate in these applications is at
most $x^{0.2825}$ up to a constant, hence strictly below $z^2$.
Its roughness therefore forces it to be prime. The other parts
are convolutions of original rough coordinates and meet the
condition $P^-(k)>x^{0.14}$. Thus all terms in \eqref{eq:logarithm}
are covered.

\subsection{Summation over the dyadic scales}\label{sec:summation}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
We prove \eqref{eq:main} under the enlarged bounds stated after
the theorem. The box estimates are uniform in the choice of class
and endpoint at each modulus, so we
may sum them by the triangle inequality in \eqref{eq:logarithm}.
Restoring primes dividing $q$ to the mean costs at most
$\omega(q)/\varphi(q)$. For each fixed $s_0,c$ take
$A_1=A+2B_0+10$ and $X_0=X(\log X)^{-A_1-5}$. Up to $X_0$ the
bound $1+X_0/q+X_0/\varphi(q)$ gives
$O(X^{1/2+2\delta}(\log X)^C+X_0\log X)$ after summation.
Split the remaining interval into dyadic pieces, allowing an
incomplete piece. Since $\eta=3\delta$, for $x\gg X_0$ we have
\begin{equation*}
 \frac{X^{t+2\delta}(\log X)^C}{x^{t+\eta}}
 \ll X^{-\delta}(\log X)^{C+(A_1+5)(t+\eta)}=o(1)
 \qquad (t=0,1/2,1).
\end{equation*}
This gives the required bounds at scale $x$ for $|\cA|$ and $b$,
for $q$, and for $|a|$, respectively.
For $q\le 2x^{1/2-\delta}$ we have $s_0q\le x^{1/2-\delta/2}$.
The two prescribed classes give a single reduced class modulo
$s_0q$. The Bombieri--Vinogradov theorem~\cite[Theorem~17.1]{ik}
and the change of mean in Section~\ref{sec:lifts} give a total
error $\ll_D x(\log x)^{-D}$ for every fixed $D>0$.
Here even the bound at a fixed endpoint suffices. Take a mesh of
spacing $x(\log x)^{-D-2}$ on $[x,2x]$ and use the saving
$(\log x)^{-2D-4}$ at each mesh point. The interpolation error is
$\ll 1+x(\log x)^{-D-2}/\varphi(q)$ per modulus.

For larger moduli we use the admissible dyadic blocks, discarding unwanted
moduli in a partial block. After splitting into classes and boxes use
\eqref{eq:negligible} with the exponent increased by the total
logarithmic cost and two further powers for the dyadic sums.
This gives $O(X(\log X)^{-A_1})$ for each fixed $s_0,c$.
Summing over them and restoring the discarded moduli proves
\eqref{eq:main} throughout the enlarged range.
\end{proof}

\section{The central range}\label{sec:central}

Put \(Y=x^{1/2}\) and
\begin{equation}\label{eq:cent-param}
\begin{aligned}
 r_0&=10^{-20},& \rho&=5\cdot10^{-20},&
 \lambda&=4\cdot10^{-17},\\
 E&=Y^\rho,& L&=Y^\lambda,& H&=L^{1/16}=E^{50}.
\end{aligned}
\end{equation}
For integer representatives write the projection in
Section~\ref{sec:reduction} as
\begin{equation*}
 \mathcal P_{q,W}(n;a)=
 \frac1{\varphi(q)}\sum_{\substack{\chi\bmod q\\
 \operatorname{cond}(\chi)\le W}}\chi(n)\ol{\chi(a)}.
\end{equation*}

\begin{proposition}\label{prop:central}
Let \(M=UV\), \(U,V\ge M^{1/5}\), \(MN\asymp x\), and suppose that
\begin{equation*}
 |\log_x M-1/2|\le 2r_0,\qquad
 |\log_x Q-1/2|\le 3\delta .
\end{equation*}
Let $\alpha_u,\beta_v,\xi_n$ be divisor-bounded sequences on
$u\sim U,v\sim V,n\sim N$, respectively. For $W=M^{1/6000}$
and any integer $1\le |a|\le x^{1+3\delta}$ we have
\begin{equation*}
 \sum_{\substack{q\sim Q\\(a,q)=1}}
 \left|\sum_{u,v,n}\alpha_u\beta_v\xi_n
 \left({\bf1}_{uvn\equiv a\bmod q}-{\cal P}_{q,W}(uvn;a)\right)\right|
 \ll x^{1-\rho}.
\end{equation*}
\end{proposition}

We split $\alpha*\beta$ into rational phases with smooth weights
and a remainder of small Gowers $U^3$ norm. In
Lemma~\ref{lem:cent-model} we derive this decomposition from
Lemma~\ref{lem:three}, keeping the density of a single divisibility
condition at the origin of a cube.

There are two places where the size of \(a\) matters. Three
applications of Cauchy's inequality lead to four forms on one
column of a matrix of determinant \(ad\). We control the
multiplicities by discarding large common divisors with \(a\),
then treat the primitive columns uniformly in $ad$. For the
rational phases we complete the smooth weights on their full
support. The same estimate for a pair of columns then applies
with only the two coordinate weights.

\subsection{Completing a column of large determinant}\label{sec:columns}
We prove a version of Theorem~\ref{thm:fractions} with congruence
conditions. We use the lattices of Thrubwell~\cite[\S4.1]{Thrubwell}
and follow Pouly~\cite[Proposition~2.1]{Poulylinear} in grouping
them by their shortest vectors. We normalize the two basis
vectors separately. This gives a common rectangle for the new
variables and bounds the number of changes of basis with the same
kernel. For large $|kD|$ we retain the real correction that
Pouly~\cite[(2.3)]{Poulylinear} absorbs in the error term.
For a related treatment of the displacement see
Pouly~\cite[(11.2)]{Poulyequal}.

Take $r,\eps$ as in Theorem~\ref{thm:fractions} and put
$\sigma=\eps/(3\cdot4^r)$. Let $H_1\ge1$ and let $\mathcal B$
be a convex subset of $[-2H_1Y,2H_1Y]^2$ on which $|v_i|\ge Y/H_1$
for one fixed $i$. A column is primitive if its coordinates are
coprime. Fix an integer $m_0\ge1$ and prescribe
$v\equiv\alpha,\ w\equiv\beta\bmod m_0$, where
$(\alpha_1,\alpha_2,m_0)=1$ and $\det(\alpha,\beta)\equiv D\bmod m_0$.
For each primitive $v$ in its class a complement $w$ with
$\det(v,w)=D$ in the prescribed class exists and is unique modulo
$m_0v$. This follows by completing $v$ to an integral basis of
determinant one.

\begin{lemma}\label{lem:phase}
Let $l_j,f_j$ be as in Theorem~\ref{thm:fractions} and put
$A=\max_j\|l_j\|_\infty$. If $m_0 A\le Y^{\eps/6}$ and
$k,D$ are integers with $1\le H_1^3|kD|\le Y^{3-\eps}$, then
\begin{equation}\label{eq:phase}
 \sum_{\substack{v\in\mathcal B\cap\Z^2,\ v\ {\rm primitive}\\
                  v\equiv\alpha\bmod m_0}}
 e\left(\frac{k w_i}{m_0 v_i}\right)\prod_{j=1}^r f_j(l_jv)
       \ll_{r,\eps} H_1^2 Y^{2-\sigma}.
\end{equation}
\end{lemma}

\begin{proof}
Choose a prime $P\asymp Y^{\eps/3}$ not dividing $m_0kD$.
For large $Y$ this is possible since only $O_\eps(1)$ primes of
this size divide $m_0kD$. We have $m_0 A\ll\sqrt P$ and $Y\gg P^3$.

Each primitive $v$ spans a line modulo $P$. Omit the lines
annihilated by some $l_j$. There are at most $r$ such lines
since $A<P$. Counting modulo $P$ gives $O(H_1^2Y^2/P)$ points
on each. The inverse image of any remaining line is a lattice
of determinant $P$ with shortest length $1\le\lambda_1\ll\sqrt P$
by pigeonholing. Group the lines by dyadic $1\le R\ll\sqrt P$
with $\lambda_1\asymp\sqrt P/R$. There are $O(P/R^2)$ lines
per group since each shortest vector determines its line.

Complete a shortest vector to an oriented basis $B$ and reduce
the second column along the first. Its perpendicular component
has length $P/\lambda_1$. Thus the two columns have lengths
$O(\sqrt P/R)$ and $O(R\sqrt P)$, respectively. In particular,
for any rows $b,b'$ of any two bases in this group,
\begin{equation*}
 |\det(b,b')|\ll(\sqrt P/R)(R\sqrt P)=P.
\end{equation*}
Writing $v=Bh$ and using $\det B=P$, we obtain the common rectangle
\begin{equation*}
 |h_1|\le L_1R,\qquad |h_2|\le L_1/R,\qquad
 L_1=C H_1Y/\sqrt P
\end{equation*}
with $C$ an absolute constant. Even $L_1/R\gg H_1Y/P$.
Since $B$ has rank one modulo $P$ and is invertible at other
primes, $v$ is primitive exactly when $h$ is primitive and
$U=L_Bh\ne0\bmod P$, for any row $L_B$ of $B$ nonzero modulo $P$.

For primitive $h$ choose $u$ with $\det(h,u)=D$ independently
of $B$. For $Bh\equiv\alpha\bmod m_0$ take $w=B(u+zh)/P$ with
\begin{equation*}
 z\equiv-L_Bu/U\bmod P,\qquad
 zBh\equiv P\beta-Bu\bmod m_0 .
\end{equation*}
The first condition gives integrality. The second determines
$z\bmod m_0$ since its right side has determinant zero with
$Bh$ modulo $m_0$. Writing $b$ for row $i$ of $B$, our phase is
$e(k(z+bu/(bh))/(m_0P))$.

Apply Cauchy's inequality in the primitive variable $h$ to the
contribution $S_R$. The rectangle contains $O(L_1^2)$ integral
points. Extend the sum of squares to this whole rectangle,
using zero when $h$ is zero modulo $P$ or imprimitive modulo
$m_0$. For the added terms choose $u$ of determinant $D$ with
$h$ separately over $\R$ and modulo $P,m_0$, always independently
of $B$. Expand in pairs $B,B'$.

If $L_B,L_{B'}$ are proportional, $B'\operatorname{adj}(B)$
vanishes modulo $P$. Its entries are signed determinants of
rows, hence $O(P)$. Thus $B'B^{-1}$ is an integral matrix
with bounded entries. Each $B$ admits only $O(1)$ such $B'$, giving
$O(P/R^2)$ pairs.

Otherwise put $V=L_{B'}h$. For any two rows $a,a'$ we have
\begin{equation*}
 \frac{au}{ah}-\frac{a'u}{a'h}
 =-\frac{D\det(a,a')}{(ah)(a'h)}
\end{equation*}
whenever the denominators are invertible. Applying this over
$\R$ and $\F_P$ and splitting $z-z'$ by the Chinese remainder
theorem gives the pair of factors
\begin{equation*}
 e(\Phi(h))\,\mathcal K(U,V),\qquad
 \Phi(h)=-\frac{kD\det(b,b')}{m_0P(bh)(b'h)},\quad
 \mathcal K(U,V)=\ind_{UV\ne0}\,e_P(c_0/(UV)),
\end{equation*}
where $c_0=k\ol{m_0}D\det(L_B,L_{B'})\ne0\bmod P$ and
$\mathcal K$ vanishes at the poles. The remaining factor from
$z-z'$ is periodic modulo $m_0$, since
$(z-z')h\equiv(\operatorname{adj}(B)-\operatorname{adj}(B'))\beta
\bmod m_0$ on the prescribed classes.
The other weights are a convex cutoff and $2r$ bounded functions
on rows $a_j$ from $l_jB,l_jB'$.

Translate the sum over $h$ by
$\Delta=m_0\sum_j a_j^\perp t_j$, where
$a^\perp=(-a_2,a_1)^{\mathsf T}$, and average over integers
$0\le t_j<P$. This preserves the conditions modulo $m_0$.
The two column bounds give
\begin{equation}\label{eq:displacement}
 \frac{|\Delta_1|}{L_1R}+\frac{|\Delta_2|}{L_1/R}
 \ll_r \frac{m_0 A P^2}{H_1Y}\ll P^{-1/2}.
\end{equation}
Counting endpoints on horizontal and vertical lines bounds the
change in the cutoff by $O(L_1|\Delta_1|/R+L_1R|\Delta_2|)$
in $\ell^1$, hence by $O_r(L_1^2P^{-1/2})$ by \eqref{eq:displacement}.
Also $|b\Delta|+|b'\Delta|\ll_r m_0 A P^2$ by the row determinant
bound. On the overlap all four denominators $bh,b'h,b(h+\Delta)$
and $b'(h+\Delta)$ have modulus at least $Y/H_1$. Taking differences
of the two reciprocals in turn and using $|\det(b,b')|\ll P$ gives
\begin{equation*}
 |\Phi(h+\Delta)-\Phi(h)|
 \ll_r \frac{H_1^3|kD|}{Y^3} A P^2\ll P^{-1/2}.
\end{equation*}
We may therefore keep the real phase fixed at the same cost.

For the argument with four forms see also
Pouly~\cite[\S11]{Poulyequal}. For fixed $h$ each weight misses
its own variable $t_j$.
Each row from $B$ is proportional to $L_B$ modulo $P$ with
nonzero multiplier, so its step fixes $U$ and runs through $V$.
The steps from $B'$ reverse these roles. Leave one variable of
each kind free. For each other $t_j$ apply Cauchy's inequality
in all variables except $t_j$, including earlier copies.
This removes its weight and duplicates $t_j$. Thus the
$4^{r-1}$th power of the absolute average is bounded by the
average over all copies of the absolute inner average in
the two free variables. For fixed copies, relabel these variables
by the translated $U,V$. Each remaining weight is independent
of one of them, so their product has the form $F(U)G(V)$ with
$|F|,|G|\le1$.
Taking differences of copies gives independent uniform
increments $t,s\in\F_P^{r-1}$, and the alternating kernel is
zero at the poles and elsewhere equals
\begin{equation*}
 e_P(c_0 A(U,t)A(V,s)),\qquad
 A(U,t)=\sum_{\omega\in\{0,1\}^{r-1}}
 \frac{(-1)^{|\omega|}}{U+\omega\cdot t}.
\end{equation*}
Coincident shifts cost $O_r(P^{-1})$ by the union bound.
Discard the zero rows and columns at the poles. For distinct shifts
each fibre has size at most $2^{r-1}$ by clearing denominators,
since the poles are simple. Grouping by values gives two vectors
of $\ell^2$ norm at most $(2^{r-1}P)^{1/2}$. The Fourier matrix
$(e_P(c_0uv))_{u,v}$ has norm $\sqrt P$, so the normalized inner
average is $O_r(P^{-1/2})$. Taking roots gives $O_r(P^{-2/4^r})$,
also for $r=1$ when there are no copies.

Since $2/4^r\le1/2$, each nonproportional pair costs
$\ll_r L_1^2P^{-2/4^r}$ before the Cauchy factor. Bounding the
proportional pairs trivially, we obtain
\begin{align*}
 |S_R|^2&\ll_r L_1^4\left(\frac{P}{R^2}
             +\frac{P^2}{R^4}P^{-2/4^r}\right),\\
 |S_R|&\ll_r H_1^2Y^2\left(\frac{P^{-1/2}}R+
                         \frac{P^{-1/4^r}}{R^2}\right).
\end{align*}
Both sums over dyadic $R$ are geometric. Since
$P^{-1/4^r}\asymp Y^{-\sigma}$, this proves \eqref{eq:phase}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fractions}]
Take $v=(q,n)^{\mathsf T}$, $D=-1$, $m_0=1$ and $i=1$.
Then $qw_2-nw_1=-1$ gives $w_1\equiv\ol n\bmod q$.
Apply Lemma~\ref{lem:phase} with $H_1=1$.
\end{proof}

\subsection{The uniform part}

We follow Zhou~\cite[Proposition~2.1, Sections~3--5 and~9]{Zhou}
in separating the zero frequency in the complementary column.
He applies Proposition~2.1 with $D=-ad$, $a$ fixed and
$|D|\le Y^{8\cdot10^{-6}}$. Here we allow $1\le |a|\le Y^2E$.
We use Lemma~\ref{lem:phase} for the nonzero frequencies and
a Gowers norm for the zero frequency.

We use the Gowers norms with probability measure on finite cyclic groups.
Thus \(\|F\|_{U^j}^{2^j}\) is the average of
\(\prod_{\omega\in\{0,1\}^j}{\cal C}^{|\omega|}
 F(t+\omega\cdot{\bf h})\) over \(t,{\bf h}\), where \({\cal C}\)
denotes conjugation. Functions supported on subintervals of
the centred representatives \((-P_0/2,P_0/2)\) are extended by zero
to \(\mathbb F_{P_0}\). We set functions on the integers equal to zero
at nonintegral arguments. The next estimate allows an arbitrary
weight on the moduli when we treat the remainder in the model.

\begin{lemma}\label{lem:cent-det}
Let \(Y/E\le M_1,N,Q\le YE\), \(1\le |a|\le Y^2E\), and let
\(100M_1<P_0<20000M_1\) be prime. Suppose \(F,\alpha,\beta\) are
\(1\)-bounded and supported on \(m\sim M_1,n\sim N,q\sim Q\), respectively.
If \(\|F\|_{U^3(\mathbb F_{P_0})}\le Y^{-c}\) with
\(c=2\cdot10^{-12}\), then
\begin{equation}\label{eq:cent-raw}
 \left|\sum_{\substack{m,n,q\\mn\equiv a\bmod q\\(a,q)=1}}
       F(m)\alpha_n\beta_q\right|\le Y^2 E^{-4}
\end{equation}
for all sufficiently large \(Y\).
\end{lemma}

\begin{proof}
We first record two counts for integral columns \(X,B\) satisfying
\(\det(X,B)=D\ne0\). All integers in these counts have size at most a
fixed power of \(Y\). For \(U_1,V_1\ge1\) the number of pairs with
\(\|X\|_\infty\le U_1,\ \|B\|_\infty\le V_1\) is
\begin{equation}\label{eq:cent-box}
 \ll Y^{o(1)}U_1V_1 .
\end{equation}
We may suppose \(U_1\le V_1\). For \(\|X\|_\infty\asymp U'\)
and \(h=\gcd(X)\) the step between consecutive choices of \(B\)
is \(X/h\). This gives
\(O((U'/h)^2+V_1 U'/h)\) pairs. Sum over \(h\mid D\) and the
dyadic ranges of \(U'\).

In the box of radius \(V_1\) for both columns, imposing any one
nonzero integral linear form of prescribed value gives
\begin{equation}\label{eq:cent-slice}
 \ll Y^{o(1)}V_1
\end{equation}
pairs. Write the rows as \((x_1,y_1),(u_1,v_1)\) and the equation
as \(b x_1+b' y_1+d' u_1+e' v_1=w\). After permuting rows or columns
we may take \(b\ne0\), with the corresponding sign for \(D\).
Elimination gives
\begin{equation*}
 (b y_1+d' v_1)(b u_1+b'v_1)
   =(bw-(be'-b'd')v_1)v_1-b^2D.
\end{equation*}
Each nonzero right side gives \(Y^{o(1)}\) possibilities. There are
at most two exceptional \(v_1\), each giving \(O(V_1)\) choices.

\medskip\noindent\emph{Amplification.}
We use the amplification of Duke, Friedlander and
Iwaniec~\cite[(3.4)--(3.7)]{DFI} in the form of Pouly~\cite[v2, \S2]{Pouly}.
Keeping the same prime \(\ell\) in the second square will give
an integral determinant parameter \(d\).
Suppose \eqref{eq:cent-raw} fails and denote the sum there by
\(S\). For each \(n\) let \(\mathcal L_n\) be the primes in
\((L,2L]\) coprime to \(n\). Their number is \(\gg L/\log L\).
Insert the average over \(p\in\mathcal L_n\) and group by \(n\)
and \(w=qp\bmod n\). The original congruence implies \((q,n)=1\).
By Cauchy's inequality \(|S|^2\) is at most the product of
\(\sum_{n\sim N}\varphi(n)/|\mathcal L_n|^2
\ll Y^2 E^2(\log L)^2/L^2\) and the sum on the left below. Thus
\begin{equation}\label{eq:cent-cs1}
 \sum_{n\sim N}\sum_{w\bmod n}
 \left|\sum_{\substack{q\sim Q,\ p\in\mathcal L_n\\ qp\equiv w\bmod n\\
                        (qp,n)=(q,a)=1}}
 \beta_q\sum_{mn\equiv a\bmod q}F(m)\right|^2
 \ge Y^2L^2/E^{12}.
\end{equation}
In the expansion of \eqref{eq:cent-cs1} write
\(q_1=gs,\ q_2=gt,\ (s,t)=1\), and denote the two primes by
\(p,\ell\), and the two \(m\)-variables by \(m,m_2\).
The equality \(q_1p=q_2\ell\) costs at most \(Y^{2+o(1)}E^6 L\)
by the divisor bound and the \(O(E^2)\) choices for each \(m\)-variable.
Otherwise \(n\mid q_1p-q_2\ell\) gives \(Y^{o(1)}\) choices.
The terms with \(g>H\) therefore cost
\(\ll Y^{2+o(1)}E^6 L^2/H\), by summing \(Q^2/g^2\).
The cases \(p=\ell\) or \((p\ell,q_1q_2)>1\) cost
\(\ll Y^{2+o(1)}E^6 L\). For the remaining terms write
\begin{equation}\label{eq:cent-r}
 sp-t\ell=rn,\qquad 0<|r|\ll LE^2/g,\qquad (rn,stp\ell)=1.
\end{equation}
We may also impose
\begin{equation}\label{eq:cent-cuts}
 |r|\ge L/H,\quad (r,m)\le H,\quad (m,a)\le H,\quad mn\ne a .
\end{equation}
For fixed \(g,s,m\), the congruence \(mn\equiv a\bmod gs\)
gives \(O(E^2)\) choices for \(n\). Failure of either of the first two
conditions allows \(\ll Y^{o(1)}LE^2/H\) values of \(r\), by summing
over divisors of \(m\) in the second case. For the third condition the
exceptional \(m\) number at most
\(\sum_{h\mid a,\,h>H}2M_1/h\), and the last exception gives
\(Y^{o(1)}\) pairs \(m,n\). Given \(\ell,r,n,g,s\),
reduction of \eqref{eq:cent-r} modulo \(\ell\) leaves \(O(1)\)
choices for \(p\), each determining \(t\), since \((s,\ell)=1\).
There are \(O(E^2)\) choices for \(m_2\). In particular, the first
three exclusions in \eqref{eq:cent-cuts} together cost at most
\begin{equation*}
  Y^{o(1)}\sum_{g\le H}\frac Qg M_1 E^4 L\frac{LE^2}{H},
\end{equation*}
and the last costs \(\ll Y^{o(1)} Q L^2 E^4\).
All exclusions so far cost \(\ll Y^{2+o(1)}E^{20}L^2/H\),
which is negligible since \(E^{32}=o(H)\).

Choose \(su-tv=a,\ 1\le u\le t\). There are integers \(j,k\) with
\begin{equation}\label{eq:cent-jk}
 \ell m=js+rv,\qquad p m_2=kt+ru.
\end{equation}
This follows by multiplying by \(n\) modulo \(s,t\), respectively.
Since \(v=(su-a)/t\), we have
\(|v|\le s+|a|/t\ll YE^2g\), whence
\(|j|,|k|\ll LgE^5\) by \eqref{eq:cent-r}.
Once the quantities in \eqref{eq:cent-jk} are integral, the original
congruences are equivalent to
\begin{equation}\label{eq:cent-local}
 g\ell\mid vp-u\ell+jn,\qquad gp\mid vp-u\ell+kn .
\end{equation}
Indeed $s(vp-u\ell+jn)=\ell(mn-a)$ and
$t(vp-u\ell+kn)=p(m_2n-a)$. Cancelling $s$ and $t$ in the
respective divisibilities requires no coprimality with $g$.

Keep \(g,s,t,\ell\) outside the second application of
Cauchy's inequality, so that the factor
\(\beta_{gs}\overline{\beta_{gt}}\) is removed. There are
\(O(Q^2L)\) outer indices since \(\sum_g g^{-2}\ll1\).
With \(z=(p,r,j,k)\)
and all preceding restrictions retained, we obtain
\begin{equation}\label{eq:cent-cs2}
 \sum_{g,s,t,\ell}
   \left|\sum_z F(m)\overline{F(m_2)}\right|^2
       \ge Y^2 L^3/E^{28}.
\end{equation}
For fixed outer indices and \(p\) there are at most
\(Y^{o(1)}E^4\) choices of \(z\), by \(n\mid sp-t\ell\ne0\) and
the two original congruences. In particular there are at most
\(Y^{2+o(1)}L^2 E^6\) choices of the outer indices and the first
copy, and at most \(Y^{2+o(1)} L^3 E^{10}\) terms in the
expanded square. Denote the second copy by primed variables.
Put
\begin{equation*}
 d=\frac{jr'-j'r}{\ell}=\frac{r'm-rm'}{s}.
\end{equation*}
Here \(d\) is an integer since \((s,\ell)=1\), and \(|d|\ll LE^4\).
Discard \(p=p'\), \(|d|\le L/H^4\) and \(rk'=r'k\).
Given the first copy and \(d\), the congruence \(r'm\equiv sd\bmod |r|\)
leaves \(O(H^2E^2)\) choices of \(r'\), since the step is at least
\(L/H^2\). They determine \(m'\), then \(n'\) has \(O(E^2)\) choices,
and \(p'=(t\ell+r'n')/s\) is fixed. There are \(O(E^2)\)
choices for \(m'_2\). Thus \(|d|\le L/H^4\) costs at most
\(O(LE^6/H^2)\) second copies per first copy. Also \(rk'=r'k\)
gives \(rp'm'_2=r'p m_2\), so \(p'\mid pm_2\) since
\((p',r')=1\). This or \(p'=p\) allows \(Y^{o(1)}\) primes
and hence \(Y^{o(1)}E^4\) second copies. The total discarded
is \(\ll Y^{2+o(1)}E^{12}L^3/H^2\).
This is negligible in \eqref{eq:cent-cs2} since \(E^{40}=o(H^2)\).

\medskip\noindent\emph{Four linear forms.}
Set \(X=(m,m')^{\mathsf T}\) and define \(B=(b,b')^{\mathsf T}\) by
\begin{equation*}
 (\ell X,B)=
 \begin{pmatrix}j&r\\ j'&r'\end{pmatrix}
 \begin{pmatrix}s&t\\ v&u\end{pmatrix}.
\end{equation*}
Consequently \(\det(X,B)=ad,\ sb=t\ell m+ar\), and
\begin{equation}\label{eq:cent-recover}
 s=\frac{r'm-rm'}d,\quad t=\frac{r'b-rb'}{\ell d},\quad
 v=\frac{jm'-j'm}d,\quad u=\frac{jb'-j'b}{\ell d}.
\end{equation}
Since \(t/s\asymp1\) and \(|r|/s\ll LE^3/Y\),
we have \(\|B\|_\infty\ll LYE^4\), even if \(b,b'\) have
opposite signs. For each nonzero \(d\) use
\eqref{eq:cent-box} with radii \(2M_1\) and \(O(LYE^4)\).
Summing over \(|d|\ll LE^4\) gives at most
\(Y^{2+o(1)}L^2E^9\) matrices. Also
\((m,b)\le(m,ar)\le(m,a)(m,r)\le H^2\), and likewise for
\(m',b'\).
In particular \(b,b'\ne0\), since \(m,m'>M_1>H^2\). The identity
\(s(pm-b)=r(mn-a)\) shows that \(pm-b\ne0\).

For each matrix let $\pi=(g,\ell,p,r,j,k,p',r',j',k')$
range over its admissible indices. The two variables $m_2,m'_2$ are the forms
\begin{equation}\label{eq:cent-directions}
 L_{\pi,1}(B)=\frac{b+(k-j)t}{p},\qquad
 L_{\pi,2}(B)=\frac{b'+(k'-j')t}{p'}
\end{equation}
with \(t\) as in \eqref{eq:cent-recover}. The determinant of their
coefficient rows is \((kr'-k'r)/(pp'\ell d)\ne0\).
The retained sum in \eqref{eq:cent-cs2} has modulus
\(\gg Y^2L^3/E^{28}\). Removing \(F(m)\overline{F(m')}\)
by Cauchy's inequality and using the matrix count gives
\begin{equation}\label{eq:cent-cs3}
 \sum_{X,B}\left|\sum_\pi
    \overline{F(L_{\pi,1}(B))}F(L_{\pi,2}(B))\right|^2
      \ge Y^2 L^4/E^{70}.
\end{equation}

In each application of Cauchy's inequality we take the full
arithmetic range of the outer variables, including points at
which the removed coefficient vanishes. No support condition
on a discarded weight remains in the inner square.

For a prescribed direction and fixed \(X,B\) we adapt the
multiplicity argument of R.~Li~\cite[Lemma~4.3]{Lifixed}
and Pouly~\cite[\S3, (3.17)--(3.18)]{Poulydet}.
Here the restriction \((m,a)\le H\) is what makes the bound for
\((m,b)\) independent of \(|a|\).
Suppose the first row has the direction of a primitive integral row
\((a_1,a_2)\). For some nonzero integer \(u_0\),
\begin{equation*}
 (\ell d+(k-j)r',-(k-j)r)=u_0(a_1,a_2),\qquad
 p\ell d m_2=u_0(a_1b+a_2b').
\end{equation*}
If \(p\nmid u_0\), then \(p\mid a_1b+a_2b'\ne0\).
Otherwise \(p\mid k-j\), by \((p,r)=1\), and hence
\(p\mid b\ne0\) by \eqref{eq:cent-directions}.
For a direction arising in \eqref{eq:cent-cs3} all the integers here
are polynomially bounded. Thus there are \(Y^{o(1)}\) possibilities
for \(p\), and equally few for \(r\mid pm-b\ne0\), using \((s,r)=1\).
The determinant determines \(d\). For fixed \(g\), the two congruences
\begin{equation*}
 r'm\equiv rm'\pmod d,\qquad r'b\equiv rb'\pmod d
\end{equation*}
restrict \(r'\) to a class with step \(|d|/(m,b,d)\ge L/H^6\).
There are \(O(H^6E^2/g)\) choices, as \(g\le H\).
Next \(\ell\mid r'b-rb'\ne0\), and \(r'\mid p'm'-b'\)
leaves \(O(H^2)\) choices for \(p'\) by \eqref{eq:cent-cuts}.
Now \(s,t\) follow from \eqref{eq:cent-recover}, \(u,v\) from
\(su-tv=a\) and the range of \(u\), and then \(n,n',j,j'\) are fixed.
We count \(m_2,m'_2\) \emph{separately} by their congruences modulo
\(gt\), at a cost \(O(E^4)\), before recovering \(k,k'\).
Summing \(H^8 E^6/g\) over \(g\le H\), with the divisor losses,
gives at most \(Y^{o(1)}H^8E^6\) indices. Interchanging
the copies handles the second row. Multiplication by the
\(Y^{2+o(1)}L^3E^{10}\) bound for the triples \(X,B,\pi\)
shows that the four possible coincidences of directions between
the groups in \eqref{eq:cent-cs3} together cost at most
\begin{equation*}
  Y^{2+o(1)}L^3H^8 E^{16}=o(Y^2L^4/E^{70}).
\end{equation*}
Here \(H^8E^{86}=L^{243/400}\).

Fix both index groups and \(d\). They consist of at most \(21\)
integers of modulus \(\le L^2\), giving \(O(L^{42})\) choices.
Since \(E^{70}<L\), for some choice we have
\begin{equation}\label{eq:cent-four}
 \left|\sum_{\det(X,B)=ad}\mathcal W(X,B)
       \prod_{i=1}^4 F_i(\lambda_i(B))\right|\ge Y^2/L^{50}.
\end{equation}
The \(F_i\) are \(F\) or \(\overline F\), the four forms are pairwise
nonproportional, and \(\mathcal W\) encodes admissibility.

\medskip\noindent\emph{Removing the large divisors.}
In \eqref{eq:cent-four}, for each group recover \(s,t,v,u\) by \eqref{eq:cent-recover},
\(n,n'\) by \eqref{eq:cent-r} and \(m_2,m'_2\) by
\eqref{eq:cent-directions}. For integral recovered variables
impose \eqref{eq:cent-local} and its primed counterpart, and
require \((gst,a)=1\). To check sufficiency, invert the matrix
identity defining \(B\). Its determinant and \(\det(X,B)=ad\)
give \(su-tv=a\), so \((s,t)=1\) by \((st,a)=1\). The lifts
\eqref{eq:cent-local} restore both original congruences, forcing
\((n,gst)=(n',gst)=1\). The range \(1\le u\le t\) makes the
solution for \(u,v\) unique.
The exclusions involving \(p,\ell,p'\) are small modulus conditions,
and \((sp,t\ell)=1\) gives the coprimality in \eqref{eq:cent-r}.
The inequalities on all lengths and on \(u\) are linear.
We use \(pm\ne b\) and its primed analogue for the last condition
in \eqref{eq:cent-cuts}, splitting into strict inequalities.
The conditions on \((m,r),(m',r')\) are periodic.

We first fix $h=\gcd(B)$ on the original set of matrices.
Since $h\mid ad$, $h\mid r'b-rb'=\ell d t$ and $(t,a)=1$, we have
\begin{equation*}
                 h\mid (ad,\ell dt)=|d|(a,\ell).
\end{equation*}
There are $Y^{o(1)}$ choices for $h$, and
\begin{equation*}
 \|B/h\|_\infty\ge
 \frac{\ell|d|t}{h(|r|+|r'|)}\ge\frac{t}{|r|+|r'|}
 \gg \frac{Y}{LE^3}>Y/L^2 .
\end{equation*}
We keep this set of possible $h$ throughout the divisor expansion.
The lower bound then uses only $h\mid\ell |d|$ and the length
conditions, even in terms where $(t,a)=1$ is no longer imposed.
We may now omit the
redundant tests $(s,t)=1$, $(nn',gst)=1$, $(rn,stp\ell)=1$
and its primed counterpart, retaining the periodic tests.
The test $(g,a)=1$ is constant. In each group the remaining tests
have the form $f((w,a))$, with $f(b)=\ind_{b=1}$ for $w=s,t$
and $f(b)=\ind_{b\le H}$ for $w=m,m'$. Write
\begin{equation*}
 f((w,a))=\sum_{\substack{h_0\mid |a|\\h_0\mid w}}c_{h_0},\qquad
 c_{h_0}=\sum_{e\mid h_0}\mu(h_0/e)f(e),\qquad |c_{h_0}|\le\tau(|a|).
\end{equation*}
Each \(w\) is a nonzero integral value of a rational linear form,
with \(|w|\le YL\). For \(h_0>L^{55}\) fix each such multiple of
\(h_0\), clear the denominator and use \eqref{eq:cent-slice}
in a box of radius \(YL^2\). This costs at most
\(Y^{o(1)}(Y^2L^3/h_0+YL^2)\).
There are \(Y^{o(1)}\) divisor tuples and their coefficients
are \(Y^{o(1)}\).

The large divisors therefore cost $o(Y^2/L^{50})$.
Write $B=h v,\ X=w,\ D=-ad/h$, reusing $v,w$ for columns.
Then $|D|\ll Y^2 LE^5$ and $v$ is primitive.
Absorb \(h\) into the four forms. Put \(K=L^{500}\).
For at least one choice the triangle inequality gives
\begin{equation}\label{eq:cent-primitive}
 \left|\sum_{\substack{\det(v,w)=D\\v\ {\rm primitive}}}
       \mathcal W_1(v,w)\prod_{i=1}^4 F_i(\lambda_i(v))\right|
       \ge Y^2/K ,
\end{equation}
where \(Y/K\le\|v\|_\infty\le YK,\ \|w\|_\infty\le YK\).
The indicator \(\mathcal W_1\) uses linear inequalities with integer
coefficients of modulus \(\le K\) and residue conditions modulo
\(m_0\le K\). Each \(\lambda_i\) has coefficients of height at
most \(K\), where height is the maximum of the absolute numerator
and the denominator in lowest terms. We include all denominators
in \(m_0\). To see the modulus bound, put
$J_\pi=g\ell|drr'|pp'$ for each group. The denominators in
\eqref{eq:cent-recover}, \eqref{eq:cent-r} and
\eqref{eq:cent-directions} divide $J_\pi$. So do the moduli
$g\ell,gp,gp',p,p',\ell,|r|,|r'|$.
There are at most eight retained divisors $h_i$ of $a$, so we can take
\begin{equation*}
 m_0=J_{\pi_1}^2J_{\pi_2}^2\prod_i h_i\le L^{56+8\cdot55}<K .
\end{equation*}
Substitution of $hv$ increases no denominator. Clearing $J_\pi$
in each inequality gives coefficients of size at most $L^{50}$
by the same formulas, since $h\le L^4$ and the fixed indices
are bounded by $L^2$. The constant terms in the inequalities
may be arbitrary real numbers.

\medskip\noindent\emph{Returning to the four forms.}
We apply Lemma~\ref{lem:phase} with $r=4$, $\eps=1/2$,
$H_1=K$ and $\sigma=1/1536$. Since $\log_Y K=2\cdot10^{-14}$,
for $1\le |k|\le K^{50}$ and $1\le |D|\le KY^2$ we have
$K^3|kD|\le K^{54}Y^2\le Y^{5/2}$.
Use a bounded number of disjoint rectangles for $v$, taking
$|v_i|\ge Y/K$ on each, and set $s=w_i/v_i$. The other coordinate
of $w$ is $s v_j\pm D/v_i$ with the sign fixed by $i$. In particular
$|s|\le K^2$. Subdivide the two coordinates of $v$ into intervals
of length at most $YK^{-12}$ and $s$ into intervals of length at
most $K^{-12}$, using $O(K^{40})$ cells in all. Within a cell
the coordinates of $w$ vary by $O(YK^{-9})$, including the term
$D/v_i$. Freeze the real inequalities in $\mathcal W_1$ at one
point of each cell. A change puts a nonconstant integral linear
form within $O(YK^{-8})$ of its boundary. These boundary
hyperplanes are common to all cells. Each pair belongs to just
one cell and the enlarged box has radius $O(K^3Y)$.
By \eqref{eq:cent-slice} the total error is
$O(Y^{1+o(1)}K^3(1+YK^{-8}))=o(Y^2/K)$.

Fix a retained cell, and residues $\alpha,\beta$ passing the
periodic tests and the compatibility tests in \eqref{eq:phase}.
There are $O(K^{44})$ choices in all. Write $I$ for the interval
of $s$. For each primitive $v$ the number of permitted complements
is the indicator of $I/m_0$ modulo one evaluated at
$w_i/(m_0v_i)$ for any one such complement. To apply
\eqref{eq:phase} clear the two denominators in each $\lambda_j$,
and include the division in the definition of $f_j$, giving zero
on nonintegral arguments. The resulting rows have height at most
$K^3$, so $m_0 A\le K^4\le Y^{1/12}$ as required.

Split the real and imaginary parts of each weight into positive
and negative parts. Apply the Erd\H{o}s--Tur\'an inequality to each
nonnegative product with $H_2=\lfloor K^{50}\rfloor$. The weighted
case follows by rational approximation and repetition of points.
By \eqref{eq:phase}, the error in replacing the indicator by
$|I|/m_0$ for each cell and pair of residues is
\begin{equation*}
 \ll (KY)^2/H_2+K^2Y^{2-1/1536}\log(2H_2).
\end{equation*}

Only the approximation errors are estimated separately. In the
constant term we first recombine the products to recover the
original complex weights, then expand primitivity by M\"obius inversion.
Dropping divisors $b>K^{50}$ costs
$O(\sum_{K^{50}<b\le KY}(KY/b)^2)=O(Y^2K^{-48})$ per choice.
For each remaining $b$ the restrictions $b\mid v$ and
$v\equiv\alpha\bmod m_0$ give at most one class modulo
$m_1=[b,m_0]$. Substitute $v=v_0+m_1u$.
The four arguments are integral affine forms in $u$ by the
periodic tests. Their slopes have size at most $2K^{52}$,
so their nonzero pairwise determinants have modulus at most
$8K^{104}<P_0$.
Each side of the rectangle for $u$ has length $<P_0/2$.
The four arguments belong to the centred representatives,
since the frozen inequalities put them in $(M_1,2M_1]$ up to
$O(YK^{-11})$.

Identify each coordinate interval with its image modulo $P_0$
and expand the two indicators in characters with total absolute
mass $O(\log^2 P_0)$. Each resulting character can be absorbed
in the last two factors since their slopes span the dual plane.
Apply Cauchy's inequality successively along the kernels of
the last three slopes. Each kernel maps onto the field under
the first slope, so the resulting three independent increments
give the Gowers $U^3$ norm of $F$, as in
R.~Li~\cite[Lemma~3.2]{Lifixed}. Thus the sum for one divisor
is $\ll P_0^2 Y^{-c}\log^2 P_0$. The total bound for
\eqref{eq:cent-primitive}, apart from the boundary error, is
\begin{equation*}
 \ll K^{44}\big(Y^2K^{-48}+K^2Y^{2-1/1536}\log(2H_2)
           +K^{50}P_0^2Y^{-c}\log^2 P_0\big)=o(Y^2/K),
\end{equation*}
since $P_0\ll YE$ and
\begin{equation*}
 47\log_Y K<1/1536,\qquad
 96\log_Y K+2\rho<100\log_Y K=c.
\end{equation*}
This contradicts \eqref{eq:cent-primitive}.
\end{proof}

\subsection{Three slopes at a product spacing}\label{sec:three}

We reprove the estimate of Pouly~\cite[Theorem~1.3 and
\S\S5--8]{Poulylinear} with his $\gamma=8c$. We use the reduction
of Pei~\cite[\S4]{Pei} to a moving frequency interval and
the three shifts of Pouly~\cite{Poulyshifts}. Following
Pouly~\cite{Poulylinear}, we divide the cube into two affine
bases. We choose a column common to two differencing scales.
This gives the same rational approximation test for the original
intervals and for their differences.

\begin{lemma}\label{lem:three}
Let $MN=X$, $X^{8c}\le M\le N$ for a fixed $c>0$, and let
$p\asymp X$ be prime. For distinct $c_i\in\F_p$ and
$1$-bounded $f_i$ on $\F_p$ with $\min_i\|f_i\|_{U^2}\le X^{-c}$,
we have, uniformly for $|\alpha_m|,|\beta_n|\le1$,
\begin{equation*}
 \frac1X\sum_{m\sim M,n\sim N}\alpha_m\beta_n
 \av{x\in\F_p}\prod_{i=1}^3 f_i(x+c_i mn)
       \ll_c X^{-c/(16\cdot10^6)} .
\end{equation*}
\end{lemma}

\begin{proof}
The implied constants may depend on the comparison constants for
$p\asymp X$. Within this proof write $\|t\|$ for distance
to zero in $\mathbb T=\R/\Z$, $\partial_y g(x)=g(x+y)\ol{g(x)}$
and $\widehat g(\xi)=\av{x\in\F_p}g(x)e_p(-\xi x)$. Put
\begin{equation*}
 S=X^{c/(2\cdot10^6)},\quad R=\lfloor M/S^3\rfloor,\quad
 D=S^{520},\quad Z=D^{132},\quad Q=Z^{24}.
\end{equation*}
Since $Z<S^{70000}$, we have $M\ge S^{16\cdot10^6}\ge QZ^{100}$.
Also $MR=o(p)$.

\medskip\noindent\emph{The moving interval.}
Let $m\sim M$ and $|h|\le2N$ be uniform integers. For any
$b_h\in\mathbb T$, $\ell\in\F_p^\times$ and $1$-bounded $g$
with $\|g\|_{U^2}\le X^{-c}$ we shall prove
\begin{equation}\label{eq:movwin}
 \av{h,m}\sum_{\|m\xi/p-b_h\|\le S/N}
 |\widehat G_{m,h}(\xi)|^2\ll S^{-1},
 \qquad G_{m,h}=\partial_{\ell mh}g .
\end{equation}
To see why this suffices, take $f_3$ to have small norm and put
$a_i=c_i-c_1$, $d=a_3-a_2$. Translate $x$ by $-c_1mn$.
Cauchy's inequality in $n$ removes $\beta_n$. Open the square
with copies $m',x'$ and apply Cauchy's inequality in $m,m',x,x'$
to remove the weights in $m,m'$ and both copies of $f_1$.
Opening at $n,n+h$ and averaging in $x,x'$ bounds the fourth
power in the lemma by a constant times
\begin{equation*}
 \av{h,m,m'}\left|\frac1N\sum_{n,n+h\sim N}
 L_{m,h}(n)\ol{L_{m',h}(n)}\right|,\quad
 L_{m,h}(n)=\sum_\xi
 \widehat{\partial_{a_2mh} f_2}(-\xi)
 \widehat{\partial_{a_3mh} f_3}(\xi)e_p(dm\xi n).
\end{equation*}
The coefficients have absolute sum at most one by Parseval.
The geometric sum costs $O(S^{-1})$ outside
$\|d(m\xi-m'\xi')/p\|\le S/N$. Inside, fix $h,m',\xi'$ and
apply Cauchy's inequality in $m,\xi$ and Parseval to the
$f_2$ factor. The other factor is at most the square root of
the inner average in \eqref{eq:movwin} maximized over $b_h$,
with $g=f_3(d\,\cdot)$, $\ell=a_3/d$ and frequency $d\xi$.
Summing the primed coefficients and averaging in $h$ gives
$O(S^{-1/2})$ by \eqref{eq:movwin}, as required.

\medskip\noindent\emph{Three rows.}
We need the following count for $Z^{100}\le L\le N_0$.
Fix an integer $a\sim L$ and $\alpha,b\in\mathbb T$. Assign frequencies
$\xi=\xi_x,\zeta=\zeta_y\in\mathbb T$ to columns $x\sim L$
and rows $y\sim L$, respectively, with
$\|y\zeta-b\|\ll Z/N_0$. Among pairs satisfying
\begin{equation}\label{eq:rowpair}
 \|(x-a)(\zeta-\alpha)+(y-a)(\xi-\alpha)\|\ll Z/N_0
\end{equation}
all but $O(L^2/Z)$ have $\|q\zeta\|\le Z^{30}/(LN_0)$ for some
$1\le q\le Z^{23}$. This also holds for product weights of mass
at most one at each vertex, by independently sampling one frequency
at each vertex and allowing a missing choice.

We give the two elementary estimates used below. For the linear
estimate see Zhou~\cite[Lemma~6.1]{Zhou} and compare
Pouly~\cite[(5.1)]{Poulylinear}. If $\|un+v\|\le w=o(\varrho)$
at $\ge\varrho L$ integers in an interval of length $\le4L$,
$\varrho L\to\infty$, some $q\ll\varrho^{-1}$ satisfies
$\|qu\|\ll w/(\varrho L)$. Indeed take a reduced approximation
$A/q$ with $q\le\lceil8L\rceil$, $|u-A/q|\le1/(8qL)$.
There are $O(1+qw)$ possible classes modulo $q$, giving the
bound on $q$. In one class the extreme hits are $\gg q\varrho L$
apart and the drift is at most $1/2$, hence at most $2w$.
If instead $\|\lambda n^2+\mu n+\nu\|\le w$ on $\ge\varrho L$
integers $n\sim L$, $w=o(\varrho^7)$ and $\varrho^4L\to\infty$, then
\begin{equation*}
 q\ll\varrho^{-7},\qquad L^2\|q\lambda\|+L\|q\mu\|\ll\varrho^{-7}w
 \qquad\text{for some integer }q\ge1 .
\end{equation*}
Indeed $\gg\varrho^2 L$ differences $h'$ occur $\gg\varrho^2 L$
times each by counting pairs. The linear estimate on differencing
gives $\|2rh'\lambda\|\ll\varrho^{-2}w/L$ with one $r\ll\varrho^{-2}$
for $\gg\varrho^4L$ such $h'$. Applying it in $h'$ gives
$q_0\ll\varrho^{-6}$ with $L^2\|q_0\lambda\|\ll\varrho^{-6}w$.
Apply it once more to $\|q_0(\mu n+\nu)\|\ll\varrho^{-6}w$
and multiply the resulting denominator by $q_0$.

Suppose at least $L^2/Z$ pairs fail the asserted approximation.
Join $x$ to $y$ for each such pair. At each of the two scales $H=CZ,L/Z^5$
partition the $x$ interval into blocks of length at most $H$,
using $O(L/H)$ blocks. Discard pairs for which the row $y$ has
fewer than $\tau H/Z$ original neighbours in that block.
This costs $O(\tau L^2/Z)$ pairs per scale. Take $\tau$ small
and then $C$ large. Some $x_0$ retains $\gg L/Z$ neighbours.
Each has $\gg H/Z$ original neighbours in the block of $x_0$
at distance $\gg H/Z$ from it, at either scale. Thus each of
these rows admits a proportion $\gg Z^{-2}$ of all pairs of
columns in the two blocks. Some pair shares $\gg L/Z^3$ of
these rows with $x_0$. Its distances from $x_0$ satisfy
$1\le r\ll Z$ and $L/Z^6\ll s\le L/Z^5$.

Take differences in the argument of the norm in \eqref{eq:rowpair}
from the smaller column to the larger in each pair. Write $u,u'$
for the differences in $\xi_x$ corresponding to $r,s$, respectively.
For the common rows we obtain
\begin{equation*}
 e_y\equiv r(\zeta-\alpha)+(y-a)u\pmod1,\quad
 |e_y|\ll Z/N_0,\qquad
 \|s e_y+(y-a)(ru'-su)\|\ll Z^2/N_0 .
\end{equation*}
Thus $\|(y-a)(ru'-su)\|\ll Z^{-4}$. The linear estimate gives
$q_1\ll Z^3$ with centred residue $\beta$ of $q_1(ru'-su)$
of size $\ll Z^{-1}/L$. Both $q_1s e_y$ and $(y-a)\beta$ are
$o(1)$, so $|q_1s e_y+(y-a)\beta|\ll q_1Z^2/N_0$ over the reals.
Dividing by $q_1s$ and putting $\lambda=-u-\beta/(q_1s)$,
$\mu=r\alpha-a\lambda$ gives
$\|r\zeta-\lambda y-\mu\|\ll Z^8/(LN_0)$, whence
$\|\lambda y^2+\mu y-rb\|\ll Z^8/N_0$.
The quadratic estimate gives $q'\ll Z^{21}$ with
$\|q'r\zeta\|\ll Z^{29}/(LN_0)$, a contradiction since
$q'r\ll Z^{22}$.

\medskip\noindent\emph{Separating the directions.}
We give the box argument behind the three shifts, following
Kravitz, Kuca and Leng~\cite[Lemma~6.1]{KKL} and
Pei~\cite[Appendix~A]{Pei}. Work on
$K_L=(\Z/\lceil10L\rceil\Z)\times\F_p$ and put
\begin{equation*}
 A_L(\theta)=\{(t,-\theta t):1\le t\le T_L\},\qquad
 T_L=\lfloor L/400\rfloor .
\end{equation*}
For multisets $A_i$ let $u_i$ independently be the difference
of two uniform samples from $A_i$. We count sums and differences
of multisets with multiplicity. Write
$\cB(A_1,\ldots,A_k;V)=\av{z,u}D_uV(z)$, where
$D_uV(z)=\prod_\omega{\cal C}^{|\omega|}V(z+\omega\cdot u)$
over the $k$-cube. With $u'=(u_1,\ldots,u_{k-1})$ this equals
$\av{z,u'}|\av{a\in A_k}D_{u'}V(z+a)|^2$.
For $1$-bounded functions with $V$ supported on $m\sim L$,
\begin{equation}\label{eq:boxrow}
 |\av{(m,x)\in K_L}V(m,x)g_1(x+\theta_1m)g_2(x+\theta_2m)|^4
 \le\cB(A_L(\theta_1),A_L(\theta_2);V).
\end{equation}
Average translates along the first set and square by Cauchy's
inequality, removing the invariant $g_1$. Open the square and
repeat along the second set to remove both copies of $g_2$.
No first coordinate wraps on the support.

For any $1$-bounded $V$ and multisets $K_n',A_n'$ indexed by a uniform $n$,
with independent copies $i,j$ of $n$,
\begin{equation}\label{eq:boxsplit}
 (\av n\cB(K_n',A_n';V))^8
 \le\av{i,j}\cB(K_i',K_j',A_i'-A_j';V).
\end{equation}
Take the conjugate of the box average, which is real, and
remove the vertex at zero by Cauchy's inequality in $z$.
Fix $i,j$ and independent steps $h_i,h_j$ from $A_i',A_j'$.
The remaining average has the form
$\av{z,u_i,u_j}F(z)G_i(z+u_i)G_j(z+u_j)$ with
$F(z)=V(z+h_i)\ol{V(z+h_j)}$, $|G_i|,|G_j|\le1$ and
$u_i=a_i'-a_i$ from $K_i'$, likewise for $j$.
For fixed $a_i',a_j'$ translate $z$ by $a_i+a_j$. The product becomes
\begin{equation*}
 F(z+a_i+a_j)G_i(z+a_i'+a_j)G_j(z+a_j'+a_i).
\end{equation*}
The factor $G_i$ is independent of $a_i$ and $G_j$ of $a_j$.
Apply Cauchy's inequality with the $a_i$ average inside the
square and then with the $a_j$ average inside. The independent
copies give the bound $\cB(K_i',K_j';F)$ for the fourth power.
Jensen's inequality and the fact that $h_i-h_j$ is a step from
$A_i'-A_j'$ give \eqref{eq:boxsplit}. Extra fixed directions are allowed
by conditioning on their steps and using Jensen.

Take $K_n'=A_M(n)$, $A_n'=A_M(n+\theta)$ with $1\le n\le R$,
and put
$\cB_2(V)=\av n\cB(K_n',A_n';V)$,
$\cB_3(U)=\av{i,j,k}\cB(K_i',K_j',K_k';U)$.
With $\partial_y$ acting in the second coordinate,
\begin{equation}\label{eq:boxmove}
 \cB_2(V)^{64}\ll R^{-2}
  +\big(\av{|y|\le8MR}\cB_3(\partial_y V)\big)^{1/2}.
\end{equation}
The exponent $64=8^2$ comes from applying \eqref{eq:boxsplit}
twice. The first application gives $K_n',K_k',A_n'-A_k'$.
Fix $k$ and repeat in $n$.
The fourth entry accompanying $K_i',K_j',K_k'$ is now
$(A_i'-A_k')-(A_j'-A_k')$. Its sample $(v,-\theta v+\beta)$
has law $\pi(v,\beta)$ given by independent $t_i,t_j,t_k,t'_k$
in $[1,T_M]$ with
\begin{equation*}
 v=t_i-t_k-t_j+t'_k,\qquad \beta+kv=-(i-k)t_i+(j-k)t_j .
\end{equation*}
Here $v,\beta$ lift uniquely at these sizes. In the last
square average condition on $v$, moving its average outside
the square by Jensen. The common shift cancels, leaving the
three directions applied to $\partial_y V$ with weights
\begin{equation*}
 \sum_v\frac{\sum_\beta\pi(v,\beta)\pi(v,\beta+y)}
                 {\sum_\beta\pi(v,\beta)}
 \le\sum_v\max_\beta\pi(v,\beta),\qquad |y|\le8MR ,
\end{equation*}
omitting zero denominators. The case $i=j=k$ costs $R^{-2}$.
Otherwise let $J$ be the maximum absolute coordinate of
$(i-k,j-k)$ divided by its gcd. At fixed $v,\beta$ the second
equation permits $O(1+T_M/J)$ pairs $t_i,t_j$ and then at most
$T_M$ choices remain. Thus each weight is $\ll1/(MJ)$.
For $A\ge1$ the proportion with $J<R/A$ is $O(1/A)$ by
counting $O(J)$ primitive pairs and $\le R/J$ multiples per height.
For the rest use $O(A/(MR))$ and include all triples by positivity.
Optimizing in $A$ gives \eqref{eq:boxmove}.

\medskip\noindent\emph{The eight frequencies.}
Let $U$ be $1$-bounded on $K_M$, supported on $m\sim M$.
Write $U_m(x)=U(m,x)$ and suppose that
$\widehat U_m(\xi)\ne0$ implies $\|m\xi/p\|\le4S/N$.
Put
\begin{equation*}
 \cR=\{\xi\in\F_p:\|q\xi/p\|\le4qS/X
            \text{ for some }1\le q\le Q\},\qquad
 E(U)=\av{m\sim M}\sum_{\xi\in\cR}|\widehat U_m(\xi)|^2 .
\end{equation*}
We claim
\begin{equation}\label{eq:boxcube}
 \cB_3(U)\ll D^{-1}+D^{14}S^4(Z^{-1}+E(U))^{1/2}.
\end{equation}

Each step has multiplier
$\av{n}|\av{1\le t\le T_M}e(t(\tau-n\xi/p))|^2$
at a dual point $(\tau,\xi)$. Set $(D_1,D_2,D_3)=(D,D^2,D^4)$.
If the multiplier exceeds $1/D_i$, the geometric sum gives
$\|\tau-n\xi/p\|\ll D_i/M$ for $\gg R/D_i$ indices $n$.
The linear estimate gives $q\ll D_i$ with
$\|q\xi/p\|\ll D_i^2/(MR)$. For $C$ sufficiently large,
\begin{equation*}
 \Phi_i(t)=2\sum_{1\le q\le CD_i}
             (1-\|qt\|MR/(CD_i^3))_+
\end{equation*}
is therefore at least one at $t=\xi/p$.
A triangle $(1-\|t\|/w)_+$, $w<1/2$, is a normalized interval
autocorrelation, with nonnegative Fourier coefficients summing
to one. Thus $\Phi_i(\xi/p)$ is the multiplier of a positive
measure of mass $O(D_i)$ in the second coordinate. Convolve
step $i$ with it. The old multiplier is at most the new one
plus $1/D_i$. For fixed other steps the base average is an
autocorrelation, so Parseval bounds the total cost of the three
replacements by $O(D_1^{-1}+D_1/D_2+D_1D_2/D_3)=O(D^{-1})$.

Fix the first coordinates $m,h_1,h_2,h_3$ of base and steps,
of joint mass $O(M^{-4})$ before convolution. In a contributing
cube the rows $m_\omega=m+\omega\cdot h$ lie in $(M,2M]$ without
wrap. Expand in the second coordinate with $t_\omega=\xi_\omega/p$,
$s_\omega=(-1)^{|\omega|}$. The original conditional step
multipliers have modulus at most one. The base and the three
triangles impose
\begin{equation*}
 \sum_\omega s_\omega t_\omega=0\ \text{in }\mathbb T,\qquad
 \left\|\sum_{\omega_i=1}s_\omega t_\omega-a_i/q_i\right\|
      \ll D_i^3/(MR),\qquad q_i\le CD_i .
\end{equation*}
There are $O(D^{14})$ triples of fractions modulo one, counting
multiplicity. The columns $s_\omega(1,\omega_1,\omega_2,\omega_3)^t$
on $A=\{000,100,010,001\}$ and on its complement form two
unimodular bases by reflection. Fixing either set puts each
remaining frequency in an arc of length $O(D^{12}/(MR))=o(1/M)$.
It meets at most one cluster about a multiple of $1/m_\omega$,
of radius $4S/(m_\omega N)$ and containing $O(S)$ grid points.
Thus each side admits $O(S^4)$ completions. Cauchy's inequality
and Parseval on the complement give, for one triple of fractions,
\begin{equation*}
 \ll S^4\left(\sum_{\xi_A\ {\rm admitting\ a\ completion}}
          \prod_{\omega\in A}|\widehat U_{m_\omega}(\xi_\omega)|^2
                                                        \right)^{1/2}.
\end{equation*}

Average the four rows on $A$ independently under the root by
Jensen, since they determine $m,h$. Set
$(a,x,y)=(m_{000},m_{010},m_{001})$ and
$(\alpha,\xi,\zeta)=q_1(t_{000},t_{010},t_{001})$.
The opposite face $\omega_1=0$ has the negated fraction by
the base relation. Using the support condition on row $011$ gives
$\|(x+y-a)(\xi+\zeta-\alpha)\|\ll q_1(S/N+D^3/R)$.
Subtracting the row tests on $a,x,y$ and using
\begin{equation*}
 (x+y-a)(\xi+\zeta-\alpha)-x\xi-y\zeta+a\alpha
 =(x-a)(\zeta-\alpha)+(y-a)(\xi-\alpha)
\end{equation*}
gives \eqref{eq:rowpair} with $L=N_0=M$ and $b=0$,
since $D^4S^3\ll Z$.
The squared weights have mass at most one on each row.
The unused row $100$ costs at most one after normalization.
The count gives $O(Z^{-1})$ under the root unless
$\|q\zeta\|\le Z^{30}/M^2$ for some $q\le Z^{23}$.
Then $y$ times the centred residue is $o(1)$ and hence at most
$4qq_1S/N$ in modulus by the row test. Thus $\xi_{001}\in\cR$
since $qq_1\le CDZ^{23}\le Q$. This costs $O(E(U))$ and proves
\eqref{eq:boxcube}.

\medskip\noindent\emph{The translated intervals.}
For fixed $h$ let $V=V_h$ vanish off $m\sim M$ and put
\begin{equation*}
 \widehat V_m(\alpha)=
 (1-\|m\alpha/p-b_h\|N/(2S))_+\widehat G_{m,h}(\alpha).
\end{equation*}
Translating a triangle only changes the phases of its Fourier
coefficients, so $|V|\le1$. Then $U=\partial_y V$ satisfies
the support condition of \eqref{eq:boxcube}. For $q\mid m$,
$q\le Q$, put $L=M/q$ and
\begin{equation*}
 W(q,m,h)=\max_{\alpha:\widehat V_m(\alpha)\ne0}
 \sum_{\|q(\beta-\alpha)/p\|\le4S/(LN)}|\widehat V_m(\beta)|^2 .
\end{equation*}
Set $W(q,m,h)=0$ if $\widehat V_m$ vanishes identically. We first show
\begin{equation}\label{eq:boxpack}
 \av{h,m}\sum_{q\mid m,\ q\le Q}W(q,m,h)\ll Z^{-1/4}\log X .
\end{equation}
Fix $q,h$, write $m=qu$ and take a maximizing $\alpha$ on
each nonempty row. Put $f(u)=q\alpha/p$, so
$\|u f(u)-b_h\|\le2S/N$. Retain first the rows for which
$\|v f(u)\|>Z^{30}/(LN)$ for all $1\le v\le Z^{23}$.
On them define $P$ on $K_L$ by
\begin{equation*}
 \widehat P_u(\beta)=
 (1-\|q\beta/p-f(u)\|LN/(8S))_+\widehat G_{qu,h}(\beta),
\end{equation*}
and set $P=0$ elsewhere. Again $|P|\le1$.
On retained rows $\av x P_u(x)\ol{G_{qu,h}(x)}\ge W(q,qu,h)/2$
by Parseval. Hence the mean $w$ of the retained masses over all
$u\sim L$ satisfies $w^4\ll\cB(A_L(0),A_L(\ell qh);P)$
by \eqref{eq:boxrow}.

On rows $a,x,y,d=x+y-a$ a contributing parallelogram requires
four frequencies with alternating sum zero. Multiplying by $q/p$
gives $\|f(a)+f(d)-f(x)-f(y)\|\le32S/(LN)$.
Multiply by $d$ and use the four row tests. The common $b_h$
cancels, giving \eqref{eq:rowpair} with $N_0=N$, $b=b_h$ and
$(\alpha,\xi,\zeta)=(f(a),f(x),f(y))$. Thus only $O(L^3/Z)$
triples contribute, each with probability $O(L^{-3})$ and
conditional average bounded by one. Hence $w\ll Z^{-1/4}$.
Summing the proportions $O(1/q)$ gives the logarithm.

On the remaining rows all counted $\beta$ satisfy
$\|vq\beta/p\|\le Z^{31}q/X$ for some $q\le Q,v\le Z^{23}$,
since $Z^{30}+4vS\le Z^{31}$. As $vq<p$, this gives at most
$O(Q^2 Z^{54})=O(Z^{102})$ frequencies in all. For each,
\begin{equation*}
 \av{h,m}|\widehat G_{m,h}(\beta)|^2
 \ll N^{-1}+X^{o(1)}\av{y\in\F_p}|\widehat{\partial_y g}(\beta)|^2
 \le N^{-1}+X^{-4c+o(1)} .
\end{equation*}
Indeed $h=0$ gives the first term. Otherwise $\ell mh\bmod p$
determines $O(1)$ products $mh$, each with $X^{o(1)}$ factorizations.
Parseval in $y$ gives $\sum_\xi|\widehat g(\xi)\widehat g(\xi-\beta)|^2
\le\|g\|_{U^2}^4$. Since $|\widehat V_m|\le|\widehat G_{m,h}|$,
allowing $\tau(m)$ repetitions proves
\eqref{eq:boxpack}, since $4c\le1/2$ and
$Z^{102+1/4}<S^{103\cdot70000}<S^{8\cdot10^6}=X^{4c}$.

For $\partial_y V_m$ the transform at $\xi$ is
$\sum_\alpha \widehat V_m(\alpha)\ol{\widehat V_m(\alpha-\xi)}
e_p(\alpha y)$. In its square average over $|y|\le8MR$
the geometric kernel has absolute row sums $O(S\log X)$.
Indeed there are $O(S)$ grid points per cluster about
$(b_h+j)/m$, and between clusters at cyclic index distance
$j'\ge1$ the kernel is $O(m/(MRj'))$.
Thus the mean square is
$\ll S\log X\sum_\alpha|\widehat V_m(\alpha)\widehat V_m(\alpha-\xi)|^2$.
For contributing $\xi\in\cR$ take a reduced $j/q$, $q\le Q$,
within $4S/X$ of $\xi/p$. Then $\|mj/q\|\le12S/N<1/q$,
so $q\mid m$. At fixed $\alpha$ the sum over $\xi$ of the second
squared factor is bounded by $\sum_{q\mid m,\ q\le Q}W(q,m,h)$.
By Parseval and \eqref{eq:boxpack},
\begin{equation*}
 \av{h,|y|\le8MR}E(\partial_y V_h)
 \ll S(\log X)^2 Z^{-1/4}\ll D^{-32}.
\end{equation*}

Finally $C_h=\av{(m,x)\in K_M} V_h(m,x)\ol{G_{m,h}(x)}$
with product zero off $m\sim M$ is nonnegative and dominates the inner average in
\eqref{eq:movwin} up to a constant. For $1\le n\le R$,
$\|V_m(\cdot+nm)-e(nb_h)V_m\|_2\ll RS/N\le S^{-2}$.
Translate $x$ by $nm$ in $C_h$, make this replacement and
apply \eqref{eq:boxrow} with slopes $n,n+\ell h$.
Averaging in $n$ gives $C_h\ll S^{-2}+\cB_2(V_h)^{1/4}$
with $\theta=\ell h$. By \eqref{eq:boxcube} and Jensen,
the mean of $\cB_3(\partial_y V_h)$ is
$\ll D^{-1}+D^{14}S^4D^{-16}\ll D^{-1}$.
Hence \eqref{eq:boxmove} gives
\begin{equation*}
 \av h C_h\ll S^{-2}+(R^{-2}+D^{-1/2})^{1/256}\ll S^{-1},
\end{equation*}
since $D=S^{520}$ and $2\cdot64\cdot4=512<520$.
This proves \eqref{eq:movwin} and the lemma.
\end{proof}

\subsection{The convolution model and its exponent}\label{sec:model}

We now derive the estimates of Pouly~\cite[Proposition~9.1]{Poulylinear}
for the convolution in Proposition~\ref{prop:central}. In the notation
of his (9.1)--(9.2) we take $X=M$, $W_0=\widehat B$, $K=B$
and $T=R^2$.
\begin{lemma}\label{lem:cent-model}
Let $M=UV$, $\min(U,V)\ge M^{1/5}$ and $C=\alpha*\beta$, where
$\alpha$ and $\beta$ are $1$-bounded sequences supported on
$u\sim U$ and $v\sim V$, respectively.
Put $R=M^{1/600}$, $T=R^2$, and take a prime $4000M<P_0<8000M$.
Fix $\Psi\in C_c^\infty((1/2,5))$ equal to one on $[1,4]$ and
$B\in\mathcal S(\R)$ with $\widehat B\in C_c^\infty((-1,1))$
and $\widehat B(0)=1$, using $\widehat B(t)=\int_\R B(s)e(-ts)\dd s$.
With $r_j$ the Ramanujan sum set
\begin{equation*}
 G(m)=\Psi(m/M)\sum_{j\le R}\sum_{w\ge1}
 \frac{C(w)}w r_j(m-w)T B(T\log(m/w))\quad(m>0),
 \qquad F_0=C-G,
\end{equation*}
where $G(m)=0$ for $m\le0$. Then
\begin{equation}\label{eq:cent-model}
 \begin{aligned}
 \|G\|_\infty&\le M^{o(1)},&
 \sup_{\xi\in\R}\left|\sum_m F_0(m)e(-m\xi)\right|
 &\le M^{1+o(1)}R^{-1/2},\\
 \|F_0\|_{U^3(\F_{P_0})}&\ll M^{-3\cdot10^{-12}}.
 \end{aligned}
\end{equation}
For arbitrary coefficients the right sides are multiplied by
$\|\alpha\|_\infty\|\beta\|_\infty$.
\end{lemma}

\begin{proof}
We follow Pouly~\cite[\S\S9--11]{Poulylinear} and use the cube
argument of Pei~\cite[Lemmas~5.7 and~5.10]{Pei}. For a large
conductor or Mellin frequency we rescale at one vertex. This
avoids expanding the eight divisibility conditions
in~\cite[Appendix~A]{Poulylinear}.
We prove the bounds for $1$-bounded coefficients. The general
case follows by homogeneity. Here $\ll_*$ allows a factor $M^{o(1)}$.

\medskip\noindent\emph{Additive approximation.}
By Poisson summation, the transform of $G$ at $\xi$ is
\begin{equation*}
 \sum_{\substack{j\le R,\ h\bmod j\\(h,j)=1}}
 \sum_{\theta\in\xi-h/j+\Z}\sum_w C(w)e(-w\xi)D_w(\theta),
\end{equation*}
where, on substituting $s=T\log(m/w)$ in the integral,
\begin{equation*}
 D_w(\theta)=\int_\R B(s)\Psi(w e^{s/T}/M)e^{s/T}
        e\big(-w\theta(e^{s/T}-1)\big)\dd s .
\end{equation*}
For $M\le w\le4M$ and each fixed $A>0$,
\begin{equation*}
 |D_w|+|w\partial_wD_w|\ll_A (1+M|\theta|/T)^{-A},\qquad
 D_w=1+O((1+M|\theta|)/T).
\end{equation*}
Indeed $e^{s/T}\asymp1$ on the support, and differentiating
the phase with $w\partial_w$ costs $O(|s|M|\theta|/T)$.
For $M|\theta|>T$ integrate by parts $A+2$ times (rounding up)
using the rapid decay of $B$ and its derivatives.
The approximation follows from $\int B=1$.
The spacing $R^{-2}$ leaves at most one term with
$|\theta|\le R^3/M$, the others costing $\ll_* M R^{-2}$.
If $|\theta|\le2R/M$ this term reproduces the transform of $C$
within $\ll_* M/R$. Otherwise, including the case of no such term,
Dirichlet approximation gives $(a,d)=1$,
$R<d\le M/R$, $|\xi-a/d|\le1/(d\lfloor M/R\rfloor)$.
Uniformly in $z$, Cauchy's inequality in $v$ gives
\begin{equation*}
 \left|\sum_{w\le z}C(w)e(-w\xi)\right|^2
 \ll_* M\left(V+\sum_{1\le h\le2U}
           \min(V,\|h\xi\|_{\R/\Z}^{-1})\right)
 \ll_* M^2/R .
\end{equation*}
Indeed the inner ranges in $v$ are intervals, and each block
of length $d/2$ gives $1/(2d)$-separated points, hence costs
$O(V+d\log(2d))$. Partial summation handles the possible
remaining term and proves the second estimate.

\medskip\noindent\emph{Character expansion.}
For $m>0$ we have
\begin{equation}\label{eq:cent-atoms}
 \begin{gathered}
 G(m)=\Psi(m/M)\sum_{\substack{l\le R\\l\mid m}}
 \sum_{d\le R/l}\sum_{\chi\bmod d}^{*}\int_{-T}^T
 b_{l,\chi}(t)\chi(m/l)e(t\log m)\dd t,\\
 \sup_l\sum_{d\le R/l}\sum_{\chi\bmod d}^{*}
 \int_{-T}^T |b_{l,\chi}(t)|\dd t\ll_*1 ,
 \end{gathered}
\end{equation}
where the star denotes primitive characters, including conductor one.
This gives the first estimate even after any restriction of the
parameters. To verify it, let $j=dr$ and put
\begin{equation*}
 S_{j,\chi}(m)=\sum_{h\bmod j}^{*}\chi(h)e_j(hm)
  =\tau(\chi)\sum_{l\mid(r,m)}l\mu(r/l)\chi(r/l)\ol{\chi(m/l)} .
\end{equation*}
Here the first sum is over units and $\tau(\chi)$ is the Gauss sum.
The identity follows by
M\"obius inversion of $(h,r)=1$ and summing the lifts modulo $d$.
Expand $r_j(m-w)$ by orthogonality on the units as
$\varphi(j)^{-1}\sum_{dr=j}\sum_{\chi\bmod d}^{*}
 S_{j,\chi}(m)\ol{S_{j,\chi}(w)}$ and use Fourier inversion for $B$,
reindexing by conjugation on the $m$ side.
Since $|\tau(\chi)|^2=d$ and $d/\varphi(dr)\ll_*1/r$,
the mass at $l$ is bounded up to $M^{o(1)}$ by
\begin{equation*}
 \sum_{\substack{r\le R\\l\mid r}}\frac lr\sum_{f\mid r}f
 \sum_{d\le R/r}\sum_{\chi\bmod d}^{*}\int_{-T}^T
 \left|\sum_{f\mid w}\frac{C(w)}w\chi(w/f)e(-t\log w)\right|\dd t .
\end{equation*}
For $M^{1/5}/R\le D\le 4M$ and $|a_n|\ll_*1$ we use
\begin{equation*}
 \sum_{d\le R}\sum_{\chi\bmod d}^{*}\int_{-T}^T
 \left|\sum_{n\sim D}\frac{a_n}{n}\chi(n)e(-t\log n)\right|^2\dd t
 \ll_*1 .
\end{equation*}
Indeed the Gram kernel of $D^{-1/2}\chi(n)e(-t\log n)$
on this interval is
$\ll\ind_{\chi=\psi}/(1+|t-s|)+R^2(1+T)/D$
by summing the periodic product against the smooth phase.
The periodic product has mean zero for distinct primitive characters, and the
integral of the phase is $O(D/(1+|t-s|))$.
Thus the absolute row and column integrals are
$O(\log(2T)+R^4T^2/D)$, giving the claim by Schur's test and
$\sum_{n\sim D}D|a_n/n|^2\ll_*1$.
Now put $f_1=(u,f)$, $f_2=f/f_1$, $u=f_1u'$, $v=f_2v'$.
The only extra condition is $(u',f_2)=1$. Applying Cauchy's
inequality and this estimate to the two factors bounds the
sum over $d,\chi,t$ by $\ll_*1/f$, including the $\tau(f)$
splittings and the factor $1/f$ from $1/w$. Summing $l/r$ over
multiples of $l$ proves \eqref{eq:cent-atoms}.

\medskip\noindent\emph{The origin of the cube.}
Write $F=F_0$ and use normalized transforms on $\F_{P_0}$.
By Parseval, $\|F\|_{U^2}^4\le\|\widehat F\|_\infty^2\|F\|_2^2
\ll_* R^{-1}$, so $\|F\|_{U^2}\le M^{-\kappa}$ for $\kappa=1/2500$.
Let $\Lambda(A)$ be the order-three cube average with $A$ at the
origin and $F$ elsewhere, with the usual conjugations.
Then $\|F\|_{U^3}^8=\Lambda(C)-\Lambda(G)$.
For $\Lambda(C)$ write $x=uv$, $y=x+h_1$ and $w_i=h_i-h_1$,
so $w_1=0$.
With $w_2,w_3$ fixed, each vertex of weight $k>0$ is evaluated at
\begin{equation*}
 k\big(y+(1-k)uv/k\big)+\omega\cdot w .
\end{equation*}
Grouping by $k$ gives slopes $0,-1/2,-2/3$.
The last group is a single affine copy of $\ol F$, hence
has the same $U^2$ norm. Divide the functions and weights
by $M^{o(1)}$ majorants at least one. Apply Lemma~\ref{lem:three}
with $X=M$, $p=P_0$ and $c=\kappa$, taking the shorter factor
first since $\min(U,V)\ge M^{1/5}\ge M^{8\kappa}$. As $UV/P_0\ll1$,
\begin{equation*}
 |\Lambda(C)|\ll_* M^{-\kappa/(16\cdot10^6)}.
\end{equation*}

\medskip\noindent\emph{A single large parameter.}
Set $Z=M^{\kappa/4}$. For one term of \eqref{eq:cent-atoms}
without its coefficient write
$A(m)=\Psi(m/M)\ind_{l\mid m}\chi(m/l)e(t\log m)$.
We claim
\begin{equation}\label{eq:cent-one-atom}
 |\Lambda(A)|\ll_* l^{-1}Z^{-1/72}
       \qquad\big(\max(d,|t|)\ge Z\big).
\end{equation}
Every contributing cube lifts to an integer cube, since the
origin and its neighbours lie in $[M/2,5M]$ and $P_0>4000M$.
Write $x=lz$, $h_i=lk_i+r_i$, $0\le r_i<l$, and put
$D=M/l$, $J=\lceil100D\rceil$. For fixed $\mathbf r$ the vertex
functions on $\Z/J\Z$ in representatives $(-J/2,J/2]$ are
\begin{equation*}
 A_l(z)=\Psi(z/D)\chi(z)e(t\log(lz))\quad(z>0),\qquad
 F_\omega(v)=F(lv+\omega\cdot\mathbf r)\quad(\omega\ne0),
\end{equation*}
with $A_l(z)=0$ for $z\le0$ and the integer zero extensions
understood. In either direction the origin
and its neighbours force $|z|\le5D$ and $|k_i|\le6D$. Thus
$|z|+\sum_i|k_i|\le23D<J/2$, and the change of variables gives
\begin{equation*}
 \Lambda(A)=\left(\frac J{P_0}\right)^4
 \sum_{\mathbf r\in\{0,\ldots,l-1\}^3}
 \mathbb E_{z,\mathbf k}
 A_l(z)\prod_{\omega\ne0}\mathcal C^{|\omega|}
                     F_\omega(z+\omega\cdot\mathbf k),
\end{equation*}
where the four variables are independent and uniform modulo $J$.
Gowers--Cauchy--Schwarz gives
\begin{equation*}
 |\Lambda(A)|\ll_* l^3(J/P_0)^4\|A_l\|_{U^3(\Z/J\Z)}
       \ll_* l^{-1}\|A_l\|_{U^3(\Z/J\Z)} .
\end{equation*}
Writing $L_\omega=z+\omega\cdot\mathbf k$ and
$g_t(v)=\Psi(v)e(t\log v)$, extended by zero, we have
\begin{equation*}
 \|A_l\|_{U^3(\Z/J\Z)}^8
 =(D/J)^4\|\chi\|_{U^3(\Z/d\Z)}^8
 \int_{\R^4}\prod_\omega {\cal C}^{|\omega|}g_t(L_\omega)
           \dd z\,\dd\mathbf k + O(d(1+T)/D).
\end{equation*}
Indeed separate residues modulo $d$ in all four variables and
use Riemann sums of mesh $d/D$ on fixed compact support with
first derivatives $O(1+T)$. The integral is
$O((1+|t|)^{-1/4})$. For $|t|\ge1$ discard
$\min |k_i|\le |t|^{-1/4}$ at this cost. On the interval where
all $L_\omega\in[1/2,5]$ the derivative of the alternating
logarithm is
\begin{equation*}
 6k_1k_2k_3\int_{[0,1]^3}(z+u\cdot\mathbf k)^{-4}\dd u .
\end{equation*}
This is monotone and has modulus $\gg |t|^{-3/4}$.
Multiplication by $t$ gives a phase derivative of modulus
$\gg |t|^{1/4}$, so the first derivative test in $z$ gives the bound.

For completeness $\|\chi\|_{U^3(\Z/d\Z)}^8\ll_* d^{-1/9}$.
By the Chinese remainder theorem consider a primitive character
modulo $p^e$. The eighth power of its norm is
\begin{equation*}
 \mathbb E_{a,b}\left|\mathbb E_x
 \chi(x(x+a+b))\ol{\chi((x+a)(x+b))}\right|^2.
\end{equation*}
For $e\ge2$ put $k=\lfloor e/2\rfloor$. On $1+p^{e-k}y$
the character equals $e_{p^k}(cy)$ with $p\nmid c$, by
additivity and primitivity. Average the shift
$x\mapsto x+p^{e-k}y$ in the inner mean. On unit arguments
this forces $p^k\mid ab(2x+a+b)$ by clearing the four
denominators in the alternating sum of reciprocals.
Bound the squared modulus of the inner mean by its modulus. At least one of
the three individually uniform factors must be divisible by
$p^{\lceil k/3\rceil}$, giving $3p^{-k/3}\le3p^{-e/9}$.
For odd $p$ and $e=1$ omit $a=b$ at cost $1/p$. Put
$s=(2x+a+b)/(a-b)$ and $\lambda=((a+b)/(a-b))^2$.
The inner mean becomes $\mathbb E_s\chi(s^2-\lambda)
\ol{\chi(s^2-1)}$. For each fixed $a-b\ne0$ the distribution
of $\lambda$ is bounded by twice the uniform measure.
Opening the square and averaging over all $\lambda$ gives
$O(1/p)$, since the correlation of two distinct translates
of $\chi$ is $-1/p$ by a fractional linear substitution and
$s^2=s'^2$ has density at most $2/p$. There is no primitive
character modulo $2$. The constants over primes cost
$d^{o(1)}$. This proves the asserted bound
and hence \eqref{eq:cent-one-atom}, since $d(1+T)/D\ll R^4/M$.
By \eqref{eq:cent-atoms} and $\sum_{l\le R}1/l\ll\log M$,
all these terms contribute $\ll_* Z^{-1/72}$.

\medskip\noindent\emph{Small conductors and frequencies.}
Let $A$ now denote the remaining part of $G$.
Put $\Delta_y f(x)=f(x)\ol{f(x+y)}$ and
$a_\xi=\max_y|\widehat{\Delta_y A}(\xi)|$.
We show $\|a\|_{\ell^2}\ll_* Z^3$.
Both arguments of $\Delta_y A$ in a nonzero term differ by the
centred representative of $y$. In \eqref{eq:cent-atoms} each
arithmetic factor is supported on at most $d\le Z$ classes
modulo $ld$, and the smooth product has variation $O(Z)$.
Two classes intersect in at most one class modulo
$m=[l_1d_1,l_2d_2]\le R^2$. For each $m$ there are at most
$\tau(m)^2$ pairs $l_1,l_2$. Expanding the class, applying
partial summation and using \eqref{eq:cent-atoms} gives
\begin{equation*}
 a_\xi\ll_* Z^3\sum_{m\le R^2}\frac1m\sum_{b\bmod m}
       (1+M\|\xi/P_0-b/m\|_{\R/\Z})^{-1}.
\end{equation*}
On reduction each fraction of denominator $q$ has weight
$\ll(\log M)/q$. The kernel on the distinct fractions has
row and column sums $O(\log M)$ by their $R^{-4}$ separation
and $P_0\asymp M$. Schur's test gives the claim since
$\sum_{q\le R^2}\varphi(q)/q^2\ll\log M$.

Separate the two faces normal to the third direction. Given
the first two increments their base points are independent.
Cauchy's inequality in those increments, followed by opening
the square of the face containing $A$ and taking the difference
$y$ of its two base points, gives by Fourier inversion
\begin{equation*}
 |\Lambda(A)|^2\ll_*
 \mathbb E_y\sum_\xi a_\xi|\widehat{\Delta_y F}(\xi)|^3
 \le\|a\|_{\ell^2}\|F\|_{U^2}^2\|F\|_{U^3}^4 .
\end{equation*}
Indeed, apply Cauchy's inequality with
$\mathbb E_y|\widehat{\Delta_yF}(\xi)|^2
 =\sum_s|\widehat F(s)|^2|\widehat F(s-\xi)|^2\le\|F\|_{U^2}^4$
and $\mathbb E_y\|\Delta_yF\|_{U^2}^4=\|F\|_{U^3}^8$.
Thus $|\Lambda(A)|\ll_* Z^{3/2}M^{-\kappa}$.
The smallest saving in the eighth power is
$\kappa/(16\cdot10^6)$ from $\Lambda(C)$.
Taking the eighth root and absorbing the factor $M^{o(1)}$ gives
$\|F_0\|_{U^3}\ll M^{-3.125\cdot10^{-12}+o(1)}
\ll M^{-3\cdot10^{-12}}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:central}]
By \eqref{eq:cent-param}, $M/2, M, 2M, 4M, N, Q$ all lie between
$Y/E$ and $YE$, since $MN\asymp x$ and $4r_0<\rho$. Also
$|a|\le Y^2E$ since $6\delta<\rho$. Put
\begin{equation*}
 C=\alpha*\beta,\qquad R=M^{1/600},\qquad T=R^2,\qquad W=R^{1/10}.
\end{equation*}
Choose a prime \(4000M<P_0<8000M\).
Take $G,F_0$ as in Lemma~\ref{lem:cent-model}. By the divisor
bounds $\|\alpha\|_\infty\|\beta\|_\infty\le M^{o(1)}$.
Put $c_3=3\cdot10^{-12}$.

\medskip\noindent\emph{The uniform part and the projection.}
Use $C=F_0+G$ on the whole support $(M/2,5M)$. Restrict $F_0$
to $m\sim M_1$ for $M_1=M/2,M,2M,4M$ in turn. We have
$100M_1<P_0<20000M_1$. Expanding each interval in additive
characters costs $O(\log M)$ in the Gowers bound since linear
twists preserve the norm. We have $M\ge Y^{1-\rho}$ and
$(1-\rho)c_3>c=2\cdot10^{-12}$, so
$M^{-c_3+o(1)}\log M=o(Y^{-c})$.
Lemma~\ref{lem:cent-det} therefore applies after dividing
$F_0,\xi$ by majorants of size $Y^{o(1)}$ at least one. Choosing
the phase of each modulus gives a total of $O(Y^{2+o(1)}E^{-4})$
for the congruence sums with $F_0$.

For a character modulo $q$ of conductor $d'$, expand the inducing
character on classes modulo $d'$ and $(m,q)=1$ by M\"obius
inversion. Each intersection is empty or one class, so the total
mass of the additive Fourier coefficients is at most $d'\tau(q)$.
At most $W\tau(q)$ characters have $d'\le W$. By
\eqref{eq:cent-model} and $\sum_{q\sim Q}1/\varphi(q)\le Y^{o(1)}$
their total contribution for $F_0$ is
\begin{equation*}
 \ll Y^{o(1)}MNW^2R^{-1/2}=Y^{2+o(1)}M^{-1/2000}.
\end{equation*}
For $G$ raise the cutoff from $W$ to $R$. Divide $G$ by
$\max(1,\|G\|_\infty)=Y^{o(1)}$ and apply Cauchy's inequality
and Lemma~\ref{lem:conductors} on each dyadic conductor interval.
Restoring this factor and summing over the conductor intervals
and the same four ranges of $m$ costs
\begin{equation*}
 \ll Y^{o(1)}\left(MN/W+\sqrt{MN}R+M\sqrt N+N\sqrt M\right)
 \ll Y^{2-10^{-10}}.
\end{equation*}

\medskip\noindent\emph{Rational frequencies.}
We follow Pouly~\cite[\S11, in particular (11.6)]{Poulylinear}
in using a prescribed complement for the nonzero frequencies.
Here we keep the smooth weight and use Lemma~\ref{lem:phase}
to allow large $a$. For a different treatment by the estimate
of Bettin and Chandee~\cite[Theorem~1]{BC}, see
R.~Li~\cite[\S9.3]{Lifixed} and Zhou~\cite[\S10]{Zhou}.
Recombine the intervals for $G$. Expanding $r_d$ gives at most
$R^2$ reduced fractions $h/d$, and $\sum_w |C(w)|/w\le Y^{o(1)}$.
For fixed $h/d,w$ the weight on $m$ is $e_d(hm)J(m/M)$ up to
a constant of modulus one, where
\begin{equation*}
 J(u)=\Psi(u)T B(T\log(Mu/w)),\qquad
 \|J^{(i)}\|_\infty\ll_i T^{i+1}.
\end{equation*}
For fixed \(n,q\) with \((n,q)=1\) the means over a common period of
\(e_d(hm){\bf1}_{mn\equiv a\bmod q}\) and
\(e_d(hm){\cal P}_{q,R}(mn;a)\) are both
\begin{equation}\label{eq:cent-mean}
 \frac{{\bf1}_{d\mid q}}q e_d(ha\overline n),
\end{equation}
where the phase is needed only if \(d\mid q\).
If \(d\nmid q\), summing over lifts of a class modulo \(q\)
gives zero. Otherwise expand \(e_d(hm)\) on the units modulo
\(d\) in multiplicative characters. Their lifts to the units
modulo \(q\) have conductor at most \(d\le R\), so the
projection retains the whole expansion. Character orthogonality
evaluates it at \(a\overline n\) and gives \eqref{eq:cent-mean}.
If $(n,q)>1$, both terms vanish.

For each of the at most $R\tau(q)$ projected characters of
conductor $d'\le R$, split each of the at most $d'\tau(q)$
classes above further modulo $d$ to make $e_d(hm)$ constant. On each resulting progression
of step $s$, summing $J(m/M)$ gives $(M/s)\int_{\R}J(u)\dd u$
with error $O(\|J'\|_1)=O(T^2)$. Thus the projected sum is
\eqref{eq:cent-mean} times $M\int_{\R}J(u)\dd u$ up to
$O(Y^{o(1)}R^3T^2/\varphi(q))$.

For the congruence sum, Poisson summation after subtracting the
same mean gives
\begin{equation}\label{eq:cent-poisson}
 \frac Mq\sum_{\substack{j\in\mathbb Z\\ b_0=dj-hq\ne0}}
 \widehat J\left(\frac{Mb_0}{dq}\right)e_q(aj\overline n),
 \qquad
 \widehat J(t)=\int_{\mathbb R} J(u)e(-tu)\dd u .
\end{equation}
Since $dqT/M\le R^3E^2$, integration by parts restricts
\eqref{eq:cent-poisson} to $0<|b_0|\le R^4$ with error
$O_A(Y^{-A})$ for any fixed $A$.

Fix $b_0$. The condition $d\mid b_0+hq$ fixes $q$ modulo $d$.
Split $n$ into at most $d$ classes modulo $d$. For each resulting
class of the primitive column $v=(q,n)^{\mathsf T}$, prescribe a
compatible class of $w^\ast$ modulo $d$ with $\det(v,w^\ast)=-1$.
Then $w_1^\ast\equiv\ol n\bmod q$ and
\begin{equation*}
 e_q(aj\ol n)=e\left(\frac{ab_0 w_1^\ast}{dq}\right)e_d(ahw_1^\ast).
\end{equation*}
The last factor is constant on the prescribed class. The transform
in \eqref{eq:cent-poisson} and the phase chosen to realize the
absolute value depend only on $q$.

Extract $(MT/Q)Y^{o(1)}$ to make both coordinate weights
$1$-bounded. Apply Lemma~\ref{lem:phase} with $r=2$, $i=1$,
$m_0=d$, $H_1=E$ and $\eps=4/5$. Indeed $d\le R\le Y^{2/15}$
and $E^3|ab_0|\le E^4Y^2R^4\le Y^{11/5}$. The saving is
$Y^{1/60}$. Summing over the classes, $b_0$, the fractions
and the convolution index $w$ with weight $|C(w)|/w$, and including
the error in the projected mean, gives
\begin{equation*}
 \ll Y^{o(1)}\left(R^2 R^4 R\frac{MT}Q E^2Y^{2-1/60}
                    +NR^5T^2\right)
 \ll Y^{2-1/1000},
\end{equation*}
since $T=R^2$ and $R^9E^4=M^{3/200}E^4\le Y^{1/64}$.
Adding the preceding estimates gives
$O(Y^{2+o(1)}E^{-4}+Y^{2-10^{-10}})\ll x^{1-\rho}$.
\end{proof}

\section{Spectral estimates for the dispersion sums}\label{sec:spectral}

The dispersion sums in Sections~\ref{sec:offcenter}, \ref{sec:free}
and~\ref{sec:unbalanced} lead to Kloosterman sums at two cusps.
We need to separate a fixed divisor of a Fourier index without
increasing the length in the large sieve. For this we combine the
large sieve in Lemma~\ref{lem:lgs} with the second moment in
Lemma~\ref{lem:prescribed}. We work at arbitrary levels, since
the change of level in Section~\ref{sec:sixth} can introduce square
factors even when the original level is squarefree.
In this section the small power allowed by $\prec$ may be taken
in the product of the level, the spectral bound and the upper
bounds for the indices, with each factor at least two.

\subsection{Fourier coefficients and the Kuznetsov formula}\label{sec:kuznetsov}

We take trivial nebentypus. A Maass form $u$ of eigenvalue
$1/4+\kappa_u^2$ has nonconstant
Fourier terms at the cusp $\mathfrak a$ of the form
\begin{equation*}
  \rho_{u,\mathfrak a}(n)\sqrt y K_{i\kappa_u}(2\pi |n|y)e(nx).
\end{equation*}
Put $r_{u,\mathfrak a}(n)=\rho_{u,\mathfrak a}(n)/
\sqrt{\cosh(\pi\kappa_u)}$. Use the same convention for Eisenstein
series on $\Re s=1/2$, with $\kappa_u=\Im s$, and integrate against
$\dd\kappa_u$. This gives, up to a fixed constant and a phase
independent of $n$, the coefficient
$|n|^{i\kappa_u}\varphi_{\mathfrak b\mathfrak a}(n,s)$ of
Pascadi~\cite[(3.16)]{pascadi2024} for the series induced at $\mathfrak b$.
For a holomorphic form of weight $j$ we multiply the Fourier
coefficient at $n>0$ by $\sqrt{\Gamma(j)}(4\pi n)^{-(j-1)/2}$
and put $r_{u,\mathfrak a}(n)=0$ for $n<0$.
Write $r_u=r_{u,\infty}$ and take the Petersson measure
$\dd x\dd y/y^2$, with the factor $y^j$ in weight $j$.

We use the Kuznetsov formula of Deshouillers and
Iwaniec~\cite{di}, as in
Topacogullari~\cite[Theorem 2.3]{topacogullari} in weight zero.
For scaling matrices $\sigma_{\mathfrak a},\sigma_{\mathfrak b}$,
$m,n>0$ and $\varepsilon=\pm1$ we pair
\begin{equation}\label{eq:kuzpair}
 e\left(\frac{mA+\varepsilon nD}{c}\right)
 \quad\text{with}\quad
 \ol{r_{u,\mathfrak a}(m)}\,r_{u,\mathfrak b}(\varepsilon n),
 \qquad
 \begin{pmatrix}A&*\\c&D\end{pmatrix}
 \in\sigma_{\mathfrak a}^{-1}\Gamma_0(q)\sigma_{\mathfrak b},
 \quad c>0 .
\end{equation}
Expansion of the Poincar\'e series at $\mathfrak a$ and extraction
of the coefficient at $\mathfrak b$ give this conjugation on all
three spectra. For the pairs $(\infty,\infty)$ and
$(\infty,W_L\infty)$ used below, negating the diagonal
entries preserves the set of double cosets, as seen in
Section~\ref{sec:fractions}. We can therefore reverse both
index signs if the first is negative, leaving outside phases
unchanged. At $\infty$ and its Fricke image a Maass cusp form of
definite parity contributes just its parity sign on reflection,
which commutes with dilation and the Fricke involution.

For $z=4\pi\sqrt{mn}/c$ we use the kernels of Blomer and
Khan~\cite[Section~3.3]{blomer},
\begin{equation*}
 \mathcal J_t(z)=\frac{\pi i}{\sinh(\pi t)}
          \big(J_{2it}(z)-J_{-2it}(z)\big),\qquad
 4\cosh(\pi t)K_{2it}(z),
\end{equation*}
for the two signs respectively, taking limits at $t=0$.
The holomorphic kernel $2\pi i^j J_{j-1}(z)$ occurs only
for the positive sign. For a smooth test of compact support
in $(0,\infty)$ the geometric formula integrates these
kernels against the test with measure $\dd z/z$. With the
above $r$, the spectral measures are $1/2$ times counting
measure on Maass cusp forms, $\dd t/(8\pi)$ for each inducing
cusp and $1/(2\pi^2)$ times counting measure on holomorphic
forms. In fact $W_{0,it}(4\pi y)=2\sqrt y K_{it}(2\pi y)$,
so the product of the two coefficients in
Topacogullari~\cite[Theorem~2.3]{topacogullari} contains
$1/4$ of our normalized product in weight zero, and the two
transforms there are twice ours. In weight $j$ the product
contains $1/(4\pi)$ and the transform is $2/\pi$ times ours.
In inequalities we suppress these absolute constants.

For a Maass cusp form write
$\theta_u=2|\Im\kappa_u|$, with $\theta_u=0$ on the other spectra.
For exceptional forms our $\theta_u$ is twice the parameter in
Pascadi~\cite[(3.17) in v3]{pascadi2024}.
In this section put $\theta=7/32$. We use
\begin{equation*}
 \theta_u\le\theta,\qquad
 |\lambda_f(n)|\le \tau(n)n^{\theta/2}
\end{equation*}
for primitive cusp forms $f$, by Kim and Sarnak~\cite[Appendix~2, Proposition~2]{kim}
and Deligne~\cite{deligne}. Here $\lambda_f(n)$ denotes the
normalized Hecke eigenvalue. At primes dividing the primitive
level $l$, $|\lambda_f(p^i)|\le1$ for $i\ge 1$, and
$|\lambda_f(p)|=p^{-1/2}$ if $p\Vert l$.
We use the newform theory in Iwaniec and Kowalski~\cite[Chapter 14]{ik}.

\subsection{Primitive forms and the continuous spectrum}\label{sec:basis}

We record the comparisons from our companion paper~\cite[Lemma~2.1]{Liweights}
in the normalization of Section~\ref{sec:kuznetsov}.

Write $\cB(q,T)$ for a dyadic block of the spectra at level $q$,
with parameter $1+|\kappa_u|$ or the holomorphic weight.
The block $T=1$ contains all exceptional parameters.
Sums over Eisenstein series include integration. Let $\cF(l,T)$
denote the primitive forms of level $l$ in this block.
If $l=h^2$ we include one vector for each primitive character
$\chi\bmod h$, at every $t$ in the given block. The eigenvalues
are
\begin{equation*}
 \lambda_{\chi,t}(n)=\sum_{ab=n}\chi(a)\ol\chi(b)(b/a)^{it}.
\end{equation*}
Here $h=1$ is allowed. We obtain these vectors by a unitary
change of basis among the Eisenstein series attached to the
cusps, as described below. Put
\begin{equation*}
 b_f=\sqrt l\, r_f(1),\qquad
 a_{f,\mathfrak a}(n)=r_{f,\mathfrak a}(n)/r_f(1),
 \qquad a_{f,\infty}(n)=\lambda_f(n)\quad(n>0).
\end{equation*}
We may omit isolated zeros of the denominator on the continuous
spectrum. The following comparison explains why we retain the
weight $|b_f|^2$ when passing to primitive forms.

\begin{lemma}\label{lem:primitive}
For any sequence $z_n$ supported on $1\le n\le N$,
\begin{equation}
 \sum_{u\in\cB(q,T)}\left|\sum_n z_n r_u(n)\right|^2
 \prec \frac1q\sum_{l\mid q}\sum_{g\mid q/l}g
 \sum_{f\in\cF(l,T)}|b_f|^2
          \left|\sum_n z_{g n}\lambda_f(n)\right|^2.
                                                        \label{eq:old2}
\end{equation}
For $f\in\cF(l,T)$ one has $|b_f|\prec1$ and, for cusp forms, $1/|b_f|\prec1$.
Conversely, restricting both sides to Maass cusp forms, we have
\begin{equation}\label{eq:lift}
 \frac1q\sum_{l\mid q}\sum_{f\in\cF(l,T)}
       \left|\sum_n z_n\lambda_f(n)\right|^2
    \prec\sum_{u\in\cB(q,T)}\left|\sum_n z_n r_u(n)\right|^2 .
\end{equation}
\end{lemma}
\begin{proof}
For primitive cusp forms, Blomer and Khan~\cite[(3.8), (11.3)]{blomer}
give the bounds for $|b_f|$ by comparison with the inverse
square root of the adjoint $L$-value. See also Hoffstein and
Lockhart~\cite{hoffstein}.

We use the oldforms of Blomer and Mili\'cevi\'c~\cite{bm}
in the versions of Humphries~\cite[Lemmas~3.13 and~3.15]{humphries}
and Barrett et al.~\cite[(2.21)--(2.25) and Proposition~2.2]{barrett}.
We follow Blomer's corrections~\cite[pp.~7 and~10]{blomercorr}.
In particular, the function $\beta(c)$ after (3.9) of
Blomer and Khan~\cite{blomer} is
$\sum_{b\mid c,\,(b,l)=1}\mu^2(b)/b$.
Above a primitive cusp form $f$ of level $l$ take the orthonormal
vectors indexed by $m\mid q/l$. The vector at $m$ is a sum of
normalized dilates by $g\mid m$ with coefficients $\prec1$.
In the cited formulas the normalization costs a product over
$p\mid m$ of $1+O(p^{-1+\theta})$ for large $p$, with the remaining
factors bounded since $|\lambda_f(p)|\le p^{\theta/2}+p^{-\theta/2}$
at unramified primes. The dilate by $g$ has coefficient
$\sqrt{g}\,r_f(n/g)/[\Gamma_0(l):\Gamma_0(q)]^{1/2}$
for $g\mid n$ and zero otherwise. Thus for $n>0$
\begin{equation}\label{eq:bm}
 r_u(n)=\sum_{g\mid(m,n)}c_u(g)\lambda_f(n/g),
 \qquad |c_u(g)|\prec |b_f|\sqrt{g/q} .
\end{equation}
Here $[\Gamma_0(l):\Gamma_0(q)]=(q/l)\prod_{p\mid q,\,p\nmid l}(1+1/p)$.
Cauchy's inequality in \eqref{eq:bm} gives \eqref{eq:old2}
on both cusp spectra. Retaining $m=1$ gives \eqref{eq:lift}
since $|c_u(1)|^{-1}\prec\sqrt q$ in this case.
The same argument allows a nonnegative weight on each primitive
form in \eqref{eq:lift}, provided we give all vectors above that
form the same weight.

For the continuous spectrum we use the cusp expansion of
Young~\cite[Proposition 4.1, Section 5.2 and Theorem 6.1]{young}.
In the notation of Blomer and Khan~\cite[Section 3.1]{blomer}
the range is $c_\chi\mid M\mid N/c_\chi$ throughout, as in
Blomer~\cite[p.~10]{blomercorr}.
For each $F\mid q$ put $r=(F,q/F)$. The cusps of this type are
$1/(uF)$ for units $u\bmod r$ represented by integers coprime to $q$.
By triviality of the nebentypus the two primitive characters
in Young's expansion coincide, say with $\chi$ of conductor $h\mid r$.
At $s=1/2+it$ the terms are dilates $E_{\chi,\chi}(g z,s)$ with
$g=bF/(ah)$, $a\mid F$, $b\mid q/F$ and $(ab,h)=1$.
Thus $ah\mid F$, $bh\mid q/F$ and $g\mid q/h^2$.
For fixed $F,\chi,a,b$ the coefficient is a character of $u$
times a number of size
\begin{equation*}
           \prec \frac{\sqrt{r/q}}{\varphi(r)}.
\end{equation*}
Here $F N''=q/r$ in Young's notation, and the quotient of
$L$-functions is bounded in modulus by $\prod_{p\mid q}(1-1/p)^{-1}$.
Before dilation, the normalized coefficient of $E_{\chi,\chi}$
at positive $n$ is $c_{\chi,t}\lambda_{\chi,t}(n)$ with
\begin{equation*}
             |c_{\chi,t}|\asymp |L(1+2it,\chi^2)|^{-1}\prec1 .
\end{equation*}
Use $|\tau(\chi)|=\sqrt h$ and
$|\Gamma(1/2+it)|^2=\pi/\cosh(\pi t)$ in Young's
Proposition~4.1, then Blomer and Khan~\cite[(11.3)]{blomer}
for the primitive character inducing $\chi^2$. Its conductor
divides $h$, so the square of its conductor divides $q$.
We need no effective dependence on $\eps$ in this bound.
Removing Euler factors if $\chi^2$ is imprimitive costs at
most $\prod_{p\mid h}(1-1/p)^{-1}\prec1$. Dilation by $g$ gives
the additional factor $\sqrt{g}$ and replaces $n$ by $n/g$,
with zero coefficient unless $g\mid n$.

At $q=h^2$, $F=h$, applying the unitary character transform in
$u$ isolates each primitive $\chi$, since then $a=b=1$.
Its vector is a multiple of $E_{\chi,\chi}$ of modulus
$(h\varphi(h))^{-1/2}$. These are the vectors used in $\cF$.
In particular $|b_f|\asymp (h/\varphi(h))^{1/2}|c_{\chi,t}|$.
At general $q$, distinct primitive characters of conductors
dividing $r$ induce distinct characters modulo $r$. We use
orthogonality in $u$ before applying Cauchy's inequality in
$a,b$. Thus the squared coefficient of each dilate is
\begin{equation*}
       \prec \frac{r}{q\varphi(r)}\,g |c_{\chi,t}|^2
             \prec \frac{g}{q}|b_f|^2 .
\end{equation*}
This proves \eqref{eq:old2} on the continuous spectrum.
\end{proof}

\subsection{The spectral large sieve}

We use only the cusp at infinity and its images by Atkin--Lehner
operators. The latter act unitarily on each spectral subspace,
so the estimate at infinity suffices.
We use the following two forms of the same large sieve.

\begin{lemma}\label{lem:lgs}
Let $T\ge1$ and let $\mathfrak a$ be infinity or its image
under an Atkin--Lehner involution at level $l$.
For $z_n$ supported on $n\asymp N$, we have
\begin{equation*}
 \sum_{u\in\cB(l,T)}
       \left|\sum_n z_n r_{u,\mathfrak a}(n)\right|^2
  \prec (T^2+N/l)\|z\|_2^2 .
\end{equation*}
The same holds for negative indices by reflection, allowing
the reflected cusp. On the primitive spectra this gives
\begin{equation*}
 \sum_{f\in\cF(l,T)}|b_f|^2
       \left|\sum_n z_n a_{f,\mathfrak a}(n)\right|^2
  \prec (lT^2+N)\|z\|_2^2 .
\end{equation*}
\end{lemma}
\begin{proof}
The first inequality is the large sieve of Deshouillers and
Iwaniec~\cite{di}, as stated by Pascadi~\cite[Lemma~3.9 of the published version]{pascadi2024}.
For the second, restrict to the primitive vectors at level $l$
and multiply by $l$.
The unitary change of Eisenstein basis acts on the inducing cusps,
so the same change works at either expansion cusp.
\end{proof}

\subsection{Bessel transforms and the change of level}\label{sec:switch}

We first bound the kernel for small arguments.
For real $t$ or for purely imaginary $t$ with $2|t|\le\theta$,
\begin{equation}\label{eq:smallJ}
 |\mathcal J_t(z)|\ll z^{-2|\Im t|}\log(2/z)
                  \qquad (0<z\le1).
\end{equation}
For $|t|\le1$ this follows by differentiating the series
for $J_\alpha$ in the order between $-2it$ and $2it$.
For real $|t|>1$ use the series and Stirling's formula.

In Section~\ref{sec:sixth} we pass to the geometric side and
back at a different level, as in our companion paper~\cite[Section~4.1]{Liweights}.
For $T_0\ge1$ put
\begin{equation*}
 H(t)=e^{-t^2/T_0^2}\prod_{i=0}^{20}(t^2+(i+1/2)^2),\qquad
 K_H(z)=\int_{\R}\mathcal J_t(z)H(t)t\tanh(\pi t)
                                  \frac{\dd t}{2\pi^2}.
\end{equation*}
We use positivity in the first formula, since $H(t)\gg1$
for real $|t|\le T_0$ and for all exceptional parameters.
In the second formula we take absolute values of the transforms.
For a smooth weight
$W$ of fixed compact support in $(0,\infty)$ the transforms of
$W(z/Z)K_H(z)$ in the geometric Kuznetsov formula for indices
of the same sign satisfy, on the block $T$,
\begin{equation}\label{eq:back}
 \ll_A T_0^{O_A(1)}\, Z^{-1}\min(1,Z^{10})
             \left(1+\frac{T^2}{\max(1,Z)}\right)^{-A}
                           \qquad(A>0).
\end{equation}
Here fixed derivative bounds for $W$ enter polynomially.

Put $\partial=z\partial_z$, $\mathcal L_0=\partial^2+z^2$.
For $Z\le1$ shift the $J_{\pm2it}$ contours to $\Im t=\mp10$.
The polynomial cancels the crossed poles. The series and Stirling's
formula give $\partial^i K_H\ll_i T_0^{O_i(1)} Z^{20}$.

For $F=\mathcal J_t$, $v=\sqrt z F$ satisfies $v''+pv=0$,
$p=1+(1/4+4t^2)/z^2$. Since $2|\Im t|\le7/32$ on the
exceptional spectrum, $1/4+4t^2>0$ there as well. Thus
$(|v|^2+|v'|^2/p)'=-p'|v'|^2/p^2\ge0$.
The leading term of $v$ at infinity is
$-2\sqrt{2\pi}\sin(z-\pi/4)$ for every fixed $t$, with the
corresponding derivative. The energy therefore tends to $8\pi$.
Thus $|F|\ll z^{-1/2}$ uniformly,
also at $t=0$ by continuity. The equation gives
$\partial^i F\ll_i (1+|t|+Z)^i Z^{-1/2}$ for $z\asymp Z\gg1$.
For $J_{j-1}$ use the increasing energy $|v'|^2+p|v|^2$ with
$p=1+(1/4-(j-1)^2)/z^2$ to get the same bound at order zero
when $j-1\le z/2$, and use $|J_{j-1}(z)|\le1$ otherwise.

For bounded $T$ estimate the integral directly. For large $T$
transfer $\mathcal L_0$, symmetric for $\dd z/z$, from the kernel
to $W(z/Z)K_H(z)$. Each transfer gains a factor $O(T^{-2})$.
For $Z\ge1$ the test after $i$ transfers is
$\ll_i T_0^{O_i(1)}Z^{i-1/2}$. In fact
$\mathcal L_0F=-4t^2F$, and in
$[\mathcal L_0,\partial^b]=z^2(\partial^b-(\partial+2)^b)$
the terms of degree $b$ cancel. Commuting $\partial^2$ past
$z^{2a}$ or the cutoff adds at most one derivative of $F$.
Thus each transfer increases $2a+b$ in $z^{2a}\partial^b F$
by at most one, giving the factor $Z/T^2$ when $T^2>Z$.
For the holomorphic kernel let $z_0$ be the lower endpoint of
the support. If $j-1\le z_0/2$ the energy bound holds throughout.
Otherwise $T\gg Z$ and one more transfer absorbs the loss $Z^{1/2}$.
For $Z\le1$ use the shifted bound with $|F|\ll z^{-1/2}$,
transferring for $T\gg1$. This proves \eqref{eq:back}.

\subsection{A second moment for sparse coefficients}

For a single index $n$ coprime to $q$,
Topacogullari~\cite[Lemma~2.7 and the proof of
Lemma~2.9]{topacogullari} gives the bound
$\prec qT^2+\sqrt{nV_*}$ for the sum in Lemma~\ref{lem:prescribed}
before division by $q$, with $c$ the unit mass at $n$. Indeed, take
weight zero, trivial character and the cusp at infinity. Use
Lemma~2.7 for real parameters and $Y=\sqrt{V_*}$ in the estimate
for arbitrary $Y\ge1$ at the end of the proof of Lemma~2.9 for
exceptional parameters. Passing to primitive eigenvalues costs
$\prec q$ by \eqref{eq:lift}, including the multiplicity of oldforms.
For the sharper dependence on $V_*$ at a single index see
our companion paper~\cite[Lemma~6.1]{Liweights}.
See also Jain~\cite[Lemma~6]{Jain} for the exceptional spectrum
and W.~Zhu~\cite[Theorem~1.1]{Zhu} for a short polynomial
times a prescribed Hecke eigenvalue. For \eqref{eq:ocsparse}
we need to retain the size of the support when several indices occur.

\begin{lemma}\label{lem:prescribed}
Let $q$ be a positive integer and $R,T,V_*\ge1$.
Let $c_n$ be supported on $1\le n\le R$ with $(n,q)=1$.
On the Maass cusp spectrum of level $q$, write $f$ for the
primitive form below $u$. Then
\begin{equation}\label{eq:single}
 \frac1q\sum_{\substack{u\ {\rm Maass}(q)\\|\kappa_u|\le T}}
 V_*^{\theta_u}\left|\sum_n c_n\lambda_f(n)\right|^2
 \prec T^2\|c\|_2^2+
  (T^2+\sqrt{V_*})\frac{\sqrt R}q\|c\|_1^2 ,
\end{equation}
where $\prec$ allows a factor $(qRTV_*)^\eps$.
\end{lemma}

\begin{proof}
Use the spectral Kuznetsov formula at infinity
in the normalization of Blomer and Khan~\cite[(3.14)--(3.15)]{blomer}
with coefficients $\ol{c_n}c_{n'}$ at the indices $n,n'$. Take
\begin{equation*}
 h(t)=e^{-t^2/T^2}\big(2+\cos(2t\log V_*)\big)
                       \frac{t^2+1/4}{t^2+4}.
\end{equation*}
The test is nonnegative on the spectrum of weight zero. For an exceptional
parameter $t$ it is $\gg V_*^{2|\Im t|}$, since
$2|\Im t|\le7/32$. For real $|t|\le T$ the test is
$\gg1$. The diagonal costs $O(T^2\|c\|_2^2)$.
After summing in $n,n'$ the continuous spectrum contributes
a nonnegative square and may be discarded.

The geometric kernel in the normalization of Section~\ref{sec:switch}
is bounded by
\begin{equation*}
 \left|\int_{\mathbb R}\mathcal J_t(z)h(t)
                    \,t\tanh(\pi t)\,\frac{dt}{2\pi^2}\right|
       \ll T^2\min\{1,(z V_*)^2\}.
\end{equation*}
For $z\ge1$ use $|\mathcal J_t(z)|\ll z^{-1/2}$ from the proof
of \eqref{eq:back}. For $z<1$ use the series on the real line
if $zV_*\ge1$. If $zV_*<1$, shift the $J_{\pm2it}$ integrals
to $\Im t=\mp1$, respectively.
The rational factor is bounded in $|\Im t|\le1$ and cancels
the poles at $\pm i/2$. On the line $\Im t=\mp u$ with $u=0,1$,
Stirling's formula gives
\begin{equation*}
 \left|\frac{t}{\cosh(\pi t)\Gamma(1\pm2it)}\right|
       \ll (1+|\Re t|)^{1/2-2u}.
\end{equation*}
The remaining series after extracting $(z/2)^{\pm2it}$ and the
reciprocal gamma factor is bounded absolutely. The real line
gives $O(T^{3/2})$ and the shifted lines give $O((zV_*)^2)$.

For a pair of indices in the support put $J=RV_*/q$.
By Weil's bound the geometric sum over the moduli $qk$ for this
pair of indices is
\begin{equation}\label{eq:pairkernel}
 \prec \frac{T^2}{\sqrt q}\sum_{k\ge1}
 \frac{(k,n,n')^{1/2}}{\sqrt k}\min\{1,(J/k)^2\}
 \prec \frac{T^2\sqrt{RV_*}}q .
\end{equation}
Indeed $\sum_{k\le K}(k,n,n')^{1/2}\le K\tau(n)$, so the sum
over $k$ is $\prec J^2$ if $J<1$ and $\prec J^{1/2}$ otherwise.
For the tail absorb $\tau(qk)\ll_{\eps'}(qk)^{\eps'}$ before
summing, with $0<\eps'<\eps/4$. Here the loss is $(qRTV_*)^\eps$.

Summing \eqref{eq:pairkernel} against $|c_nc_{n'}|$ costs
$\prec T^2\sqrt{RV_*}\|c\|_1^2/q$. By the weighted form of
\eqref{eq:lift} in Lemma~\ref{lem:primitive} this and the diagonal
bound the normalized moment over primitive forms of levels
dividing $q$. Each occurs at most $\tau(q)$ times at level $q$,
with the same $\theta_u$. Taking $V_*=1$ on the real spectrum
and $T=1$ on the exceptional spectrum gives \eqref{eq:single}.
\end{proof}

\subsection{Kloosterman sums at two cusps}\label{sec:fractions}

For the formula at the two cusps see Watt~\cite[(3.5)]{Watt1995}
as recorded by Pascadi~\cite[(3.12)]{pascadi2024}.
We recall the calculation of K{\i}ral and
Young~\cite[Proposition~2.6]{kiralyoung} as in
our companion paper~\cite[Section~6.1]{Liweights}.
Write the level as $S L$ with $(S,L)=1$, $L>1$. For
$\infty,W_L\infty$ the matrices in \eqref{eq:kuzpair} have the form
\begin{equation*}
 L^{-1/2}\begin{pmatrix}L a_1&b_1\\ SL n&L d_1\end{pmatrix},
 \qquad L a_1d_1-S b_1 n=1.
\end{equation*}
Right multiplication by the inverse of one fixed such
Atkin--Lehner matrix gives an element of $\Gamma_0(SL)$, and conversely.
Modulo translations the residues of $a_1,d_1$ modulo $Sn$
satisfy $La_1d_1\equiv1\bmod Sn$.
Thus the geometric moduli are $Sn\sqrt L$ for $(n,L)=1$.
The sum at indices $m,j$ is $\mathrm{Kl}(m\overline L,j;Sn)$,
where $\mathrm{Kl}$ denotes the unnormalized Kloosterman sum.
No coprimality condition between $S$ and $n$ occurs.
The Atkin--Lehner operator preserves each primitive Hecke system
away from the level. On the continuous spectrum take the unitary
character transform separately for each denominator type $F$.
The resulting vector is a sum of dilates for a single primitive
character and has the same Hecke eigenvalues away from the level.
The relation holds also at negative indices, since each divisor
in the action of a positive Hecke operator is positive.
For $(a,SL)=1$, the usual Hecke relation
and M\"obius inversion therefore give
\begin{equation*}
 r_{u,W_L}(a j)=\sum_{h\mid(a,|j|)}\mu(h)\lambda_f(a/h)r_{u,W_L}(j/h)
 \qquad(a>0,\ j\ne0).
\end{equation*}

\subsection{Decay of the transformed weights}\label{sec:weightdecay}

For the three dispersion estimates we need the same separation
of two variables. We first bound the kernels of both signs.
For the same sign use \eqref{eq:smallJ}, the energy estimate
in the proof of \eqref{eq:back} for $z\ge1$ and
$|J_{j-1}(z)|\le1$. For the other sign we use
\begin{equation*}
 2K_{2it}(z)=\int_{\R}\exp(-z\cosh v+2itv)\dd v .
\end{equation*}
For real $t\ne0$ shift the line to
$\Im v=\operatorname{sgn}(t)(\pi/2-1/(1+|t|))$. This gives,
also at $t=0$,
\begin{equation*}
 \cosh(\pi t)|K_{2it}(z)|
 \ll K_0\big(z/(2+2|t|)\big)
 \ll 1+\log^+\big((1+|t|)/z\big).
\end{equation*}
For purely imaginary $t$ with $2|t|\le\theta$, split the original integral at
$|v|=\log^+(1/z)$ to get
\begin{equation*}
 |K_{2it}(z)|\ll (1+\log^+(1/z))\max(1,z^{-1})^{2|t|}.
\end{equation*}
Here $\log^+ a=\max(0,\log a)$.

Let $W_i$ be fixed smooth functions of compact support in $(0,\infty)$.
For $A,\cX>0$ consider the test
\begin{equation*}
 W_2(w)\widehat W_1(\pm Ar/w),\qquad
 w=\frac{4\pi\sqrt{rs}}{\cX y},\qquad R=1+\cX^{-1},
\end{equation*}
where $y$ is the Bessel variable. Insert fixed smooth cutoffs
in $r,s\asymp1$ equal to one on the required blocks.
Mellin inversion in $r,s$ introduces $r^{i\beta}s^{i\gamma}$.
On a block $T$ the Kuznetsov transform of the coefficient
of these twists is, for every fixed $J>0$,
\begin{equation}\label{eq:decay}
 \ll_J \log(2+T+T\cX)\max(1,\cX)^{\theta_u}
       (1+T/R)^{-J}(1+|\beta|+|\gamma|)^{-J}.
\end{equation}
The constant depends only on $J$, the supports and finitely many
derivative bounds for the weights and cutoffs.
In fact $\cX y\asymp1$ on the support and all fixed logarithmic
derivatives in $r,s,y$ are bounded uniformly in $A$ by rapid
decay of $\widehat W_1$ and its derivatives. Integrating by
parts in $r,s$ gives the frequency decay. Use the kernel bounds
above for $T\ll R$. For $T\gg R$ each transfer of
$(y\partial_y)^2\pm y^2$ to the test costs $O(R^2)$ and saves
$T^2$, with the minus sign for the $K$ kernel.

\section{A prime coordinate away from the central range}\label{sec:offcenter}

We use the dispersion method of
Maynard~\cite[Proposition~14.4 and Section~18]{Maynard}.
For the lift to a larger modulus, the projection and the
differences of products see also Pouly~\cite[Theorem~1.2 and
\S\S7--11]{Poulytriple}, who takes $|a_1a_2|\le x^\kappa$
for a small $\kappa$. Here $|a|$ can be as large as $x^{1+\nu}$.
An auxiliary prime gives a saving on the diagonal when $L=N^2/x$.
For larger $L$ the main issue is to bound a spectral sum with one
index fixed by the representative $a$. We use a fourth moment
that exploits the sparsity of the differences $s'h-sh'$.
Put
\begin{equation*}
 \nu=3\delta,\quad \omega=10^{-20},\quad
 \xi=10^{-18},\quad \delta_0=10^{-13},\quad
 r_0=10^{-20} .
\end{equation*}
The lengths $K,L,M$ and the endpoints of the supports may be
changed by fixed factors throughout.

\begin{proposition}\label{prop:offcenter}
Let $KL=N=x^{1/2+r}$, $M=x/N$, $L=x^\ell$, where
$r_0/2\le r\le 1/10$ and $2r\le\ell$. Suppose that either
\begin{equation*}
 \begin{array}{ll}
 {\rm I}. & r\le 0.065,\qquad 0.152\le\ell\le 1/4+r/2,\\
 {\rm II}.& 0.152\le\ell\le 0.218 .
 \end{array}
\end{equation*}
Let $x^{1/2-\nu}\le Q\le x^{1/2+\nu}$, $1\le |a|\le x^{1+\nu}$
and $W=x^\omega$. For divisor-bounded coefficients $\eta_k$,
$\lambda_s$, $\beta_m$ supported on $k\sim K$, $s\sim L$, $m\sim M$,
with $P^-(k)>x^{1/10}$ and $s$ prime, we have
\begin{equation*}
 \sum_{\substack{q\sim Q\\(q,a)=1}}
 \left|\sum_{k,s,m}\eta_k\lambda_s\beta_m
 \left(\ind_{ksm\equiv a\bmod q}
   -\frac1{\varphi(q)}
      \sum_{\substack{\chi\bmod q\\ {\rm cond}(\chi)\le W}}
           \chi(ksm)\ol{\chi(a)}\right)\right|
 \ll x^{1-\omega/16}.
\end{equation*}
\end{proposition}

\subsection{The first dispersion sum}

Absorb divisor powers in $\prec$ and put
\begin{equation*}
 \alpha_n=\sum_{ks=n}\eta_k\lambda_s,\quad
 D=N/Q,\quad H_0=Q/M,\quad DH_0=x^{2r}.
\end{equation*}
Then $n\asymp N$ on the support of $\alpha$, and $P^-(n)>x^{1/10}$.
We may impose $(n,a)=1$. At most $O(Nx^{-1/10})$ integers on
this support share a prime with $a$. For $mn\ne a$ there are
at most $\tau(|mn-a|)$ admissible moduli, and equality
contributes $\prec Q$ in total. The projection costs
$\prec Wx^{1-1/10}$ since it contains at most $W\tau(q)$ characters.
Absorb $(k,a)=(s,a)=1$ in the coefficients.

Use case I whenever both sets of conditions hold.
In case I take $E=1$ and $\mathcal E=\{1\}$.
In the remaining part of case II we have $r>0.065$.
There we put $E=x^{\delta_0}$ and
$\mathcal E=\{e\sim E:e\text{ is prime},\ e\nmid a\}$.
In either case $E/|\mathcal E|\prec1$ by the prime number theorem,
and $(e,n)=1$ on the support. For a unit $c\bmod t$ put
\begin{equation*}
 F_t(c)=\sum_{n\equiv c\bmod t}\alpha_n,\qquad
 B_t(c)=\frac1{\varphi(t)}
   \sum_{\substack{\chi\bmod t\\ {\rm cond}(\chi)\le W}}
       \ol{\chi(c)}\sum_n\alpha_n\chi(n).
\end{equation*}
For $t=qe$ every conductor in $B_t$ divides $q$, since $e=1$
or $e>W$. The characters of conductor at most $W$ correspond
bijectively under induction, and their sums against $\alpha$
are unchanged. Consequently
\begin{align*}
 B_{qe}(c)&=\frac{\varphi(q)}{\varphi(qe)}B_q(c\bmod q),\\
 \sum_{\substack{c\bmod qe\\(c,qe)=1\\mc\equiv a\bmod q}}
       (F_{qe}-B_{qe})(c)&=(F_q-B_q)(a\ol m)
\end{align*}
when $(ma,q)=1$. These identities include $e\mid q$.
For $(m,q)>1$ the original summand vanishes.

Average the second identity over $e$ and apply Cauchy's inequality
in $q,m,e,c$, inserting a unit complex factor for each $q$ to
remove the absolute value. The first factor in the bound for the
square of our sum is
\begin{equation*}
 \frac1{|\mathcal E|^2}\sum_{q\sim Q}\sum_{m\sim M}|\beta_m|^2
    \sum_{e\in\mathcal E}\frac{\varphi(qe)}{\varphi(q)}
 \prec QM .
\end{equation*}
In the other factor positivity allows us to enlarge the $q,m$
supports. For fixed nonnegative smooth majorants $V,U$ of
$\ind_{[1,2]}$ supported on a compact subinterval of $(0,\infty)$,
it suffices to prove
\begin{equation}\label{eq:ocdisp}
 \sum_{e\in\mathcal E}\sum_{(q,a)=1}V(q/Q)
 \sum_{(m,q)=1} U(m/M)
 \sum_{\substack{c\bmod qe\\(c,qe)=1\\mc\equiv a\bmod q}}
     |F_{qe}(c)-B_{qe}(c)|^2
 \prec \frac{MN^2}{Q}x^{-\omega/3}.
\end{equation}

Poisson summation on $m\equiv a\ol c\bmod q$ gives a zero term
$M\widehat U(0)/q$ times the variance over $c$. We have
\begin{equation}\label{eq:ocvariance}
 \sum_{t\asymp QE}\sum_{c\bmod t}^{*}|F_t(c)-B_t(c)|^2
 \prec N^2\big(W^{-1}+QE/N\big).
\end{equation}
By orthogonality the variance at $t$ is
$\varphi(t)^{-1}\sum_{\chi\bmod t,\ \operatorname{cond}(\chi)>W}
|\sum_n\alpha_n\chi(n)|^2$.
By Lemma~\ref{lem:conductors} with $T\asymp QE$, conductors in
$(V_0,2V_0]$ contribute $\prec N(N/V_0+V_0)$. Summing over
$V_0=2^jW\ll QE$, $j\ge0$, gives \eqref{eq:ocvariance}.
Each $t$ occurs for at most $\tau(t)$ pairs $q,e$. In case I
we have $QE/N\le x^{\nu-r_0/2}$ and in case II we have
$QE/N\le x^{\nu+\delta_0-0.065}$. Both are $\ll x^{-\omega/3}$.

We subtract the zero term separately from each part of the
square and measure the errors relative to $MN^2/Q$.
In $|B_t|^2$ the contribution of each pair of characters is
independent of the lift of $c$ from $q$ to $t$. On the units
it is a periodic function of $m$ of period $[v_1,v_2]\le W^2$
with $v_i$ the two conductors, apart from a constant coefficient.
Its mean modulo $q$, extended by zero off the units and summed
over lifts, gives exactly the zero term after multiplication
by $M\widehat U(0)$. For the discrepancy insert
$\sum_{b\mid(m,q)}\mu(b)$ and use partial summation on multiples
of $b$. The period in $m/b$ divides $q/b$ and is at most $W^2$.
The error is $O(\tau(q)W^2)$ per pair before counting lifts
and coefficients. There are $\varphi(t)/\varphi(q)\le e$ lifts,
$\prec W^2$ pairs and each coefficient is $\prec (N/t)^2$.
Thus the relative error is $\prec W^4/M$.

In $F_t\ol{B_t}$ the class $c$ is supplied by $n$.
Replace the induced character in the coefficient of $B_t$ by
the primitive one, at cost $\prec Nx^{-1/10}$ in the numerator
per character. The original count for each $q,e$ is
$\ll MN/Q$ without weights, since $N\gg Q$, and the zero term
satisfies the same bound. The relative cost is $\prec W x^{-1/10}$.
With $\widehat U(y)=\int_\R U(u)e(-uy)\dd u$,
for $0<|h|\le x^\xi H_0$ reciprocity gives
\begin{equation*}
 e_q(ah\ol n)=e(ah/(qn))e_n(-ah\ol q).
\end{equation*}
The tail is negligible to any power by the decay of $\widehat U$.
For fixed $n,e,v,\chi,h$, both the character at $n$ and the
primitive sum are independent of $q$. Expand $(q,a)=1$ by
M\"obius inversion and use
$qe/\varphi(qe)=\sum_{c'\mid qe}\mu^2(c')/\varphi(c')$.
Thus $q$ is a multiple of $[b,v,c'/(c',e)]$ for a divisor
$b$ of $a$ from M\"obius inversion. We still require $(q,n)=1$.
Unless this multiple is coprime to $n$ the sum is empty.
Completing the quotient variable modulo $n$ gives the bound
\begin{equation*}
 \prec x^{4\xi}\sqrt{n(h,n)}
\end{equation*}
before restoring $M/Q$ and $1/(QE)$. In fact the interval has
length $O(Q)\ll n$, so its normalized Fourier coefficients have
$\ell^1$ norm $O(\log n)$. The Weil bound applies with $(n,a)=1$.
Partial summation costs $O(1+x^{\xi+\nu})$ since
$|ah|/(QN)\ll x^{\xi+\nu}$ and $\widehat U$ is rapidly decreasing
with its derivatives. Also $\sum_{c'\ll QE}1/\varphi(c')\prec1$.
Using $\sum_{n\asymp N}(h,n)^{1/2}\prec N$ and summing over
the $O(W^2)$ primitive characters gives a relative bound
\begin{equation*}
 \prec x^{5\xi}W^2 H_0\sqrt N/Q
       =x^{5\xi}W^2 x^{-1/4+3r/2}.
\end{equation*}

\subsection{The second square}

It remains to estimate the difference
\begin{equation*}
 \sum_{e\in\mathcal E}\sum_{(q,a)=1}V(q/Q)
 \sum_{\substack{n_1\equiv n_2\bmod qe\\(n_1,qe)=1}}
 \alpha_{n_1}\ol{\alpha_{n_2}}
 \left(\sum_{mn_1\equiv a\bmod q}U(m/M)
                    -\frac Mq\widehat U(0)\right).
\end{equation*}
Restrict to $(n_1,n_2)=1$ and insert a smooth cutoff for
$|n_1-n_2|\gg Nx^{-\xi}$ in both terms, equal to one for
$|n_1-n_2|\ge 2Nx^{-\xi}$.
For fixed $q,e,m$ there are $O(N/Q)$
choices of $n_1$ and $O(1+Nx^{-\xi}/(QE))$ near neighbours.
If $p\mid n_1$ is also to divide $n_2$, then $p>x^{1/10}$ and
$p\nmid qe$, leaving $O(1+Nx^{-1/10}/(QE))$ choices. In the
zero term there are $O(N)$ choices for $n_1$ with factor $M/q$.
The relative cost is $\prec x^{-\xi}+x^{-1/10}+QE/N$.

The congruence $n_1\equiv n_2\bmod qe$ now forces both
integers to be units by their coprimality. We expand
$\ind_{(q,a)=1}=\sum_{b\mid(q,a)}\mu(b)$ in the displayed
difference with no further restriction on $m$. For $b>x^\xi$
there are $\prec Qx^{-\xi}$ choices of $q$
with multiplicity. For each $m,q,e$ there are
$\ll N^2(m,q)/(Q^2 E)$ pairs, and
$\sum_{m\asymp M}(m,q)\ll M\tau(q)$. This costs
$\prec x^{-\xi}$ relatively. The same bound holds for the zero
term. Treating the two sums separately here avoids a loss in the
number of nonzero frequencies.

For fixed $b\mid a$, $b\le x^\xi$, put $n=n_1$, $n_2=ks$,
$\epsilon=\operatorname{sgn}(n-ks)$, and
\begin{equation*}
 d=\frac{b|n-ks|}{qe},\qquad
 q=\frac{b|n-ks|}{de},\qquad A=\epsilon a/b .
\end{equation*}
For fixed $n,k,s,e$ this gives the bijection
\begin{equation*}
 \substack{q\ge1,\ b\mid q\\qe\mid n-ks}
 \qquad\longleftrightarrow\qquad
 \substack{d\ge1,\ b\mid d\\de\mid n-ks}.
\end{equation*}
Indeed $d/b=|n-ks|/(qe)$ and $q/b=|n-ks|/(de)$.
We retain both divisibilities on $d$ until the next application
of Cauchy's inequality. We have $(n,de)=(n,q)=1$ by $(n,ks)=1$.
Since $(n,a)=1$, $b\mid a$ and
$qde\equiv-\epsilon bks\bmod n$, we have
$-a\ol q\equiv A de\ol{ks}\bmod n$.
Poisson summation in $m$ cancels the subtracted term exactly.
After reciprocity the phase is $e(ah/(qn))e_n(Ahde\ol{ks})$.
For each choice of $\epsilon$ and the sign of $h$ take dyadic
intervals $d\asymp D_1$, $|h|\asymp H$. We need only
\begin{equation*}
 bDx^{-\xi}/E\ll D_1\ll bD/E,\qquad H\ll x^\xi H_0.
\end{equation*}
After extracting $M/Q$ we need a saving over $N^2$ in
\begin{equation*}
 \sum_{\substack{d,n,k,e,s,h\\ b\mid d,\ de\mid n-ks\\(n,ks)=1}}
 \alpha_n\ol{\eta_k\lambda_s}
 G(n,k,s,h,d,e)\,e_n(Ahde\ol{ks}),
\end{equation*}
where $e\in\mathcal E$ and $G$ consists of the cutoffs and
\begin{equation*}
 \frac Qq V(q/Q)\widehat U(hM/q)e(ah/(qn)),\qquad
 q=\frac{b\epsilon(n-ks)}{de}.
\end{equation*}
Use smooth compact cutoffs equal to one on each rescaled
interval, retaining any sharp endpoints in the single-variable
coefficients. We extend $G$ by zero across $\epsilon(n-ks)\le0$.
On its support $q\asymp Q$, $|n-ks|\gg Nx^{-\xi}$,
$|ah|/(QN)\ll x^{\nu+\xi}$ and $|h|M/Q\ll x^\xi$.
A mixed derivative of total order $i$ in the rescaled coordinates
is $O_i(x^{5i\xi})$ by the chain rule. Fourier inversion with two
integrations by parts in each variable gives a superposition of
products of six phases with total absolute mass $O(x^{60\xi})$.
We estimate each such product uniformly, charging $x^{120\xi}$
in the next square.

Choose an integer inverse $\ol s_{de}$ of $s\bmod de$.
It exists since $de\mid n-ks$ and $(n,ks)=1$.
Write $k=n\ol s_{de}+de w$. Since $(n,de)=1$, the condition
$(n,ks)=1$ is equivalent to $(sw,n)=1$ and the phase becomes
$e_n(Ah\ol{sw})$.
Apply Cauchy's inequality in $d,n,k$ with the corresponding
three phases and $\alpha_n\ol{\eta_k}$ outside the inner sum.
Their squared norm is $\prec D_1 NK$.
The sum of the inner squares is therefore to be compared with
\begin{equation}\label{eq:ocscale}
                    N^4/(D_1 NK)=N^2 L/D_1 .
\end{equation}
For fixed $d,n,k$ with a nonempty inner sum, $(nk,d)=1$
and $s\equiv n\ol k\bmod d$. Splitting the square by this
residue class is exact. Retain $(n,e)=1$ inside the sum, then
drop $b\mid d$, $(n,d)=1$ and the restrictions on the outer
$n,k$ supports by positivity. We obtain the upper bound
\begin{equation*}
 \sum_{d\asymp D_1}\sum_{n,k\ge1}W_1(k/K)W_2(n/N)
 \sum_{\gamma\bmod d}|S_{d,n,k}(\gamma)|^2,
\end{equation*}
where
\begin{equation*}
 S_{d,n,k}(\gamma)=\sum_{\substack{e,s,h\\s\equiv\gamma\bmod d\\
               (s,de)=(n,e)=1}}
 \ \sum_{\substack{w\in\Z\\k=n\ol s_{de}+de w\\ (sw,n)=1}}
 c_{e,s,h}\,e_n(Ah\ol{sw}).
\end{equation*}
Here $W_1,W_2$ are fixed smooth nonnegative majorants of the
$k/K,n/N$ supports and $c_{e,s,h}$ consists of $\ol{\lambda_s}$
and the three remaining phases. These coefficients are independent
of $n,k$ and bounded up to divisor factors, with $(es,a)=1$.
Changing the chosen inverse modulo $de$ translates $w$ by a
multiple of $n$ and leaves every summand unchanged.

Expand first in $e,e'$. The part $e=e'$ consists of nonnegative
squares for each $e$. In this part fix $n,k,\gamma$ with
$(n,e)=1$. Two contributing inverses differ by $d v_1$ because
$s\equiv s'\bmod d$. The two formulas for $k$ give $de\mid ndv_1$,
hence $e\mid v_1$ even when $e\mid d$. Thus at most one class of
$s\bmod de$ occurs. Replace each square by the sum of its squares
over these finer classes. Only now enlarge this diagonal part by
dropping $(n,e)=1$. Leave the terms $e\ne e'$ unchanged.

For the resulting expansion put
\begin{equation*}
 \begin{gathered}
 c=(e,e'),\quad u=e/c,\quad v=e'/c,\quad T=uv,\quad P=d[e,e'],\\
 g=(s,s'),\quad C=[s,s'],\quad z=s/g,\quad z'=s'/g .
 \end{gathered}
\end{equation*}
We have $s\equiv s'\bmod(de,de')$ in both cases. There is a
simultaneous inverse $R\bmod P$ satisfying
$R\equiv\ol s\bmod de$ and $R\equiv\ol{s'}\bmod de'$.
Writing $k=nR+P w_0$ gives
\begin{equation*}
 w\equiv v w_0\bmod n,\qquad w'\equiv u w_0\bmod n .
\end{equation*}
For $e\ne e'$ the two auxiliary primes are distinct, so
$T=ee'$ and the invertibility of $w,w'$ forces $(n,ee')=1$.
For $e=e'$ we have $T=1$ and no further restriction from $e$.
In both cases precisely $(n,CT)=(w_0,n)=1$ remains. The difference
of the two phases is given by
\begin{equation*}
 e_n(Aj\ol{CTw_0}),\qquad
 j=\frac{CT}{sv}h-\frac{CT}{s'u}h'=z'uh-zv h'.
\end{equation*}
Here $CT$ is squarefree and prime to $A$. For fixed
$d,e,e',s,s',h,h'$ the full inner sum is now
\begin{equation*}
 \sum_{(n,CT)=1}W_2(n/N)
 \sum_{\substack{w_0\in\Z\\(w_0,n)=1}}
 W_1\left(\frac{nR+P w_0}K\right)e_n(Aj\ol{CTw_0}).
\end{equation*}
In particular there is no remaining condition $(n,d)=1$.

For $j=0$, choose $s',e,h$ first and factor the nonzero integer
$s'eh=se'h'$. This gives $\prec ELH$ choices for fixed $d$.
For each choice there are $O(NK/(D_1E))$ pairs $n,k$, since
$P\gg D_1E$ and $D_1E\ll x^\xi D\ll K$. Relative to
\eqref{eq:ocscale} this costs
\begin{equation}\label{eq:ocdiag}
 \prec \frac{D_1H}L\ll x^{2\xi}\frac{DH_0}{EL}.
\end{equation}
In case I, $2r-\ell\le-0.022$. In case II, $2r\le\ell$ and
$E=x^{\delta_0}$, so even equality leaves room for $x^{120\xi}$
from separation in the square.

For $j\ne0$ apply Poisson summation to the $w_0$ sum in classes
modulo $n$. Translation by $nR$ gives the factor $e_P(m_1 R)$.
Changing the residue variable to $CTw_0\bmod n$ gives
\begin{equation}\label{eq:ocpoisson}
 \frac K{Pn}\sum_{m_1\in\mathbb Z}
 \widehat W_1\left(\frac{m_1K}{Pn}\right)e_P(m_1R)
                  {\rm Kl}(m_1\ol{CT},Aj;n),
\end{equation}
where $\mathrm{Kl}(a',b';n)=\sum_{w\bmod n}^* e_n(a'w+b'\ol w)$.
For $m_1=0$ use the Ramanujan sum bound and
$\sum_{n\asymp N}(n,Aj)/n\prec1$ by divisor decomposition.
Allowing all $s,s'$ gives a relative cost
\begin{equation*}
 \prec D_1E^2L^2H^2\,\frac K{D_1E}\,\frac{D_1}{N^2L}
   =D_1 E H^2/N\ll x^{-1/2+2r+3\xi+\nu}.
\end{equation*}

\subsection{The spectral sums and their weights}

In estimates for the nonzero frequencies we write $F\preceq G$
to allow a total loss of $x^{10^5\delta_0}$ in $F\prec G$.
We give separate bounds on the losses below.
Set $Z=L$ if $s\ne s'$ and $Z=1$ otherwise, so $g\asymp L/Z$.
Take blocks $|m_1|\asymp U_1$, $|j|\asymp Y$. Fourier decay gives
$U_1\ll x^\xi P L$, and $Y\ll ZEH$. With $\mathcal Q=CT$ we have
\begin{align*}
 \mathcal Q&\asymp L ZT,\qquad
 \frac{K\sqrt{\mathcal Q}}P\asymp\frac N{dE\sqrt g},\\
 \mathcal X^2&=\frac{N^2\mathcal Q}{|A|U_1Y}
 \asymp\frac{x}{|a|}\frac{DL}{U_1}\frac{Z H_0}{Y}\,bT .
\end{align*}
By Section~\ref{sec:fractions} with $S=1$, the cusps
$\infty,W_{\mathcal Q}\infty$ at level $\mathcal Q$ give the
moduli $n\sqrt{\mathcal Q}$ with $(n,\mathcal Q)=1$ and exactly
the Kloosterman sums in \eqref{eq:ocpoisson}. Extract
$K\sqrt{\mathcal Q}/P$ to obtain the required weight
$1/(n\sqrt{\mathcal Q})$. Fix the signs of $m_1,j$. If $m_1<0$,
negate both indices in the Kloosterman sum, retaining the
original twist $e_P(m_1R)$ in the first polynomial.

For $y=4\pi\sqrt{|m_1 A j|}/(n\sqrt{\mathcal Q})$ we separate
$W_2(n/N)\widehat W_1(m_1K/(Pn))$ by taking $r,s,w,A$ in
Section~\ref{sec:weightdecay} equal to
\begin{equation*}
 \frac{|m_1|}{U_1},\qquad \frac{|j|}Y,\qquad
 \frac nN,\qquad \frac{U_1K}{PN},
\end{equation*}
respectively. We have
\begin{equation*}
 x^{-3\delta_0}\ll D_1/D,\ P/D\ll x^{3\delta_0},\qquad
 U_1/(DL),\ Y/(ZH_0)\ll x^{3\delta_0}.
\end{equation*}
Indeed $D_1\asymp d$, $P=d[e,e']$, $b\le x^\xi$ and $E\le x^{\delta_0}$.
Thus $\mathcal X^{-1}\ll x^{5\delta_0}$. By \eqref{eq:decay},
after Mellin separation the Kuznetsov transforms are bounded,
apart from an integrable majorant in the two frequencies, by
\begin{equation*}
 \prec x^{20000\delta_0}T_0^{-4000}\max(1,\mathcal X)^{\theta_f}
\end{equation*}
on a spectral block $T_0$. Here and in Section~\ref{sec:free}
we allow a further factor $T_0^\eps$ in $\prec$ on each such
block. Since $1+\mathcal X^{-1}$ is of polynomial size in $x$,
one more power of decay in \eqref{eq:decay} absorbs this factor.
The spectral estimates below cost at most $T_0^{100}$, so
these blocks are summable.

For fixed $d,e,e',s,s'$ the two spectral sums have indices
$|m_1|$ and $\operatorname{sgn}(m_1)Aj$. Their coefficients
are independent of the spectral vector. The first are bounded
by one, and the second are bounded up to divisor powers by
\begin{equation*}
 b_j=\#\{(h,h'):\ |h|,|h'|\asymp H,\ z'uh-zvh'=j\},\qquad
 B_Y^2=\sum_{|j|\asymp Y} b_j^2 .
\end{equation*}
For $s\ne s'$ reduction modulo $s$ determines $h$, since
$(s,s'u)=1$ and $H=o(L)$, and then $h'$ is fixed. Thus $b_j^2=b_j$.
For fixed $e,e'$ we have, even for $0<|h|,|h'|\le 2H$,
\begin{equation}\label{eq:ocby}
        \frac1{L^2}\sum_{s\ne s'} B_Y^2\ll HY/L.
\end{equation}
Indeed put $d_0=(uh,vh')$ and $R=\max(|h|,|h'|)$.
Each of the $O(Y/d_0)$ nonzero multiples $j$ of $d_0$ in the block
leaves $O(1+Ld_0/R)$ pairs in $s'uh-svh'=j$, since one coordinate
has step at least $R/d_0$. Since $R\le 2H=o(L)$, we have
$(Y/d_0)(1+Ld_0/R)\ll LY/R$ for each pair $h,h'$.
Summing over $O(R)$ pairs for each integer $R\le 2H$ proves
\eqref{eq:ocby}. Each distinct prime pair admits $\prec1$ choices
of $d$ by $d\mid s-s'$. If $s=s'$, each $j$ has multiplicity $O(H)$,
so $B_Y^2\ll H^2Y$, with $O(D_1)$ choices of $d$.

Since $(A,\mathcal Q)=1$, we apply Hecke inversion at the
Fricke cusp as in Section~\ref{sec:fractions}, using the
character basis there on the continuous spectrum. For
$h_1\mid(A,j)$ the eigenvalue is $\lambda_f(|A|/h_1)$ and the
new index is $\operatorname{sgn}(m_1 A)j/h_1$, with its sign
retained. Put
\begin{equation*}
 \alpha=7/64,\qquad \mathcal R=\frac{DL}{U_1}\frac{ZH_0}{Y}.
\end{equation*}
By Kim and Sarnak~\cite[Appendix~2, Proposition~2]{kim},
\begin{align*}
 |\lambda_f(|A|/h_1)|\max(1,\mathcal X)^{\theta_f}
 &\prec \big(|A|\max(1,\mathcal X^2)\big)^\alpha\\
 &\ll x^{5\delta_0}x^\alpha\mathcal R^\alpha .
\end{align*}
Indeed $|A|\mathcal X^2\asymp xT\mathcal R$,
$T\ll x^{2\delta_0}$, $|A|\le x^{1+\nu}$ and
$\mathcal R\gg x^{-6\delta_0}$. On the continuous and holomorphic
spectra the divisor bound suffices, with no exceptional weight.
Fix $h_1\mid A$. The second coefficient sequence, now indexed
by $|j|/h_1$ for $h_1\mid j$, still has norm $\prec B_Y$.
Cauchy's inequality and Lemma~\ref{lem:lgs} at the two cusps
bound the remaining spectral sum on the block by
\begin{equation*}
 \prec T_0^2
 \sqrt{U_1(1+U_1/\mathcal Q)(1+Y/\mathcal Q)}\,B_Y .
\end{equation*}
For $s\ne s'$ both parentheses are bounded since $D,H_0\ll
x^{0.10+\nu}$ and $L\ge x^{0.152}$. By \eqref{eq:ocby},
$L^{-2}\sum_{s\ne s'}B_Y\ll H(Y/(LH))^{1/2}$.
For $s=s'$ use $1+U_1/\mathcal Q\ll x^{5\delta_0}D$, $Y\ll\mathcal Q$ and
$B_Y\ll H\sqrt Y$. In both cases we have a factor proportional
to $\sqrt{U_1Y}$. Multiplication by $\mathcal R^\alpha$ leaves
positive powers of both lengths, so we may now use their upper
bounds. Including the prefactor $K\sqrt{\mathcal Q}/P$, we sum
over $d,e,e',s,s'$ and divide by \eqref{eq:ocscale}.
Apart from $x^\alpha$ and the allowed losses the two bounds are
\begin{align*}
 &\frac{D}{N^2L}\cdot L^2\cdot\frac ND\cdot\sqrt{DL}\,H_0
     &&(s\ne s'),\\
 &\frac{D}{N^2L}\cdot DL\cdot\frac N{D\sqrt L}
           \cdot\sqrt{DL}\sqrt D\,H_0^{3/2}
     &&(s=s').
\end{align*}
Thus the respective relative costs are
\begin{equation}\label{eq:ocdirect}
 \preceq x^{7/64}
 \begin{cases}
 L^{3/2}H_0\sqrt D/N & (s\ne s'),\\
 D^2 H_0^{3/2}/N & (s=s').
 \end{cases}
\end{equation}
At $Q=\sqrt x$ the second exponent is at most
$7/64-1/2+5r/2\le-0.140625$. In case II the first is at most
$7/64-1/2+3\ell/2+r/2\le-0.013625$.
In case I the first also suffices on the holomorphic and
continuous spectra, where omitting $x^{7/64}$ gives exponent
at most $-0.04375$.

\subsection{A fourth moment for sparse coefficients}

For distinct primes in case I, the pointwise estimate for
$\lambda_f(|A|/h_1)$ can be too large. As in
Jain~\cite[\S2.2 and Lemmas~6--7]{Jain}, we use H\"older's
inequality with exponents $2,4,4$, keeping the prescribed
eigenvalue in the second moment. For the polynomial supported
on the differences $j=s'h-sh'$ we shall use the $\ell^1$ norm
in \eqref{eq:ocsparse} to exploit the small size of its support.

Let $R_1,\mathcal Q$ be of polynomial size in $x$.
For $a_n$ supported on $[1,R_1]$ put
$P_f(a)=\sum_n a_n\lambda_f(n)$. The sums below run over primitive
Maass cusp forms of trivial character and levels $l\mid\mathcal Q$
in the block $T_0$. We have
\begin{equation}\label{eq:ocprod}
 \frac1{\mathcal Q}\sum_{l\mid\mathcal Q}\sum_f |P_f(a)|^4
 \prec (T_0^2+R_1^2/\mathcal Q)\|a\|_2^4 .
\end{equation}
If $a_n$ vanishes unless $(n,\mathcal Q)=1$, we also have
\begin{equation}\label{eq:ocsparse}
 \frac1{\mathcal Q}\sum_{l\mid\mathcal Q}\sum_f |P_f(a)|^4
 \prec T_0^2\left(\|a\|_2^4+
             \frac{R_1}{\mathcal Q}\|a\|_1^4\right).
\end{equation}
For fixed $l$ the Hecke relation gives
\begin{equation*}
 P_f(a)^2=\sum_{w\le R_1^2}a'_w\lambda_f(w),\qquad
 a'_w=\sum_{ij=w}\sum_{(d,l)=1}a_{di}a_{dj}.
\end{equation*}
By the divisor bound and Cauchy's inequality in $d$,
\begin{equation*}
 \sum_w|a'_w|^2\prec
 \sum_{i,j}\left(\sum_d|a_{di}|^2\right)
           \left(\sum_d|a_{dj}|^2\right)\prec\|a\|_2^4 .
\end{equation*}
Here $\sum_{i,d}|a_{di}|^2=\sum_n\tau(n)|a_n|^2$.
Write $a'_l$ for this sequence to indicate its possible dependence on $l$.
At each level $l$ apply the primitive bound in Lemma~\ref{lem:lgs}
on dyadic intervals in $w$, using $|b_f|^{-1}\prec1$ for cusp forms.
The left side of \eqref{eq:ocprod} is thus
\begin{equation*}
 \prec\frac{1}{\mathcal Q}\sum_{l\mid\mathcal Q}
      (lT_0^2+R_1^2)\|a'_l\|_2^2
 \prec (T_0^2+R_1^2/\mathcal Q)\|a\|_2^4 .
\end{equation*}

Under the additional hypothesis, $a_{di}a_{dj}\ne0$ implies
$(dij,\mathcal Q)=1$. Thus $(d,l)=1$ is automatic at every level,
so the same $a'$ works for all $l$ and is supported on units modulo
$\mathcal Q$. Also $\|a'\|_1\prec\|a\|_1^2$, since a pair $di,dj$
allows at most $\tau((di,dj))$ choices for $d$. Apply
\eqref{eq:single} once with $c=a'$, $q=\mathcal Q$, $R=R_1^2$,
$V_*=1$ and $T=2T_0$, retaining one vector above each primitive form.
This proves \eqref{eq:ocsparse}.

\subsection{Distinct primes in case I}

It remains to treat the Maass cusp forms for $e=e'=1$ and
$\mathcal Q=ss'$ with $s\ne s'$. Since
$0<|h|,|h'|<\min(s,s')$, each $j=s'h-sh'$ is coprime to
$\mathcal Q$. Fix $h_1\mid A$ in Hecke inversion and expand
both old vectors as in \eqref{eq:bm}. The Fricke involution acts
unitarily on the space above $f$, of dimension at most
$\tau(\mathcal Q)$. For dilation factors $\rho,\rho'$ the
product of the two coefficients therefore costs
$\prec\sqrt{\rho\rho'}/\mathcal Q$. Here $\rho'=1$ since
$\rho'\mid(j/h_1,\mathcal Q)$. The parity sign for a negative
second index has modulus one.

For each $\rho$ and fixed primitive level, the two polynomials
after these expansions have coefficients $a_i,b_i^*$, independent
of $f$, satisfying
\begin{align*}
 |a_i|&\le1, &a_i\ne0&\ \Longrightarrow\ i\ll U_1/\rho,\\
 |b_i^*|&\prec b_{\pm h_1i}, &b_i^*\ne0&\ \Longrightarrow\
                   i\ll Y/h_1,\quad (i,\mathcal Q)=1 .
\end{align*}
In the first polynomial the original frequency has
$|m_1|=\rho i$, so its additive twist is still of modulus one.
Use H\"older with exponents $2,4,4$ and measure $1/\mathcal Q$
per primitive form. We suppress summable spectral factors.
With $V_*=\max(1,x/|a|)$ we have
\begin{equation*}
 \max(1,\mathcal X)^{\theta_f}
 \ll x^{5\delta_0}V_*^{\theta_f/2}\mathcal R^{7/64},
 \qquad (|A|/h_1)V_*\le x^{1+\nu}.
\end{equation*}
Indeed $\mathcal X^2\ll V_* b\mathcal R$ and
$\mathcal R\gg x^{-6\delta_0}$. Since $(A,\mathcal Q)=1$,
the unit mass at $|A|/h_1$ in Lemma~\ref{lem:prescribed}
gives $\preceq (1+\sqrt x/L^2)^{1/2}$ for the second norm
of $\lambda_f(|A|/h_1)V_*^{\theta_f/2}$.
For the first polynomial take the fourth root in \eqref{eq:ocprod}
and restore $\sqrt\rho$. This gives
\begin{equation*}
 \sqrt\rho\,\sqrt{U_1/\rho}
       (1+U_1^2/(\rho^2\mathcal Q))^{1/4}
 \le \sqrt{U_1}(1+U_1^2/\mathcal Q)^{1/4}.
\end{equation*}
For the second polynomial $(i,\mathcal Q)=1$ on the support,
so \eqref{eq:ocsparse} applies. We have
$\sum_i|b_i^*|\prec H^2$, since each pair $h,h'$ gives only
one $j$, and $\|b^*\|_2\prec B_Y$. Its fourth norm is therefore
$\prec B_Y+(Y/\mathcal Q)^{1/4}H^2$.
Averaging this last bound over $s,s'$ by \eqref{eq:ocby} gives
\begin{equation*}
 \preceq H_0\left(
       \left(\frac{Y}{LH_0}\right)^{1/2}+
       \left(\frac{Y}{LH_0}\right)^{1/4}
       \left(\frac{H_0^5}{L}\right)^{1/4}\right).
\end{equation*}
Multiplication by $\mathcal R^{7/64}$ leaves positive powers of
both $Y$ and $U_1$. At the upper limit for $U_1$ we have
$(1+U_1^2/\mathcal Q)^{1/4}\preceq\sqrt D$.
Multiply by $N/D$, allow $L^2$ pairs and divide by
\eqref{eq:ocscale}. The relative cost is
\begin{equation*}
 \preceq \frac{L^{3/2}H_0D}N
           (1+\sqrt x/L^2)^{1/2}(1+H_0^5/L)^{1/4}.
\end{equation*}
The exponent at $Q=\sqrt x$ is
\begin{equation*}
 3\ell/2+r-1/2+(1/4-\ell)_++(5r-\ell)_+/4.
\end{equation*}
This is increasing in both variables and has value $-1/1600$
at $(\ell,r)=(0.2825,0.065)$. At this endpoint, applying
\eqref{eq:ocprod} alone to a polynomial of length $LH_0$
would replace $(5r-\ell)_+/4$ by $r/2$ and give $17/800$.
This is where we need the $\ell^1$ term in \eqref{eq:ocsparse}.
Varying $Q$ over the allowed
interval costs at most $x^{10\nu}$ in all these estimates.

The allowance in $\preceq$ includes
$x^{20000\delta_0}$ from \eqref{eq:decay}. In
\eqref{eq:ocdirect} and in the last bound, the two choices
of $e,e'$ cost $O(x^{2\delta_0})$, the factors $D_1/D$ or their
reciprocals from the prefactor, normalization and number of
$d$ cost $O(x^{9\delta_0})$ together, and the displayed Hecke
estimates cost at most $x^{5\delta_0}$ beyond the stated powers.
Replacing $U_1,Y,H$ by their upper bounds after absorbing
$\mathcal R^{7/64}$ costs at most $O(x^{30\delta_0})$ since the
respective powers are at most $2,1,2$ and the ratios to
$DL,ZH_0,H_0$ are $O(x^{3\delta_0})$. These losses, including
$x^{\nu/4}$ from the prescribed index, fit within~$\preceq$.

Since $10^5\delta_0+10\nu+120\xi<1/3200$, the spectral terms
save at least $x^{1/3200}$ in the second square. The diagonal
in \eqref{eq:ocdiag} saves at least $x^{\delta_0/2}$ including
separation, and the $m_1=0$ estimate is smaller. Taking the
square root gives relative cost $\prec x^{-\delta_0/4}$ in the
first square, in addition to exclusions costing $\prec x^{-\xi}+QE/N\ll x^{-\omega/3}$.
Together with \eqref{eq:ocvariance} and the two estimates
involving $B_t$, this proves \eqref{eq:ocdisp}. The first
application of Cauchy's inequality gives
$\prec x^{1-\omega/6}$ for the original sum. Taking the
$\eps$ in $\prec$ smaller than $\omega/12$ proves
Proposition~\ref{prop:offcenter}. \hfill$\square$

\section{One free variable and a short prime}\label{sec:free}

In one of the products of four factors in
Section~\ref{sec:reduction}, removing a sieve divisor leaves a
free variable. For a fixed residue and a roughness condition
on this variable see Bombieri, Friedlander and
Iwaniec~\cite[Theorem~$5^*$]{BFIsecond}, in the form quoted by
Maynard~\cite[Lemma~8.5]{Maynard}.
We use the parameters
$\nu,\omega,\xi$ of Section~\ref{sec:offcenter}. As in
Proposition~\ref{prop:offcenter}, lengths and support endpoints
may vary by bounded factors.

\begin{proposition}\label{prop:free}
Let $K=x^k$, $L=x^\ell$, $M\gg x^{0.30}$ and $MKL\asymp x$ with
\begin{equation*}
 0.152\le k\le 0.20,\qquad k+\ell\ge 0.565 .
\end{equation*}
Let $1\le d\le x^{10^{-21}}$,
$x^{1/2-\nu}\le Q\le x^{1/2+\nu}$ and $1\le|a|\le x^{1+\nu}$.
Fix $B_0>0$, $1\le s_0\le(\log x)^{B_0}$ and a class $c\bmod s_0$.
For any interval $I\subset[L,2L]$ and divisor-bounded
coefficients $\alpha_p,\beta_m$ we have
\begin{equation*}
 \sum_{\substack{q\sim Q\\(q,as_0)=1}}
 \left|\sum_{\substack{p\sim K\ {\rm prime}\\m\sim M,\ dv\in I\\ v\equiv c\bmod s_0}}
    \alpha_p\beta_m
 \left(\ind_{pmdv\equiv a\bmod q}
                  -\frac{\ind_{(pmdv,q)=1}}{\varphi(q)}\right)\right|
 \ll_{B_0} \frac{x^{1-\omega/16}}d .
\end{equation*}
\end{proposition}

\begin{proof}
Omit $(q,d)>1$, for which both terms vanish.
Removing the primes $p\mid a$ costs $\prec MKL/(dK)+Q$.
For $pmdv\ne a$ count the moduli by divisors of $pmdv-a$.
At equality there are $\prec1$ tuples. Smooth the endpoints of $I$ on the
scale $Lx^{-\xi}$. The resulting boundary costs
$\prec (MKL/d)x^{-\xi}+Q$ by the same argument and direct
summation for the mean. Write the smoothed weight as $W(dv/L)$.
For $(pmd,q)=1$ apply Poisson summation to the single class of $v$
modulo $q s_0$. The zero term is $L\widehat W(0)/(d q s_0)$.
In the coprime mean the restrictions $r\mid v$, $v\equiv c\bmod s_0$
give one class modulo $rs_0$ for every $r\mid q$. Thus the mean
differs from the zero term by $O(\tau(q)/\varphi(q))$ by M\"obius
inversion and bounded variation. Its total error is $\prec KM$.
With $H=x^{2\xi}ds_0Q/L$, the nonzero terms are
\begin{equation*}
 \frac L{ds_0q}\sum_{0<|h|\le H}
       \widehat W(hL/(ds_0q))e_q(ah\ol{pmds_0})e_{s_0}(hc\ol q)
\end{equation*}
up to $O_A(x^{-A})$ for every $A>0$ by integration by parts,
since $\|W^{(j)}\|_\infty\ll_j x^{j\xi}$. For $s_0=1$ the last
factor is one. Fix $q\bmod s_0$, at a cost of at most $s_0$,
and include this last factor in the coefficient of $h$.
Put $b=(a,ds_0)$ and $(a_1,d_1,L_1)=(a/b,ds_0/b,L/b)$.
Then $(a_1,d_1)=1$ even if $(d,s_0)>1$, and
$MKL_1/d_1=(MKL/d)/s_0$. We retain the original moduli and
prime supports, so $p\nmid a_1$. In the rest of this proof
write $a,d,L$ for $a_1,d_1,L_1$, keeping $x,k,\ell$ unchanged.
We have
\begin{equation*}
 MKL\asymp x/b,\qquad b,d\le x^{2\cdot10^{-21}},
 \qquad H=x^{2\xi}dQ/L .
\end{equation*}
We may assume $H\ge1$. Since $\ell\ge 0.365$ and $L=x^\ell/b$,
\begin{equation*}
 H/K\ll x^{-0.065+3\xi},\qquad H\ll x^{0.135+3\xi}.
\end{equation*}
Extract $L/(dQ)$ and separate the $h,q$ weight by Fourier
inversion on the scales $H,Q$. Since $HL/(dQ)=x^{2\xi}$, two
derivatives in each variable cost at most $O(x^{16\xi})$.
Apply Cauchy's inequality in $q,m$ and majorize both supports
by smooth nonnegative weights $W_2(q/Q),V(m/M)$. We can now
drop the original subset restriction on $q$ and retain only
$(dm,q)=1$ and $(p,q)=1$. For each separated weight put
\begin{equation*}
 \mathcal D=\sum_{(dm,q)=1}W_2(q/Q)V(m/M)
 \left|\sum_{\substack{p\sim K,\ (p,aq)=1\\0<|h|\le H}}
       \gamma_{p,h} e_q(ah\ol{pmd})\right|^2 ,
\end{equation*}
where $p$ is prime and $|\gamma_{p,h}|\le1$ after extracting
the fixed bound for $|\alpha_p|$ on primes. The separated $q$
factor and $\beta_m$ enter only the first factor of Cauchy's
inequality.
Relative to $MKL/d$ the nonzero terms are thus bounded by
\begin{equation*}
 \prec x^{16\xi}\sup_\gamma
             \left(\frac{\mathcal D}{QMK^2}\right)^{1/2}.
\end{equation*}

On expansion put $g=(p,p')$, $C=d[p,p']$,
$j=(p'h-ph')/g$. For $j=0$ we must have $p=p'$, $h=h'$,
so the cost in $\mathcal D/(QMK^2)$ is $\prec H/K$. Otherwise Poisson
summation in $m$ gives
\begin{equation*}
 \frac Mq\sum_{u\in\mathbb Z}
   \widehat V(uM/q)\mathrm{Kl}(u\ol C,aj;q).
\end{equation*}
The Ramanujan sum for $u=0$ costs $\prec H^2/Q$ relatively
by summing $(q,aj)/q$ over $q$.
Put $U_*=Q/M$. By rapid decay we need only $|u|\le x^\xi U_*$.
For $p=p'$ and $uj\ne0$ apply the Weil bound and use
$\sum_{q\asymp Q}(u,q)^{1/2}\ll Q\tau(|u|)$. Counting
$O(KH^2)$ triples $p,h,h'$ gives a relative cost
\begin{equation*}
 \prec x^\xi\frac{H^2\sqrt Q}{KM}
 \ll x^{1/4-\ell+6\xi}.
\end{equation*}

Suppose $p\ne p'$. Take blocks $|u|\asymp U\ll x^\xi U_*$ and
$|j|\asymp Y\ll KH$, fixing both signs. Put
\begin{equation*}
 B_Y(p,p')^2=\#\{(h,h'):0<|h|,|h'|\le H,\quad
                                  |p'h-ph'|\asymp Y\}.
\end{equation*}
Since $2H<\min(p,p')$, reduction modulo $p$ determines $h$
from $j$, hence also $h'$. Thus the squared norm of the
coefficients on $j$ is at most $B_Y(p,p')^2$.
By \eqref{eq:ocby} with $L=K$ and both multipliers equal to one,
\begin{equation}\label{eq:freediff}
 \frac1{K^2}\sum_{p\ne p'}B_Y(p,p')^2\ll\frac{HY}{K}.
\end{equation}

We have $C\asymp dK^2$, $(a,C)=1$ and the only restriction
on $q$ is $(q,C)=1$. Use Kuznetsov at $\infty,W_C\infty$
of level $C$, with prefactor $M\sqrt C$. Put
\begin{equation*}
 \mathcal X^2=\frac{Q^2 C}{|a|UY},\qquad
 \mathcal R=\frac{U_* KH}{UY}\gg x^{-\xi}.
\end{equation*}
Since $U_* KH/C\asymp x^{2\xi}bQ^2/x$, we have
$|a|\mathcal X^2\ll x\mathcal R$ and $\mathcal X^{-1}\ll x^{5\xi}$.
Also
\begin{equation*}
 U/C\ll x^{3\xi}bQ^2/(xKH)\ll x^{5\xi},
 \qquad Y/C\ll H/(dK)\ll1,
\end{equation*}
since $H\ge1$ and $H/K\ll1$.
In \eqref{eq:decay} take
\begin{equation*}
 y=\frac{4\pi\sqrt{|uaj|}}{q\sqrt C},\qquad
 (r,s,w,A)=\left(\frac{|u|}U,\frac{|j|}Y,\frac qQ,\frac{UM}Q\right)
\end{equation*}
for the weight $W_2(q/Q)\widehat V(uM/q)$.

As in Section~\ref{sec:offcenter}, reverse both Kloosterman
indices if $u<0$. Apply Hecke inversion at the Fricke cusp,
retaining the sign of the second index and taking the character
basis on the continuous spectrum. For $h_1\mid(a,j)$ the
pointwise estimate of Kim and Sarnak~\cite[Appendix~2, Proposition~2]{kim}
and the divisor bound on the other spectra give
\begin{equation*}
 |\lambda_f(|a|/h_1)|\max(1,\mathcal X)^{\theta_f}
 \prec x^\xi x^{7/64}\mathcal R^{7/64}.
\end{equation*}
For fixed $h_1\mid a$ the coefficient norms at indices $|u|$
and $\operatorname{sgn}(u a)j/h_1$ are $\ll\sqrt U$ and
$\le B_Y(p,p')$, respectively. Cauchy's inequality and
Lemma~\ref{lem:lgs} thus cost
$\prec T_0^2 x^{5\xi}\sqrt U B_Y(p,p')$ on a block $T_0$.
Summing $T_0^2$ against the decay in \eqref{eq:decay}
costs $\prec (1+\mathcal X^{-1})^2\ll x^{10\xi}$.
By Cauchy's inequality over $p,p'$ and \eqref{eq:freediff},
the averaged length factor including the remaining exceptional
weight is bounded by
\begin{equation*}
 \sqrt{UHY/K}\left(\frac{U_*KH}{UY}\right)^{7/64}
    =\sqrt{U_*}H\left(\frac{UY}{U_*KH}\right)^{25/64}
    \ll x^\xi\sqrt{U_*}H .
\end{equation*}
Restoring $M\sqrt C\asymp MK\sqrt d$, using $\sqrt d\le x^\xi$
and dividing by $QMK^2$, we get a relative cost
\begin{equation*}
 \prec x^{18\xi+7/64}\frac KQ\sqrt{Q/M}\,H
 \ll x^{7/64-1/4+3k/2-\ell/2+22\xi}.
\end{equation*}
Here $7/64-1/4+3k/2-\ell/2\le -37/1600$.
The diagonal and the zero frequency cost
$\prec H/K+H^2/Q\ll x^{-0.065+6\xi}$. Hence
$\mathcal D/(QMK^2)\prec x^{-1/50}$. Taking the square root
and restoring $x^{16\xi}$ leaves a saving of at least $x^{1/200}$.
The boundary error, the coprime mean and the sum over classes
modulo $s_0$ are absorbed in the stated bound.
\end{proof}

\section{A mean square for three smooth Hecke sums}\label{sec:sixth}

Blomer, Humphries, Khan and Milinovich~\cite[Theorem~2 and Section~4]{BHKM}
proved a sixth moment estimate for central values averaged over the level.
Section~\ref{sec:unbalanced} requires a sixth moment of a single
smooth Hecke sum. We use their change of level for three sums
whose lengths can vary independently. This freedom lets us
alternate over six triples with the same product. Only the
trivial inducing character contributes residues. For $t\ne0$
there are two possible poles $1\pm it$ for each variable.
The alternating sum cancels the triple residues, and a common
contour gives a uniform estimate as the poles coalesce.

Let $0<\varpi\le 1/100$ and put
\begin{equation*}
                 \tau_0=\varpi/40,\qquad \lambda=\varpi/10^6 .
\end{equation*}
For primitive Maass cusp forms $f$ of trivial character write
\begin{align*}
 P_f(X;\psi,\alpha)&=\sum_{n\ge1}\lambda_f(n)\psi(n/X)(n/X)^{i\alpha},\\
 \|F\|_B^2&=\sum_{q\asymp B^2}\frac1q\sum_{l\mid q}
      \sum_{\substack{f\ {\rm new\ Maass}(l)\\|\kappa_f|\le B^\lambda}}
           |F_f|^2 .
\end{align*}
Here $\kappa_f$ is the spectral parameter
and the constants in $\asymp$ are fixed. In this section $\prec$
permits $B^\eps$ for every fixed $\eps>0$, and $(dT)^\eps$ on a
switched level $d$ and a spectral block $T$.

\begin{lemma}\label{lem:smoothsix}
Let $B\ge2$, $X_i\ge1$ and $V=X_1X_2X_3$.
Let $\alpha_i\in\R$ with $|\alpha_i|\le B^\lambda$ for $1\le i\le3$.
Suppose that the $\psi_i$ belong to fixed bounded families of
smooth functions supported in a fixed
compact subinterval of $(0,\infty)$. Then
\begin{equation*}
 \left\|\prod_{i=1}^3P_f(X_i;\psi_i,\alpha_i)\right\|_B^2
                    \ll_{\varpi} B^{2+\varpi} V .
\end{equation*}
The implied constant may also depend on the fixed families
and their common support.
\end{lemma}

\subsection{Passing to a single Hecke index}

Assume for now $V\le B^9$ and $B$ sufficiently large in terms
of $\varpi$, since bounded $B$ then gives only bounded sums. Put
$P_*=\prod_{p\le100}p$, $\phi_i(t)=\psi_i(t)t^{i\alpha_i}$ and
\begin{equation*}
 A_f(\mathbf X)=\sum_{(n_1n_2n_3,P_*)=1}\lambda_f(n_1n_2n_3)
                          \prod_{i=1}^3\phi_i(n_i/X_i).
\end{equation*}
The coefficient of any index $v$ is $O(\tau_3(v))$. Thus
\eqref{eq:lift} and Lemma~\ref{lem:lgs}, summed over $q$, give
\begin{equation}\label{eq:smallbase}
                \|A(\mathbf X)\|_B^2\prec (B^{2+2\lambda}+V)V.
\end{equation}
At a prime $p$ write $a=\lambda_f(p)$ and $\epsilon_p=\ind_{p\nmid l}$.
Set
\begin{equation*}
 D_p(y)=1-ay+\epsilon_p y^2,\qquad
 F_p(\mathbf y)=1-\epsilon_p(y_1y_2+y_2y_3+y_3y_1)
                            +\epsilon_p a y_1y_2y_3.
\end{equation*}
The Hecke recurrence at $p$ gives
\begin{equation}\label{eq:smalllocal}
 \sum_{i,j,k\ge0}\lambda_f(p^{i+j+k})y_1^i y_2^j y_3^k
           =F_p(\mathbf y)\prod_{\nu=1}^3D_p(y_\nu)^{-1}.
\end{equation}
Multiplication by the three denominators annihilates the coefficients
with any exponent at least two, and the eight remaining coefficients
give the stated polynomial, also at bad primes.

For $y_i=p^{-w_i}$ let $F$ be the product of $F_p$ for $p>100$
and of $\prod_iD_p(y_i)$ for $p\le100$. The series for the single
index restricted by $P_*$ is $F\prod_i L(w_i,f)$. Both $F$ and
$F^{-1}$ have coefficients dominated independently of $f$ by
$b(\mathbf h)\ge0$ with
\begin{equation}\label{eq:smallEuler}
 \sum_{\mathbf h}\frac{b(\mathbf h)}
               {(h_1h_2h_3)^{1/2+\nu}}<\infty
                     \qquad(\nu>0).
\end{equation}
For $p>100$ the nonconstant terms in absolute value sum to at most
$3p^{-1-2\nu}+2p^{7/64-3/2-3\nu}<1$ on these lines.
At the remaining primes use
$|\lambda_f(p^j)|\le(j+1)p^{7j/64}$ by Kim and Sarnak~\cite[Appendix~2, Proposition~2]{kim}.
Comparing coefficients in either direction replaces $X_i$ by
$X_i/h_i$ with multiplier bounded by $b(\mathbf h)$. Nonempty
sums require $h_i\ll X_i$. We may raise lengths below one to
one by a bounded rescaling of the weight and a constant phase.
Thus the new length $\max(1,X_i/h_i)$ is at most $X_i$.
In the norm divided by $\sqrt V$ the cost by \eqref{eq:smallEuler} is
\begin{equation*}
 \ll \sum_{\prod h_i\ll V}\frac{b(\mathbf h)}{\sqrt{h_1h_2h_3}}
       \ll_\nu V^\nu
\end{equation*}
for every $\nu>0$, hence $\prec1$. Thus \eqref{eq:smallbase} holds
also for the product of the three $P_f$.

\subsection{An alternating sum at fixed total length}

Write $X_i=B^{u_i}$ and suppose that
\begin{equation*}
  1+\tau_0\ge u_1\ge u_2\ge u_3\ge0,\qquad
  \sum_i u_i=2+s,\qquad 20\tau_0<s\le1+3\tau_0,\qquad
  |\alpha_i|\le B^{2\lambda}.
\end{equation*}
Put $d_1=0$, $d_{i+1}=d_i+1+5\tau_0-u_i$ for $i=1,2$. For each
permutation $\pi\in S_3$ take
\begin{equation*}
             X_i(\pi)=B^{u_i-d_i+d_{\pi(i)}}.
\end{equation*}
Their product is $V$. Every exponent is at least $u_3-d_3=s-10\tau_0$.
If $\pi$ is nontrivial, the first $i$ it moves satisfies $\pi(i)>i$,
so that $X_i(\pi)\ge B^{1+5\tau_0}$. Also
\begin{equation}\label{eq:smallalternation}
 \sum_{\pi\in S_3}\operatorname{sgn}(\pi)\prod_i X_i(\pi)^{w_i}
    =\prod_i (X_iB^{-d_i})^{w_i}
      \det\big(B^{w_i d_j}\big)_{1\le i,j\le3}.
\end{equation}
Two equal $w_i$ give identical rows. This will cancel the triple
residues after the change of level. We first prove that
\begin{equation}\label{eq:smallaltbound}
 \left\|\sum_{\pi\in S_3}\operatorname{sgn}(\pi) A(\mathbf X(\pi))\right\|_B^2
                    \prec B^{2+11\tau_0}V.
\end{equation}

Write $c_v$ for the signed sum of the six coefficients at $v$.
It is independent of the level, supported on $v\asymp V$ and
$O(\tau_3(v))$. Apply \eqref{eq:lift}, absorbing $1/q$, and use
the positive test of Section~\ref{sec:switch} with $T_0=B^\lambda$
and a smooth majorant $W_0$ in $q/B^2$. The diagonal costs
$\prec B^{2+1000\lambda}V$. Up to a constant the off-diagonal is
\begin{equation*}
 \sum_{v,v'}\ol c_v c_{v'}\sum_{d,q\ge1}
 \frac{\mathrm{Kl}(v,v';qd)}{qd}\,
 W_0(q/B^2)\, K_H\left(\frac{4\pi\sqrt{vv'}}{qd}\right),
\end{equation*}
absolutely convergent by Section~\ref{sec:switch}. At fixed $d$
the moduli $qd$ now run over all geometric moduli of level $d$.
Put $X=V/B^2=B^s$, $Z=X/d$ and $z=4\pi\sqrt{vv'}/(qd)$.
In $W_0(4\pi\sqrt{y_1y_2}/(z/Z))$ separate $y_1=v/V$, $y_2=v'/V$
by Mellin inversion with smooth cutoffs equal to one on their
supports. The coefficients decay rapidly in both frequencies,
also after fixed powers of $z\partial_z$. Apply the geometric
formula and \eqref{eq:back}. Bounding the two spectral sums by
$2|ab|\le |a|^2+|b|^2$ and reversing the frequency of the
conjugated sum, we obtain the bound
\begin{equation}\label{eq:smallback}
\begin{split}
 &B^{1000\lambda}\sum_{d\ge1}\sum_T
  \frac{\min(1,Z^{10})}{Z}
     \left(1+\frac{T^2}{\max(1,Z)}\right)^{-10}\\
 &\qquad{}\times\int_{\mathbb R}\sum_{u\in\mathcal B(d,T)}
   \left|\sum_v c_v(v/V)^{i\beta} r_u(v)\right|^2
                     \frac{\dd\beta}{(1+|\beta|)^{10000}},
\end{split}
\end{equation}
up to the losses in $\prec$, with all three spectra included.
We may first restrict $d$ to a finite range. Indeed
Lemma~\ref{lem:lgs} bounds the spectral sum under the integral by
$\prec (T^2+V/d)V$, uniformly in $\beta$. For $d>X$ the weight
is $(X/d)^9(1+T^2)^{-10}$. This justifies the interchange of the
sums and integrals without using the estimate below.
In \eqref{eq:back} the power $1000$ of $T_0$ suffices. The Gaussian
has a polynomial factor of degree $42$, at most eleven transfers
add at most two powers each and the shift by ten costs at most
twenty more. The Mellin derivatives act only on the cutoff.
Since $V=\prod_i X_i(\pi)$, the common twist is
$(v/V)^{i\beta}=\prod_i(n_i/X_i(\pi))^{i\beta}$.
It replaces each $\alpha_i$ by $\alpha_i+\beta$ for all six
permutations. We keep the same integration variables in these
terms until the alternating sum has been formed.

We shall prove that the spectral sum under the integral is
\begin{equation}\label{eq:smallreverse}
 \prec \frac{B^{1000\lambda}(1+|\beta|)^{1000}}d
             \left\{ V(dT^2)^2+V^2 B^{-s+10\tau_0}\right\}.
\end{equation}
For $d\le X$ and $T^2\le X/d$ we have $dT^2\le X$ and
$1/(dZ)=1/X$, so summing over these $d$ costs no further power of $X$.
For $d>X$ use $\sum_{d>X}Z^9(1+d^2/X^2)/d\ll1$.
Larger $T^2>\max(1,Z)$ sum geometrically. Thus \eqref{eq:smallback} is
\begin{equation*}
 \prec B^{2000\lambda}\big(VX^2+V^2 B^{-s+10\tau_0}\big)
 \le 2 B^{2+11\tau_0}V ,
\end{equation*}
since $2s\le 2+6\tau_0$ and $2000\lambda<\tau_0$.

\subsection{Residues after the change of level}

Apply \eqref{eq:old2} to the sum in \eqref{eq:smallreverse}. For
$l\mid d$ and $g\mid d/l$ the expression to estimate is
\begin{equation*}
 \frac{g}{d}\sum_{f\in\mathcal F(l,T)} |b_f|^2
 \left|\sum_{g\mid v} c_v(v/V)^{i\beta}
                                      \lambda_f(v/g)\right|^2 ,
 \qquad b_f=\sqrt l\,r_f(1).
\end{equation*}
It vanishes if $(g,P_*)>1$. Otherwise write
$\wt\psi(w)=\int_0^\infty\psi(t)t^w\,\dd t/t$. On $\Re w_i=2$
the Mellin integrand for the inner sum is
\begin{equation*}
 \left(\sum_{\pi\in S_3}\operatorname{sgn}(\pi)\prod_i X_i(\pi)^{w_i}\right)
 G_{f,g}(\mathbf w)
 \prod_i \wt\psi_i(w_i+i\alpha_i+i\beta)L(w_i,f).
\end{equation*}
The Euler product and the Mellin transforms are common to all six permutations.
For $\Re w_i\ge1/2+\nu$ with $0<\nu<1/8$ we have
$G_{f,g}(\mathbf w)\ll_\nu g^{-1/2}$.
For $p^j\Vert g$ replace $F_p$ in \eqref{eq:smalllocal}
by
\begin{equation*}
 \prod_iD_p(y_i)
   \sum_{a+b+c\ge j}\lambda_f(p^{a+b+c-j})y_1^a y_2^b y_3^c.
\end{equation*}
This is $O((j+1)^2p^{-j(1/2+\nu)})$ by summing a geometric series
with polynomial factors. The product of the constants and divisor
factors is absorbed by $g^\nu$. The other Euler factors converge
by \eqref{eq:smallEuler}. Thus $G_{f,g}$ is holomorphic there
and independent of $\pi$. Its squared bound cancels the factor
$g$ in $g/d$, with at most $\tau(d)^2$ pairs $(l,g)$.

Move the lines to $\Re w_i=1/2+\nu$, with $\nu$ small enough to
absorb $V^{2\nu}$ in $\prec$. For cusp forms put $D=lT^2$ and
$z=1/2+\nu+iv$. Take $W\in C_c^\infty([0,\infty))$ equal to
one near zero. By the functional equation in Iwaniec and
Kowalski~\cite[Chapters~5 and~14]{ik}, Stirling's formula and
absolute convergence at real part two,
$L(-1+it,f)\ll D^{3/2}(1+|t|)^3$.
Moving the Mellin integral for the following sum from $\Re w=2$
to $\Re(z+w)=-1$ crosses only the pole of $\wt W(w)$ at zero,
of residue one. Hence
\begin{equation*}
 L(z,f)=\sum_{n\ge1}\lambda_f(n)n^{-z}W(n/D)
                    +O_\nu(D^{-\nu}(1+|v|)^3).
\end{equation*}
The coefficient norm on $n\asymp N\ll D$ is $O(N^{-\nu})$.
Lemma~\ref{lem:lgs} at infinity on these pieces and at index one
for the error gives
\begin{equation*}
 \sum_{\substack{f\in\cF(l,T)\\ f\ {\rm cuspidal}}}
         |b_f|^2|L(z,f)|^2\prec D(1+|v|)^6 .
\end{equation*}
For the other two factors we use
$L(z,f)\prec D^{1/4}(1+|v|)^2$. To see the uniformity, take
$M=1$ and level $l$ in Blomer and Khan~\cite[(3.12)]{blomer}.
Since $|b_f|^{-1}\prec1$, this gives
$\sum_{n\le N}|\lambda_f(n)|^2\ll_\eps N(lTN)^\eps$.
Cauchy's inequality on dyadic intervals bounds the series on
$\Re z=1+\nu$. The functional equation and convexity now give
the stated bound, since the analytic conductor is
$\ll l(T+|v|)^2$. We apply Minkowski's inequality, using the
mean square for one factor and convexity for the other two.
Rapid decay in $\Im w_i+\alpha_i+\beta$ gives a cost
$\prec VD^2(1+B^{2\lambda}+|\beta|)^{14}/d$, within the
first term of \eqref{eq:smallreverse}.
On the primitive continuous spectrum $l=h^2$ and
the character expansion in Section~\ref{sec:basis} gives the $L$-function $L(w+it,\chi)L(w-it,\bar\chi)$
with $\chi$ primitive modulo $h$.
On the shifted lines each pair is bounded by
$\prec (hT)^{1/2}(1+|\Im w|)^2$ by convexity. There are $O(h)$
characters and the integration length is $O(T)$. With the bound
for $b_f$ in Section~\ref{sec:basis} this costs at most
$V(hT)^4/d$ apart from the stated frequency factors.

Only $h=1$ contributes residues. For $t\ne0$ a triple residue
has $w_i\in\{1+it,1-it\}$ for all $i$. Thus two rows of the
determinant in \eqref{eq:smallalternation} agree and the residue
vanishes. If one or two residues are taken, at least one
variable remains on the shifted
line. Its length is at least $B^{s-10\tau_0}$ for every permutation.
Thus the contribution before squaring is at most
\begin{equation*}
 \prec g^{-1/2} V B^{-(s-10\tau_0)/2}
       (1+B^{2\lambda}+|\beta|)^{100}(1+|t|)^{-2}.
\end{equation*}
For $|t|\le1/\log B$ enclose both poles of each residue variable
by the circle $|w-1|=2/\log B$, to the right of the shifted
line for large $B$. For each fixed set of residue variables
sum over all signs before taking
absolute values. The contour stays at distance at least
$1/\log B$ from the poles, and $X_i(\pi)^{2/\log B}=O(1)$.
These integrals cost at most a power of $\log B$ and are
continuous at $t=0$. In particular the integral over three
circles vanishes there as well, by its vanishing for $t\ne0$.
Outside that interval the factors $\zeta(1\pm2it)$ cost at most
logarithms, and a Mellin transform at a pole provides the decay for
$|t|>2(1+B^{2\lambda}+|\beta|)$. Squaring and integrating proves
the second term of \eqref{eq:smallreverse}.

\subsection{Duality and descent in the total length}

\begin{proof}[Proof of Lemma~\ref{lem:smoothsix}]
To shorten one sum we use the primitive functional equation
of Iwaniec and Kowalski~\cite[Chapters~5 and~14]{ik}.
For parity $\epsilon_f\in\{0,1\}$ put
$G(u)=\pi^{-u}\prod_\pm\Gamma((u+\epsilon_f\pm i\kappa_f)/2)$.
Move the Mellin integral of $X^s\wt\psi(s+i\alpha)L(s,f)$
from $\Re s=2$ to $\Re s=-1$ and set $u=1-s$.
Since $L(s,f)$ is entire of polynomial growth in this strip,
we obtain, with $|\epsilon(f)|=1$,
\begin{equation}\label{eq:dualshort}
 P_f(X;\psi,\alpha)=
 \frac{\epsilon(f)X}{\sqrt l}\sum_{n\ge1}\lambda_f(n)
 \frac1{2\pi i}\int_{(2)}
 \wt\psi(1-u+i\alpha)\frac{G(u)}{G(1-u)}(Xn/l)^{-u}\dd u .
\end{equation}
If $X=\max_i X_i>B^3$, take $\Re u=30$ for a longest sum.
Stirling's formula and rapid decay give the bound
\begin{equation*}
 \ll \frac X{\sqrt l}\left(\frac lX\right)^{30}
               B^{60\lambda}\sum_{n\ge1}\frac{\tau(n)n^{7/64}}{n^{30}}
 \ll X^{-8},
\end{equation*}
since $l\ll B^2$. The other two factors are each $O(X^{5/4})$.
This suffices by \eqref{eq:lift} and Lemma~\ref{lem:lgs} with index one,
which give $\|1\|_B^2\prec B^{2+2\lambda}$.

We may now assume $V\le B^9$. Every term treated by induction
satisfies this bound. Permutations preserve $V$, and we estimate
the dual blocks with $\rho>B^{\tau_0/2}$ directly.
Put $J=\lceil 14/\tau_0\rceil$.
For $0\le j\le J$ we prove by induction the bound
$\|\prod_i P_f(X_i;\psi_i,\alpha_i)\|_B^2\prec B^{2+20\tau_0}V$
in the range
\begin{equation*}
 \log_B V\le2+20\tau_0+j\tau_0/2,\qquad
 |\alpha_i|\le(J+1-j)B^\lambda .
\end{equation*}
For $B$ large in terms of $\varpi$ the last bound is at most
$B^{2\lambda}$. The initial case follows from \eqref{eq:smallbase}.

At each step $j\ge1$ we first prove the bound when some
$X_i\ge B^{1+\tau_0}$, using only step $j-1$. We then use this
case at step $j$ when handling the five nonidentity permutations.
In the first case split $l\asymp L$ and apply \eqref{eq:dualshort}
to the sum of length $X_i$.
In the dual series insert smooth dyadic cutoffs at $n\asymp Y$,
$Y\ge1$, and put $\rho=X_iY/L$. On a piece take $u=\sigma+iv$
in the transform. After dividing the original sum by $\sqrt{X_i}$
and the new sum by $\sqrt Y$, the multiplier in absolute value is
\begin{equation*}
 \ll_\sigma \rho^{1/2-\sigma}
      \left|\wt\psi_i(1-u+i\alpha_i)\frac{G(u)}{G(1-u)}\right|.
\end{equation*}
The dual weight is a fixed cutoff times $(n/Y)^{-\sigma-iv}$.
For $\rho>B^{\tau_0/2}$ take $\sigma=100/\tau_0$.
Stirling's formula bounds the integrated multiplier by
$O_\sigma(\rho^{1/2-\sigma} B^{4\sigma\lambda})$.
At the first such scale this is $O(B^{-49})$, and the remaining
powers of $\rho$ sum geometrically even with the trivial bound
$O(Y^{3/4})$ for the normalized sum, since $Y\ll B^2\rho$.
The other two sums and $\|1\|_B$ cost less than $B^{20}$.

For $\rho\le B^{\tau_0/2}$ move each finite piece to $\sigma=1/2$.
All poles of $G$ have real part $\le7/64$, and $G(\bar u)=\ol{G(u)}$
makes the quotient unimodular there. The integrated multiplier is
bounded uniformly. Rapid decay restricts $|v-\alpha_i|\le B^\lambda$
at cost $O_A(B^{-A})$ for any $A$. Thus the new twist $-v$ satisfies
\begin{equation*}
        |v|\le(J+2-j)B^\lambda,\qquad
        Y/X_i\ll B^{-3\tau_0/2}.
\end{equation*}
At fixed $v$ take the bound on the multiplier and enlarge the
nonnegative moment to all levels. The preceding step applies to
the new product. Minkowski's inequality and summation over the
$O(\log^2 B)$ choices of $L,Y$ prove the assertion for these products.

If all $X_i<B^{1+\tau_0}$, use \eqref{eq:smallEuler} to pass to
$A(\mathbf X')$ at smaller lengths. Use \eqref{eq:smallbase} when
their product is at most $B^{2+20\tau_0}$. Otherwise reorder the
coordinates and apply \eqref{eq:smallaltbound}. Expand the five
other terms back into products by \eqref{eq:smallEuler}.
If the new total length is at most $VB^{-\tau_0/2}$, use the
preceding step. In all other terms each coordinate has decreased
from its permuted length by a factor at most $B^{\tau_0/2}$,
since no coordinate increases on expanding. The coordinate
of length at least $B^{1+5\tau_0}$ therefore remains longer than
$B^{1+\tau_0}$. The case just proved at step $j$ applies.
The number of steps depends only on $\varpi$, so the weights
remain in fixed bounded families and we may divide the allowed
$B^\eps$ loss among the steps. Since
$20\tau_0=\varpi/2$, the lemma follows.
\end{proof}

\section{A small prime factor}\label{sec:unbalanced}

We apply Linnik's dispersion method in the longer variable, following
Fouvry~\cite[Sections~VII--IX]{Fouvry1984} and Fouvry and
Radziwi\l\l~\cite[Sections~3--6]{FR}. For a single integer
$1\le |a|\le X/12$ under a Siegel--Walfisz condition on the shorter
sequence see Wright~\cite[Corollary~2.2(i)]{WrightUnbalanced}
and Pascadi~\cite[Theorem~5.2]{Pascadifractions}.
Both estimates concern a single integer common to the moduli.
In particular, the last term in the minimum in
\cite[(5.1)]{Pascadifractions} requires
$Q\le x^{3/4-\eps}/(|a|^{1/4}N)$, where $N$ is the shorter length.
For divisor-bounded coefficients satisfying his condition~(1.2)
on the short variable of length at least $x^\eps$,
Pouly~\cite[Theorem~1.2]{Poulydivisor} treats $1\le |a|\le x^\rho$
for sufficiently small fixed $\rho>0$ after subtracting the
projection onto characters of conductor at most $x^\rho$.
Here the shortest prime intervals begin below every fixed
power of $x$. We keep the chosen fractions in the first square
for these intervals. For longer intervals a second application
of Cauchy's inequality leads to the smooth sums
of Section~\ref{sec:sixth}.

\begin{proposition}\label{prop:small}
Put $\eta_1=3\delta$, $z_0=x^{1/(\log\log x)^3}$ and suppose that
\begin{equation*}
 z_0/2\le Z\le x^{0.154},\qquad MZ\asymp x,\qquad
 x^{1/2-\eta_1}\le Q\le x^{1/2+\eta_1}.
\end{equation*}
Let $\mathcal A$ consist of at most $x^{\eta_1}$ reduced fractions
$a/b$ with $1\le |a|\le x^{1+\eta_1}$ and $1\le b\le x^{\eta_1}$.
Fix $B_0>0$, $s_0\le(\log x)^{B_0}$ a positive integer, and
a reduced class $c\bmod s_0$. For a fixed interval $I\subset(Z,2Z]$ and a divisor-bounded
sequence $\beta_m$, both independent of $q$, we have
\begin{equation*}
 \sum_{\substack{q\sim Q\\(q,s_0)=1}}\max_{\substack{a/b\in\mathcal A\\(ab,q)=1}}
 \left|\sum_{\substack{p\in I,\ p\ {\rm prime}\\p\equiv c\bmod s_0}}
       \sum_{m\sim M}\beta_m
       \left(\ind_{bpm\equiv a\bmod q}
              -\frac{\ind_{(pm,q)=1}}{\varphi(q)}\right)\right|
              \ll_{A,B_0} x(\log x)^{-A}
\end{equation*}
for every fixed $A>0$. The upper bound on $Z$ may be multiplied by
a fixed constant.
\end{proposition}

In this section put $\xi=10^{-17}$ and $\eta=8\eta_1$.
We use $2\eta_1<\xi/20$ and $8\xi<10^{-14}$. We allow
$x^{1/2-\eta}\le Q\le x^{1/2+\eta}$, retaining $MZ\asymp x$
and $(q,s_0)=1$. Implied constants may depend on $B_0$.
For each modulus choose $a(q)/b(q)$ with $(a(q)b(q),q)=1$.
Using the projection of Section~\ref{sec:central}, put
\begin{equation*}
 E_q(m,p)=\ind_{b(q)pm\equiv a(q)\bmod q}
     -\mathcal P_{q,W}(b(q)pm;a(q)),\qquad
 \alpha_p=\ind_{p\in I,\ p\equiv c\bmod s_0}.
\end{equation*}
For $W=1$ the projection is the coprime average. For longer prime
intervals we prove a power saving after subtracting the contribution
of characters of small conductor. With $p$ restricted to primes we prove
\begin{equation}\label{eq:smallcases}
 \sum_{\substack{q\sim Q\\f_2(q)\le x^\xi}}
 \left|\sum_{p\sim Z}\alpha_p\sum_{m\sim M}\beta_m E_q(m,p)\right|
 \ll_A \begin{cases}
 x(\log x)^{-A} & \text{in case I},\\
 x^{1-\xi/4} & \text{in case II}.
 \end{cases}
\end{equation}
In case I take $W=1$, $z_0/2\le Z<x^{0.0002}$ and the fractions
of the proposition. In case II take $W=x^\xi$,
$x^{0.0001}\le Z\ll x^{0.154}$, $b(q)=1$ and $a(q)=a$ fixed
with $1\le |a|\le x^{1+\eta}$. The overlap allows us to absorb
a fixed denominator into $m$.
Choose coefficients $|\gamma_q|\le1$ to remove the absolute values
and set $\gamma_q=0$ on omitted moduli. Write $a_i=a(q_i)$,
$b_i=b(q_i)$ and $L=\log x$.

\subsection{The first square and its mean}

Remove the $O(L)$ primes dividing $a(q)$, so that
$b(q)pm-a(q)\ne0$ for every integer $m$. For each such prime
the congruence costs $\ll (M/Q)L^{O(1)}$ per modulus
by \eqref{eq:shortdiv} with $J\asymp M/Q\gg x^{0.34}$.
There are at most $W\tau(q)$ characters in the projection.
Thus the total cost of these exclusions is $\ll MWL^{O(1)}$.

Choose a fixed nonnegative $U\in C_c^\infty(0,\infty)$ majorizing
$\ind_{[1,2]}$. By Cauchy's inequality the square of the remaining sum
is at most $ML^{O(1)}\mathcal D$, where
\begin{equation*}
 \mathcal D=\sum_m U(m/M)
 \left|\sum_{q\sim Q}\gamma_q
       \sum_{\substack{p\sim Z\\p\nmid a(q)}}\alpha_p E_q(m,p)\right|^2.
\end{equation*}
Compare $\mathcal D$ with $MZ^2$. Put $d=(q_1,q_2)$ and
$q_0=[q_1,q_2]$. For each pair of primes $p_1,p_2$ we separate
$M\widehat U(0)$ times the mean of
$E_{q_1}(m,p_1)\overline{E_{q_2}(m,p_2)}$ over $m\bmod q_0$.
The product vanishes unless $p_i\nmid q_i$.
Expanding $E_{q_i}$ in characters leaves only conductors above $W$.
By orthogonality in $m$ the two characters must be induced by
the same primitive character of conductor $v\mid d$. The average
of their product, with the second conjugated, is
$\varphi(q_0)/q_0\le1$. Put $B(\chi)=\sum_{p\sim Z}\alpha_p\chi(p)$.
The exclusions $p\mid q_i a_i$ cost $O(L)$ per character. Since
$\sum_{q\sim Q,\,v\mid q}1/\varphi(q)\ll L^{O(1)}/v$,
the contribution of the means to $\mathcal D$ is
\begin{equation*}
 \ll ML^{O(1)}
 \sum_{\substack{W<v\le2Q\\(v,s_0)=1}}\frac1{v^2}
 \left(\sideset{}{^*}\sum_{\chi\bmod v}|B(\chi)|^2+vL^2\right)
\end{equation*}
where the star denotes primitive characters. Orthogonality gives
$\sum_{\chi\bmod v}^* |B(\chi)|^2\ll Z^2+vZ$ by counting pairs of
integers congruent modulo $v$. Thus the part with $v>V\ge W$ is
\begin{equation*}
 \ll ML^{O(1)}(Z^2/V+Z+1).
\end{equation*}
In case II take $V=W=x^\xi$. Since $Z\ge x^{0.0001}$ this gives
$\ll MZ^2L^{O(1)}/W$. In case I take $V=L^F$. For $1<v\le V$
we have $B(\chi)\ll_{D,F,B_0} ZL^{-D}$ by \eqref{eq:smallprime}.
There are at most $v$ characters for each $v$, so their squares
contribute $\ll MZ^2L^{-2D+O(1)}$. The exclusions cost
$\ll ML^{O(1)}$. Since $Z\ge z_0/2$, choosing $F$ and then $D$
large gives any prescribed power of $L$ as a saving.

For the mixed terms and the product of the two projections, expand
the coprimality conditions on $m$ by M\"obius inversion. On each
resulting progression a primitive character has period at most $W$,
and a product of two has period at most $W^2$. After subtraction
of the mean, partial summation costs at most a constant times the
period. Since the sum of the absolute coefficients of one projection
after inversion is at most $W\tau(q)^2/\varphi(q)$ and
$\sum_{q\sim Q}\tau(q)^2/\varphi(q)\ll L^{O(1)}$, the total error is
$\ll (QW^2+W^4)Z^2L^{O(1)}$. This suffices since $M\gg x^{0.846}$.

\subsection{Equal ratios and large common divisors}

We are left with the two congruences
\begin{equation*}
 c_1m\equiv a_1\bmod q_1,\qquad c_2m\equiv a_2\bmod q_2,
 \qquad c_1=b_1 n,\quad c_2=b_2 t
\end{equation*}
and their subtracted mean, where $n,t\sim Z$ are prime and
$(c_i,q_i)=1$. If $a_1c_2=a_2c_1$, then $q_1,q_2,n$ determine
at most one $t$, possibly different from $n$. The corresponding
mean terms cost $\ll MZL$ since
$\sum_{q_1,q_2\sim Q}1/[q_1,q_2]\ll\sum_{d\le 2Q}1/d\ll L$.
In the count itself $q_2\mid c_1m-a_1$ since
\begin{equation*}
       c_2(c_1m-a_1)=c_1(c_2m-a_2),\qquad (c_2,q_2)=1.
\end{equation*}
Write $c_1m-a_1=q_1j\ne0$. For each $q_1$ choose $0\le j_0<b_1$
with $a_1+q_1j_0=b_1w_0$. Then $j=j_0+b_1v$ and
\begin{equation*}
 nm=w_0+q_1v\asymp x,\qquad (w_0,q_1)=(j_0,b_1)=1 .
\end{equation*}
The last equality uses reducedness. The variable $v$ lies in a
translated interval of length $\asymp x/Q$ after enlargement,
with $j=0$ still excluded. Only $w_0+q_1v\asymp x$ is needed,
regardless of the size or sign of $w_0$. Each $v$ gives at
most $\tau(w_0+q_1v)$ choices of $(n,m)$, and each such pair permits
at most $\tau(q_1)\tau(|j_0+b_1v|)$ choices for $q_2$. Applying
Cauchy's inequality and \eqref{eq:shortdiv} to the two linear
polynomials and then summing over $q_1$ gives $\ll xL^{O(1)}$.

Otherwise compatibility requires $d\mid a_1c_2-a_2c_1\ne0$.
For $d>x^\xi$ fix $n,t$ and both fractions. There are $\prec1$
possible $d$, each leaving $O(M/d)$ choices for $m$ in one class.
Both differences $c_i m-a_i$ are nonzero and have $\prec1$ divisors.
The means obey the same bound since
$\sum_{q_i\sim Q,\,(q_1,q_2)=d}1/[q_1,q_2]\ll1/d$.
The two fractions cost at most $x^{2\eta_1}$ in case I and
are fixed in case II. Relative to $MZ^2$ this gives
$\prec x^{2\eta_1-\xi}$ in case I and $\prec x^{-\xi}$ in case II.

\subsection{Reciprocity and the shortest prime ranges}

For $d\le x^\xi$ write $q_i=g_i k_i$, taking in $g_i$ all powers
in $q_i$ of primes dividing $d$. Thus
\begin{equation*}
 D=[g_1,g_2]\le x^{3\xi},\qquad g_i\le x^{2\xi},\qquad
 (k_1,k_2)=(k_1k_2,D)=1 .
\end{equation*}
Indeed $g_i/d$ divides the part of $q_i$ formed by prime powers of
exponent at least two. Fix $g_1,g_2$, the fractions and the classes
of $n,t$ modulo $D$. The two congruences modulo $g_i$ either are
incompatible or specify $m\equiv c\bmod D$.
Poisson summation in $m$ gives the subtracted mean at frequency
zero and, for $h\ne0$, the term
\begin{equation*}
 \frac M{Dk_1k_2}\widehat U\left(\frac{h M}{Dk_1k_2}\right)
 e_D(hc\overline{k_1 k_2})
 e_{k_1}(a_1 h\overline{c_1 D k_2})
 e_{k_2}(a_2 h\overline{c_2 D k_1}).
\end{equation*}
We may restrict to $0<|h|\le H_0=x^\xi Q^2/M\ll Zx^{2\xi}$
with total error $O(x^{-100})$ by rapid decay. Fix the classes
of $h,k_1,k_2$ modulo $D$. Every prime dividing $D$ divides
both $q_i$, so $(D,c_1c_2)=1$. Reciprocity in the $k_1$ factor
gives $e(a_1h/(c_1Dk_1k_2))$ and a factor modulo $D$ determined
by the classes already fixed. The remaining product is
\begin{equation*}
 e_{c_1 k_2}(-a_1h\overline{D k_1})\,
 e_{k_2}(a_2h\overline{c_2Dk_1}).
\end{equation*}
Write $c_1=C_1 C_2$, taking in $C_1$ the full powers of primes
dividing $c_2$. Then $(C_1,C_2k_2)=(C_2,c_2)=1$. The product equals
\begin{equation}\label{eq:smallphase}
 e_{C_1}(-a_1h\overline{Dk_1 C_2 k_2})\,
 e_{C_2 k_2}\big(h(a_2 c_1-a_1 c_2)\overline{C_1 c_2 D k_1}\big).
\end{equation}
For the last factor we have lifted a phase modulo $k_2$ by
multiplying its numerator by $C_2$. This permits $(C_2,k_2)>1$.

Extract $M/Q^2$. The remaining sum has comparison quantity $Q^2Z^2$.
The $g_i$ and five classes modulo $D$ cost at most $x^{20\xi}$.
The two fractions cost at most $x^{2\eta_1}$ in case I only.
Put $K_i=Q/g_i$.
On dyadic boxes in $k_1,k_2,n,t,h$ the real phase has argument
$\ll x^{3\xi}$, since $Dk_1k_2=q_1q_2/d$ and $MZ\asymp x$.
The argument of $\widehat U$ is $\ll x^{2\xi}$ and
$Q^2/(Dk_1k_2)\ll x^\xi$. Multiply these smooth weights by fixed
cutoffs equal to one on the normalized boxes and use Fourier
inversion. Taking up to two derivatives per variable bounds the
integral of the absolute coefficients by $\ll x^{100\xi}$.
The sharp endpoints can be kept in the individual variables.
In particular all restrictions on $q_i$ alone, including the
choice of its fraction, enter coefficients of $k_i$.

In case I fix $n,t,h$ and the classes of $k_1,k_2$ modulo $C_1$.
The first factor in \eqref{eq:smallphase} is fixed. Apply Bettin
and Chandee~\cite[Theorem~1]{BC} to the second with variables
$C_1c_2Dk_1,C_2k_2$, third variable one and multiplier
$\vartheta=h(a_2c_1-a_1c_2)\ne0$. Under the individual conditions
on $k_i$, coprimality of the two variables is equivalent to
$(k_1,k_2)=1$. The lengths $P,N$ are between $x^{0.499}$ and
$x^{0.501}$, $|\vartheta|\le x^{1.001}$ and the product of coefficient
norms is $O(\sqrt{K_1 K_2})=O(Q)$ by extension by zero. The bound is
\begin{align*}
 &\prec Q\left(1+\frac{|\vartheta|}{PN}\right)^{1/2}
 \left((PN)^{7/20}(P+N)^{1/4}+(PN)^{3/8}(P+N)^{1/8}\right)\\
 &\ll Q x^{0.0015}\left(x^{0.501(7/10+1/4)}+x^{0.501(3/4+1/8)}\right).
\end{align*}
The saving against $Q^2$ exceeds $x^{0.02}$, covering
$H_0C_1^2\ll Z^3x^{2\xi+2\eta_1}$ and $x^{120\xi+2\eta_1}$
from the partitions and Fourier integrals. This settles case I.

\subsection{The second square}

In case II, $a_1=a_2=a$, $b_1=b_2=1$ and $n\ne t$. Thus
\eqref{eq:smallphase} is
\begin{equation*}
             e_{n k_2}\big(ah(n-t)\overline{Dt k_1}\big).
\end{equation*}
Color the primes independently with two colors of equal probability.
Require $n$ to have the first color and $t$ the second. Four times
the expectation restores the sum. With a coloring and all preceding
partitions and Fourier variables fixed, write the sum as
\begin{equation*}
 \sum_{\substack{k_i\sim K_i\\(k_1,k_2)=(D,k_2)=1}}
 A_1(k_1)A_2(k_2)
 \sum_{\substack{n,t,h\\(n,k_1)=(t,k_2)=1}}
    z_{n,t,h}\,e_{n k_2}\big(ah(n-t)\overline{Dt k_1}\big) .
\end{equation*}
All coefficients have modulus at most one. The $z_{n,t,h}$ are
independent of $k_1,k_2$ and supported on $(nt,aD)=1$.
In particular the condition $(D,k_1)=1$ is in $A_1$, since the
displayed inverse only requires $(Dt k_1,n k_2)=1$.
By Cauchy's inequality the squared modulus is at most $O(Q^2)$
times
\begin{equation*}
 \mathcal H=\sum_{\substack{k_1,k_2\\(k_1,k_2)=(D,k_2)=1}}
 V_1(k_1/K_1)V_2(k_2/K_2)
 \left|\sum_{\substack{n,t,h\\(n,k_1)=(t,k_2)=1}}
       z_{n,t,h}\,e_{n k_2}\big(ah(n-t)\overline{Dt k_1}\big)\right|^2 ,
\end{equation*}
where $V_i$ are fixed smooth nonnegative majorants of $\ind_{[1,2]}$
of compact support in $(0,\infty)$. The enlargement is made while
the summand is nonnegative. Our comparison quantity for $\mathcal H$ is
\begin{equation}\label{eq:smalltarget}
                               Q^2 Z^4 .
\end{equation}

For the two triples $n,t,h$ and $n',t',h'$ put
\begin{equation*}
 S=[n,n'],\qquad R=[t,t'],\qquad C=DSR,\qquad
 j=\frac Sn\frac Rt h(n-t)-\frac S{n'}\frac R{t'}h'(n'-t').
\end{equation*}
The coloring gives $(S,R)=1$ and the support of $z_{n,t,h}$
gives $(SR,aD)=1$. Also $(D,a)=1$ since $D\mid[q_1,q_2]$ in
the original nonempty group. Thus $(C,a)=1$ even after enlarging
the ranges of $k_1,k_2$. The conditions on $k_1,k_2$ are now exactly
$(k_2,DR)=(k_1,S k_2)=1$. Lifting the first phase to modulus $S k_2$
multiplies the numerator by $S/n$, and replacing the inverse of
$Dt k_1$ by that of $DR k_1$ multiplies it by $R/t$. Hence the
phase in the expanded square is
\begin{equation*}
                     e_{S k_2}(aj\overline{DR k_1}).
\end{equation*}
This computation also holds when $k_2$ shares a prime with $S$.

If $j=0$, fix $n,t,h$. The fraction $h(n-t)/(nt)$ is nonzero
with reduced denominator $nt/(nt,h)>1$, since in case II
$2H_0\ll Zx^{2\xi}=o(Z^2)$.
The same reduced fraction is obtained from $n',t',h'$.
Two prime divisors of its denominator determine $n',t'$ up to
order and then determine $h'$. If the denominator is a single
prime, say $n'$, then $h'=t'b$ and the reduced numerator is
$b(n'-t')$. Factoring this nonzero integer gives $\prec1$ choices
for the remaining prime and $h'$. The case of denominator $t'$
is identical. Relative to \eqref{eq:smalltarget} the cost is
$\prec H_0/Z^2\ll x^{2\xi}/Z$.

For $j\ne0$ apply Poisson summation in $k_1$ and substitute
$w=DR k_1\bmod S k_2$ in the complete sum. This gives
\begin{equation}\label{eq:smallpoisson}
 \frac{K_1}{S k_2}\sum_{m\in\mathbb Z}
     \widehat V_1\left(\frac{m K_1}{S k_2}\right)
             {\rm Kl}(m\overline{DR},a j;S k_2).
\end{equation}
At $m=0$ the Ramanujan sum is bounded by $(S k_2,aj)\le S(k_2,aj)$.
The total over $k_2$ per tuple is
$\ll K_1\sum_{k_2\asymp K_2}(k_2,aj)/k_2\ll K_1\tau(|aj|)$.
The relative cost is $\prec H_0^2/Q\ll x^{4\xi}Z^2/Q$.

\subsection{The spectral sums and the differences}

Call $(n,t,n',t')$ a label. Separate the four possibilities
\begin{equation*}
 S\asymp S_0=Z^{i_1},\qquad R\asymp R_0=Z^{i_2},\qquad
 i_1,i_2\in\{1,2\},\qquad C_0=DS_0R_0 .
\end{equation*}
There are $O(S_0R_0)$ labels, and each $C\asymp C_0$ occurs $O(1)$
times since $D$ is fixed and the primes of a label are the prime
divisors of $C/D$. Separate the signs of $m,j$ in \eqref{eq:smallpoisson}
and use common smooth dyadic partitions of $|m|,|j|$ with lengths
$U_1,Y\ge1$. Since $K_2/K_1\le x^{2\xi}$, rapid decay allows us to
retain whole pieces with
\begin{equation*}
 U_1\le S_0x^{4\xi},\qquad Y\le S_0R_0x^{3\xi}
\end{equation*}
at a total cost $O(x^{-100})$. For $Y$ this follows directly from
$|j|\ll SR H_0/Z$. All cutoffs are common to the labels in the
given ranges. For a fixed label write
\begin{equation*}
 c_j=\#\{(h,h')\text{ giving }j\},\qquad
 B_Y^2=\sum_{|j|\asymp Y}c_j^2 .
\end{equation*}
If a prime repeats, $\sum c_j\ll H_0^2$ and fixing $h,j$
determines $h'$, so $B_Y\ll H_0^{3/2}$.
For four distinct primes we have
\begin{equation}\label{eq:smallenergy}
 \frac1{Z^4}\sum_{n,t,n',t'} B_Y^2
            \prec x^{2\xi}\left(Z+\frac{Y}{Z^2}\right),
\end{equation}
where the sum is restricted to such labels. Indeed the coefficients
of $h,h'$ up to sign are $(n-t)n't'$ and $(n'-t')nt$.
The former is coprime to $nt$, so two values of $h$ for the same
$j$ would differ by a multiple of $nt>2H_0$. Hence $c_j\le1$.
For each $h'$ the restriction on $j$ leaves
$O(1+Y/(Z^2|n-t|))$ choices for $h$. Use
$\sum_{n,t\sim Z,\,n\ne t}1/|n-t|\ll Z\log x$ and $H_0\ll Zx^{2\xi}$
to obtain \eqref{eq:smallenergy}.

We apply the geometric Kuznetsov formula of Section~\ref{sec:kuznetsov}
at level $C$ with cusps $\infty,W_{DR}\infty$. By
Section~\ref{sec:fractions}, since $(S,DR)=1$, the geometric
moduli $S k_2\sqrt{DR}$, $(k_2,DR)=1$, give exactly the sums
in \eqref{eq:smallpoisson}. Passing to this denominator introduces
the prefactor $K_1\sqrt{DR}$. We may negate both indices of the
Kloosterman sum when $m<0$, retaining the original sign of $m$
in the weight. Put
\begin{equation*}
 \mathcal X^2=\frac{K_2^2 S^2 DR}{|a| U_1Y},\qquad
 y=\frac{4\pi\sqrt{|maj|}}{S k_2\sqrt{DR}},\qquad
 r=\frac{|m|}{U_1},\quad s=\frac{|j|}{Y}.
\end{equation*}
Apply \eqref{eq:decay} with $W_i=V_i$, $w=k_2/K_2$,
$A=U_1K_1/(S K_2)$ and the original sign of $m$.
The dyadic cutoffs acquire the twists $r^{i\beta},s^{i\gamma}$.
Put
\begin{equation*}
 T_*=x^{10^{-14}},\qquad V_*=\max(1,x/|a|),\qquad
 \Omega=\left(\frac{S_0}{U_1}\frac{S_0R_0}{Y}\right)^{7/64}.
\end{equation*}
We have
\begin{equation*}
 \mathcal X^{-1}\ll x^{7\xi},\qquad
 \mathcal X^2\ll x^{4\xi} V_* \frac{S_0}{U_1}\frac{S_0R_0}{Y}.
\end{equation*}
By \eqref{eq:decay} we may restrict to
$T+|\beta|+|\gamma|\le T_*$ at cost $O(x^{-100})$.
Indeed Lemma~\ref{lem:lgs} on individual indices and Cauchy's
inequality bound the remaining sums per block by
$O(x^{30}(1+T)^4)$, even summing labels and indices trivially.
The scale $1+\mathcal X^{-1}$ is $\ll x^{7\xi}$, so decay of
order $10^{17}$ suffices. Retained spectral parameters are at most
$2T_*$. Since $\theta_u\le7/32$ and $\Omega\ge x^{-7\xi\cdot7/64}$,
the transform is $\prec T_*\Omega V_*^{\theta_u/2}$.

We sum over labels under the two integrals before taking a
common supremum in $\beta,\gamma$. The integrals cost $O(T_*^2)$
and $K_1\sqrt{DR}\ll T_*Q\sqrt{R_0}$. Thus we take
$T_*^4 Q\sqrt{R_0}\Omega$ outside the spectral sums, keeping
$V_*^{\theta_u/2}$ inside.

\subsection{Removing the prescribed index}

As in our companion paper~\cite[Section~6.1]{Liweights}, apply
Hecke inversion from Section~\ref{sec:fractions} at $W_{DR}\infty$,
using $(a,C)=1$, reflection for negative indices and the character
basis on the continuous spectrum. For each $b\mid |a|$, at a total
cost $\prec1$, restrict to $b\mid j$ and write $|j|=bv$.
At fixed Mellin frequencies we must sum over labels and vectors
$u$ above primitive systems $f$ the quantity
\begin{equation*}
 A_u |P_u|\,|T_u|,\qquad
 A_u=V_*^{\theta_u/2}|\lambda_f(|a|/b)|,
\end{equation*}
where, up to conjugation and changing the sign of $\beta$,
\begin{equation*}
 P_u=\sum_{m\ge1}\psi(m/U_1)(m/U_1)^{i\beta}r_u(m),\qquad
 T_u=\sum_{v\asymp Y/b} b_v r_{u,W_{DR}}(\pm v).
\end{equation*}
Here $\psi$ is a common real smooth cutoff. The $b_v$ can depend
on the label and the frequencies but are independent of $u$.
Each pair with $|j|=bv$ contributes a coefficient of bounded modulus,
so $\sum_v|b_v|^2\ll B_Y^2$. Nonempty pieces have $Y/b\gg1$.
By Lemma~\ref{lem:lgs} at the two
cusps, for a fixed label we have
\begin{align*}
 \sum_u |P_u|^2&\prec (T_*^2+U_1/C)U_1\ll T_*^2 U_1,\\
 \sum_u |T_u|^2&\prec (T_*^2+Y/(bC))B_Y^2\ll T_*^2 B_Y^2 .
\end{align*}
The sums here and below run over the retained blocks.
On the Maass cusp spectrum
$A_u\prec T_* x^{7/64}$ by Kim and Sarnak~\cite[Appendix~2, Proposition~2]{kim}
and $(|a|/b)V_*\le x^{1+\eta}$. On the holomorphic and continuous
spectra $A_u\prec1$.

Use Cauchy's inequality in $u$ and the pointwise bound for $A_u$.
Since $\Omega\sqrt{U_1}\ll x^{2\xi}\sqrt{S_0}(S_0R_0/Y)^{7/64}$,
the contribution for a repeated prime relative to
\eqref{eq:smalltarget} is at most
\begin{equation*}
 \prec T_*^{10} x^{7/64}
 \frac{(S_0R_0)^{3/2+7/64}Z^{3/2}}{Q Z^4}
 \le T_*^{10}x^{7/64}\frac{Z^{2+21/64}}Q .
\end{equation*}
This saves $x^{0.032}$ for $Z\ll x^{0.154}$. For four distinct primes
we have $S_0=R_0=Z^2$ and
\begin{equation*}
 \left(\frac{Z^4}{Y}\right)^{7/64}
       (Z+Y/Z^2)^{1/2}\ll Z^{1/2+28/64}+Zx^{2\xi}\ll Zx^{2\xi}.
\end{equation*}
Apply Cauchy's inequality over the labels and \eqref{eq:smallenergy}.
The relative bound is $\prec T_*^{10}x^{7/64}Z^3/Q$, sufficient for
$Z\le x^{1/8}$. Omitting $x^{7/64}$ on the holomorphic and continuous
spectra covers their whole range.

\subsection{The longer prime intervals on the Maass spectrum}

It remains to treat four distinct primes with $x^{1/8}<Z\ll x^{0.154}$.
Now $C_0=DZ^4\ge x^{1/2}$ and $B=\sqrt{C_0}$ satisfies
$x^{1/4}\le B\le x^{0.309}$. Give each label and each vector at its
level $C$ mass $1/(C_0 C)$. In the proof of \eqref{eq:ocprod}
we could fix the primitive level before choosing the coefficients.
Here we keep the same $U_1$, cutoff $\psi$ and Mellin frequencies
at every level, as required by Lemma~\ref{lem:smoothsix}.
With norms taken in this measure,
H\"older's inequality gives
\begin{equation*}
 \sum_{\rm labels}\sum_u A_u |P_u|\,|T_u|
 \le C_0\|A_u\|_3\,\|\sqrt C P_u\|_6\,\|\sqrt C T_u\|_2 .
\end{equation*}
For the first norm use Lemma~\ref{lem:prescribed} at each level
with the unit mass at $n=|a|/b$ and $R=n$. This gives
\begin{equation*}
 \|A_u\|_2^2\prec
 T_*^2\left(1+\frac{x^{(1+\eta)/2}}{C_0}\right)\ll T_*^3.
\end{equation*}
Indeed there are $O(Z^4)$ labels and $(n,C)=1$.
Combining this with the pointwise bound gives
$\|A_u\|_3\prec T_*^{4/3}x^{7/192}$. For the third norm we have
\begin{equation*}
 \|\sqrt C T_u\|_2^2\prec \frac{T_*^2}{C_0}
          \sum_{\rm labels} B_Y^2
       \prec T_*^4(Z+Y/Z^2).
\end{equation*}

By \eqref{eq:bm} split the dilations $\rho\mid C/l$ into
common blocks $R_1\le\rho<2R_1$. Put $X=\max(1,U_1/R_1)$,
$c=XR_1/U_1$ and $v=\rho/R_1$. On nonempty blocks $c\asymp1$.
Removing the phase $(cv)^{i\beta}$, each dilation contributes
to $\sqrt C P_u$ a multiplier $\prec\sqrt{R_1}$ times
\begin{equation*}
 F_f(v)=\sum_{m\ge1}\lambda_f(m)\psi(cv m/X)(m/X)^{i\beta}.
\end{equation*}
The discarded phase has modulus one. Hence differentiation in
$v$ acts only on $\psi$, with no loss depending on $\beta$.
Take $\sup_{1\le v\le2}|F_f(v)|$ before extending to all levels.
Each level $C$ occurs for $O(1)$ labels, and $1/C$ is the weight
$1/q$ in $\|\cdot\|_B^2$ at $q=C$. For fixed $C,l,f$ there are
$\ll\tau(C)^{O(1)}$ choices of old vector and dilation.
Apply the Sobolev inequality
$W^{1,6}([1,2])\subset L^\infty([1,2])$ to each $F_f$ before summing
over $f$. The sixth power of the norm on this block is
\begin{equation*}
 \prec\frac{R_1^3}{C_0}\int_1^2
     \left(\|F(v)^3\|_B^2+\|F'(v)^3\|_B^2\right)\dd v
 \ll\frac{R_1^3}{C_0} B^{2+0.004} X^3
 \asymp B^{0.004} U_1^3 .
\end{equation*}
Here $F(v)^3$ denotes the family of cubes. We applied
Lemma~\ref{lem:smoothsix} with $\varpi=0.004$ since
$2T_*\le B^{0.004/10^6}$. At fixed $v$ the weights
$\psi(cvs)$ and $cs\psi'(cvs)$ are common to all levels
and range over bounded smooth families of fixed compact support
in $(0,\infty)$. Summing over the blocks gives
$\|\sqrt C P_u\|_6\prec B^{0.004/6}\sqrt{U_1}$.

Restoring $T_*^4Q\sqrt{R_0}\Omega C_0$ and dividing by
\eqref{eq:smalltarget} gives, as $C_0/Z^4=D\le T_*$,
\begin{equation*}
 \prec T_*^{10} B^{0.004/6}\frac{x^{7/192}Z^3}{Q}.
\end{equation*}
Here we again used
$\Omega\sqrt{U_1}(Z+Y/Z^2)^{1/2}\ll x^{4\xi}Z^2$
and $T_*^{4+1+4/3+2}x^{4\xi}\le T_*^{10}$.
Since $B\le x^{0.309}$, the exponent of $x$ is at most
$7/192+3(0.154)-1/2+0.309(0.004)/6+10^{-13}+\eta<-0.0013$.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:small}]
In case II we have $\mathcal H\ll Q^2Z^4 x^{-0.00009}$,
including $j=0$ since $Z\ge x^{0.0001}$. By the second application
of Cauchy's inequality this contributes
$\prec (M/Q)x^{120\xi}\mathcal H^{1/2}\ll MZ^2 x^{-0.00004}$
to $\mathcal D$.
Including the mean and the terms with large $d$ gives
$\mathcal D\prec MZ^2 x^{-\xi}$ in case II. In case I we have
$\mathcal D\ll_F MZ^2 L^{-F}$ for every fixed $F$, since
$Z\ge z_0/2$. The first Cauchy inequality gives
\eqref{eq:smallcases}, since the excluded primes cost
$\ll MWL^{O(1)}$ and $Z\ge x^{0.0001}$ in case II.

We return to the original scale of Proposition~\ref{prop:small}.
Choose a maximizing fraction for each modulus admitting one.
Before projecting, discard the $O(Qx^{-\xi/3})$ moduli with
$f_2(q)>x^\xi$ by Section~\ref{sec:lifts}. For each prime the
congruence contributes $\ll (M/Q)L^{O(1)}$ per such modulus by
\eqref{eq:shortdiv}, and the coprime average satisfies the same bound.
The total is $\ll x^{1-\xi/3}L^{O(1)}$. For $Z<x^{0.0002}$ use case I.

For $Z\ge x^{0.0002}$ take $W_q=(b(q)x)^\xi\le x^{0.001}$.
By Section~\ref{sec:low} the nonprincipal characters of conductor
at most $W_q$ contribute $\ll_A xL^{-A}$ for the whole list,
before we separate the fractions.

Group the remaining terms by $a/b$ and put $m'=bm$, extending
the coefficients by zero off the multiples of $b$. They remain
divisor-bounded. With $x'=bx$ and $M'=bM$, the bounds
$b\le x^{\eta_1}$ and $\eta=8\eta_1$ give
\begin{equation*}
 (x')^{0.0001}\le Z\ll (x')^{0.154},\qquad M'Z\asymp x',\qquad
 (x')^{1/2-\eta}\le Q\le (x')^{1/2+\eta}.
\end{equation*}
We have $f_2(q)\le x^\xi\le(x')^\xi$ and $|a|\le(x')^{1+\eta}$.
The character factor $\chi(bpm)\ol{\chi(a)}$ becomes
$\chi(pm')\ol{\chi(a)}$ with $W_q=(x')^\xi$. Hence case II gives
$\ll (x')^{1-\xi/4}$ for each group. Summing over the list and
restoring the omitted terms, we obtain
\begin{equation*}
 \ll_A xL^{-A}+x^{1-\xi/3}L^{O(1)}
          +x^{\eta_1+(1+\eta_1)(1-\xi/4)}
 \ll_A xL^{-A},
\end{equation*}
since $2\eta_1<\xi/20$.
\end{proof}

\section*{AI Use Disclosure}

The authors used AI tools in the preparation of the manuscript
and take full responsibility for its contents.

\section*{Acknowledgments}

Huixi Li is supported by the National Natural Science Foundation
of China (Grant No.~12561001).

\begingroup\small\raggedright
\linespread{1.0}\selectfont
\setlength{\bibsep}{0.55pt plus 0.25pt minus 0.15pt}

\endgroup

\end{document}